\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,footskip=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage{xcolor,booktabs}
\usepackage[bottom,flushmargin]{footmisc}
\definecolor{ink}{RGB}{22,60,96}
\usepackage[unicode,pdfauthor={Weijia Wang and Hao Zhang},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Borcherds lifts of meromorphic modular forms in signature (b+,b-)}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2,open,openlevel=0}
\allowdisplaybreaks[1]
\newcommand{\HH}{\mathbb H}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\ve}{\mathfrak e}
\newcommand{\cF}{\mathcal F}
\newcommand{\Mp}{\mathrm{Mp}_2}
\newcommand{\cH}{\mathcal H}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\GL}{\mathrm{GL}_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\FP}{\operatorname{FP}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\erfc}{\operatorname{erfc}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\mat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\makeatletter
\newcommand{\firstpageaddresses}{%
  \begingroup
    \def\author##1{}%
    \def\address##1##2{\def\contactname{##1}\def\affiliation{##2}}%
    \def\email##1##2{%
      \@footnotetext{\rule{0pt}{11pt}\textsc{\contactname}%
        \quad\href{mailto:##2}{\nolinkurl{##2}}%
        \newline\affiliation}}%
    \addresses
  \endgroup
  \global\let\addresses\@empty}
\g@addto@macro\@adminfootnotes{\firstpageaddresses}
\makeatother

\title[Borcherds lifts of meromorphic modular forms]{Borcherds lifts of meromorphic modular forms\\
in signature $(b^+,b^-)$}

\author{Weijia Wang}
\address[Weijia Wang]{School of Mathematics, Shandong University,
  Jinan, Shandong 250100, P. R. China}
\email{weijiawang@sdu.edu.cn}

\author{Hao Zhang}
\address[Hao Zhang]{School of Mathematics, Hunan University,
  Changsha, Hunan 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}


\begin{document}

\begin{abstract}
We compute the regularised theta lift of a vector-valued
meromorphic modular form to $\mathrm O(b^+,b^-)$ with spherical
harmonics in the positive and negative variables. The principal
part at the cusp governs the singularities along special cycles.
Poles in the upper half-plane contribute real analytic terms to
the Casimir equation and explicit residues to the formula for
harmonic projection. In the Fourier expansion at a rational isotropic line, the
interior principal parts occur through incomplete Bessel integrals
and their endpoint derivatives. In signature $(2,b^-)$ we obtain
a product expansion and determine the variation of the Weyl
vector within each chamber and its jump across a wall.
In signature $(3,1)$ we derive both Casimir equations for the
Bianchi lift, describe the change in the Fourier coefficients
across the heights of Heegner points and prove Hecke equivariance
for the full-level twist.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

Let $L$ be an even lattice of signature $(b^+,b^-)$ with
$b^+,b^-\ge1$. Borcherds \cite{B} determined the singularities and
Fourier expansions of regularised theta lifts on the Grassmannian
of $L$. We study the lift to $\mathrm O(b^+,b^-)$ of a modular
form with poles allowed both at the cusp and in the upper
half-plane.

A negative Fourier index at the cusp can produce a singularity
along a cycle of codimension $b^+$. An interior pole of order $m$
contributes a real analytic term to the Casimir equation. In the
Fourier expansion at a rational isotropic line, the contribution
of the same pole involves a Bessel integral truncated at the
height of the pole and its endpoint derivatives of orders up to
$m-1$.

For the scalar kernel in signature $(2,b^-)$, the companion paper
\cite[Theorems~1.1--1.3]{BMMF} gives the Laplace equation and the
Fourier and product expansions for meromorphic forms of weight
$1-b^-/2$. Here we allow arbitrary signature and insert spherical
harmonics of degrees $r$ and $s$ in the positive and negative
variables. The input has weight $r-s+(b^+-b^-)/2$, and the lift
takes values in the dual of the tensor product of the two spaces
of harmonics.

For holomorphic cusp forms with $s=0$, Miyazaki and Saito \cite{MS}
showed that replacing a polynomial in the positive variables by its
harmonic projection leaves the lift unaltered
\cite[Corollary 4.3]{MS}, so that every trace lifts to zero. A single
simple pole in the upper half-plane can give a trace a nonzero lift.
We apply Stokes' formula \cite[Appendix~A.3]{BMMF} to the
meromorphic input. The traces then contribute a finite sum
of residues.

\subsection{The orthogonal lift}

Write $Q(\lambda)=(\lambda,\lambda)/2$,
$D_L=L'/L$, and fix an isometry
$v_0:L_\RR\longrightarrow\RR^{b^+}\oplus\RR^{b^-}$ with quadratic
form $(|X|^2-|Y|^2)/2$. For $g\in G=\mathrm O(L_\RR)$ write
\[
 (\lambda^+,\lambda^-)=v_0(g^{-1}\lambda),\qquad
 Q_+(\lambda)=|\lambda^+|^2/2,\qquad
 Q_-(\lambda)=-|\lambda^-|^2/2.
\]
Let $K=\mathrm O(b^+)\times\mathrm O(b^-)$ be the corresponding
maximal compact subgroup, and write $\cH^r(\RR^b)$ for the complex
space of homogeneous harmonic polynomials of degree $r$.
For $r,s\ge0$, set
\begin{equation}\label{eq:type}
 \cH^{r,s}=\cH^r(\RR^{b^+})\otimes\cH^s(\RR^{b^-}),\qquad
 \kappa=r-s+\frac{b^+-b^-}{2}.
\end{equation}
Let $F$ be a meromorphic form of weight $\kappa$ for the Weil
representation $\rho_L$ of $\Mp(\ZZ)$, with coefficients in a
finite-dimensional complex vector space $E$. Above all poles,
with $\tau=x+\ii y$, $e(z)=\exp(2\pi\ii z)$ and $q=e(\tau)$,
\[
 F(\tau)=\sum_{\gamma\in D_L}\ve_\gamma\otimes
    \sum_{m\in\ZZ+Q(\gamma)} c_\gamma(m)q^m,\qquad c_\gamma(m)\in E.
\]
We assume that the principal part at the cusp is finite.
Even for $E=\CC$, the lift generally has several components,
one for each element of a basis of $\cH^{r,s}$.

For $H\in\cH^{r,s}$, the kernel and the lift are
\begin{align}
 \Theta_L(\tau,g;H)
 &= y^{b^-/2+s}\sum_{\lambda\in L'}
 H(\lambda^+,\lambda^-)
 e\big(\tau Q_+(\lambda)+\bar\tau Q_-(\lambda)\big)
                    \ve_{\lambda+L}, \label{eq:Gtheta}\\
 \Phi_L(F;H)(g)
 &=\FP_{T,\boldsymbol\epsilon}\int_{\cF(T,\boldsymbol\epsilon)}
      \pair{\Theta_L(\tau,g;H)}{F(\tau)}
                                   y^\kappa\frac{\dd x\dd y}{y^2}.
 \label{eq:Glift}
\end{align}
Here $\cF(T,\boldsymbol\epsilon)$ is obtained from a fundamental
domain $\cF$ for $\SL(\ZZ)$ by truncating at height $T$ and
excising discs of radii $\epsilon_{\mathfrak z}$ about the poles
in $\HH$. We use $\FP$ as in \cite[Appendix~A]{BMMF}.
At a pole we take the circular Cauchy principal value.
At the cusp we integrate over a period and keep the term
independent of $T$ and $\log T$. We write $\CT_{z=0}$ for
the Laurent constant at $z=0$ after meromorphic continuation.
Appendix~\ref{app:mellin} relates the two operations for
the sums in the Fourier expansion.
Following \cite{SWZZ}, we set
$\pair{A}{F}=\sum_\gamma A_\gamma\overline{F_\gamma}$, reversing
the order of the pairing in \cite{MS}. Since the pairing is
linear in the theta kernel, \eqref{eq:Glift} defines an element of
$(\cH^{r,s})^\vee\otimes\overline E$ as $H$ varies.

For a smooth form $B$ of weight $2-\kappa$ and dual type,
define the bilinear residue pairing by
\begin{equation}\label{eq:res}
 \Res_p(F,B)=\frac1{\omega_p}\sum_{a=1}^{m_p}
     [(\tau-p)^{-a}]F\cdot
     \frac{(\partial_\tau^{a-1}B)(p)}{(a-1)!}.
\end{equation}
Here $m_p$ is the order of the pole of $F$ at $p$ and $\omega_p$
the order of its effective stabiliser. In a sum of local pairings,
$p$ runs over the interior poles modulo $\SL(\ZZ)$. The dot
contracts the discriminant components without conjugation.
Compare the Eichler pairing in \cite[(A.53)]{BKSZ}, where the
second argument enters through its Eichler integral.

We set $\xi_\kappa A=2\ii y^\kappa
\overline{\partial_{\bar\tau}A}$ and let $K$ act on polynomials by
$(wH)(X,Y)=H(w^{-1}(X,Y))$.

\begin{theorem}\label{thm:Gmain}
Let $F$ and $H$ be as in \eqref{eq:Glift}.
\begin{enumerate}
\item[\textup{(i)}] For $\gamma\in\mathrm O(L)$ and $w\in K$,
\[
 \Phi_L(\gamma F;H)(\gamma g w)
            =\Phi_L(F;wH)(g),
\]
where $\gamma$ permutes the discriminant components. In particular,
the lift is automorphic on the discriminant kernel. If
$(\gamma\otimes\sigma(\gamma))F=F$ for a representation $\sigma$
of an arithmetic subgroup of $\mathrm O(L)$ on $E$, then the lift
transforms on the left by $\overline\sigma$.

\item[\textup{(ii)}] The lift is real analytic off the special
cycles $\lambda^+=0$ with $Q(\lambda)<0$ and
$c_{\lambda+L}(Q(\lambda))\ne0$. Whenever the contributions along
a cycle do not cancel, the singularity at normal distance $d$ has
radial factor
\[
 \begin{cases}
 \log(\sinh^2 d),&b^+=2,\ r=0,\\
 (\sinh d)^{2-b^+-r},&\text{otherwise},
 \end{cases}
\]
multiplied by a spherical harmonic in the normal direction and a
real analytic function. In codimension one the lift has a corner
for $r=0$ and a jump for $r=1$. The precise coefficient and
cancellation criterion are given in Theorem~\ref{thm:local}, and
the distributional extension in Theorem~\ref{thm:current}.

\item[\textup{(iii)}] With $\Omega$ the orthogonal Casimir
operator of \eqref{eq:Gomega}, off the special cycles we have
\begin{equation}\label{eq:Gcasimir}
\begin{split}
 &\big(\Omega-(r-s-b^-)(r-s+b^+-2)\big)\Phi_L(F;H)\\
 &\quad=4\,\overline{2\pi\ii\sum_p\Res_p\big(F,\xi_\kappa\Theta_L(\cdot,g;H)\big)}
       +2b^-\,\mathbf1_{b^+=2,\ r=s=0}\,
          H(0,0)\overline{c_0(0)} ,
\end{split}
\end{equation}
whose right-hand side is real analytic on all of $G$.
\end{enumerate}
\end{theorem}

\subsection{Harmonic projection and residues}

For a polynomial $P$ of bidegree $(r,s)$, we define
$\Theta_L(\tau,g;P)$ via the heat operator \eqref{eq:heatpoly}.
When $P$ is harmonic in the negative variables, write its Fischer
decomposition in the positive variables as
\[
 P(X,Y)=\sum_{j=0}^{\lfloor r/2\rfloor}|X|^{2j}H_{r-2j,s}(X,Y),
 \qquad H_{r-2j,s}\in\cH^{r-2j,s},
\]
so that $\pr_+P=H_{r,s}$, and set $R_\ell=2\ii\partial_\tau+\ell/y$
and $R_\ell^a=R_{\ell+2a-2}\cdots R_\ell$, with $R_\ell^0=1$.

\begin{theorem}\label{thm:Gprojection}
Off the special cycles,
\begin{equation}\label{eq:Gprojection}
\begin{split}
 &\Phi_L(F;P)(g)-\Phi_L(F;\pr_+P)(g)\\
 &\quad=\sum_{j=1}^{\lfloor r/2\rfloor}
 \frac{1}{(-2\pi)^j}\,
 \overline{2\pi\ii\,\sum_p\Res_p\left(F,y^{\kappa-2}\overline{
 R_{\kappa-2j}^{j-1}\Theta_L(\cdot,g;H_{r-2j,s})}\right)} .
\end{split}
\end{equation}
In particular, the correction vanishes whenever $F$ is weakly
holomorphic.
\end{theorem}

For a pure trace $P=|X|^2H_{r-2,s}$ ($r\ge2$), we have $\pr_+P=0$,
so the residue in \eqref{eq:Gprojection} gives the entire lift. If
$F$ has a single simple pole in $\HH$ modulo $\SL(\ZZ)$, this
reduces to evaluating a theta series at that point. More generally,
\eqref{eq:Gprojection} allows us to evaluate the trace terms before
restricting the lift to a smaller orthogonal group.

\subsection{Fourier coefficients in arbitrary signature}

Suppose $L$ splits a unimodular hyperbolic plane with orthogonal
complement $L_1$, of signature $(b^+-1,b^--1)$. In the coordinates
$(u,t,g_1)$ of \eqref{eq:Gcusp}, where $u\in(L_1)_\RR$ and $t>0$,
the frame $g_1$ assigns components $(\nu^+,\nu^-)$ to
$\nu\in L_1'$, with $Q_+(\nu)=|\nu^+|^2/2$. Put
$m_\infty=\max(\{0\}\cup\{-m:c_\gamma(m)\ne0\})$ and identify
$D_{L_1}$ with $D_L$.

For a component $f$ of the input, a Fourier index $m$ of $f$ and a
pole $p$ of height $h_p=\operatorname{Im}p$, put
\[
 \beta_{p,a}(f,m)=[(\tau-p)^{-a}]\big(f(\tau)e(-m\tau)\big).
\]
For a function $I$ of the upper endpoint, define
\begin{equation}\label{eq:polefunctional}
 \mathcal E_m(f,I)
 =-2\pi\ii\sum_{p\bmod\ZZ}\sum_{a=1}^{m_p}
 \frac{(\ii/2)^{a-1}}{(a-1)!}\,
        \overline{\beta_{p,a}(f,m)} I^{(a-1)}(h_p),
\end{equation}
where $m_p$ is the order of the pole at $p$. The sum runs over
the translation cylinder, so each pole occurs with multiplicity
one, even above an elliptic fixed point. The derivatives act only
on the endpoint of $I$. For $\ell\in\RR$, set
\begin{equation}\label{eq:IG}
 I_\ell(A,B;h)=\int_0^h y^{\ell-1}e^{-Ay-B/y}\dd y
 \qquad(A\ge0,\ B>0).
\end{equation}

For $H\in\cH^{r,s}$ and $n\ge1$, let $X_0,Y_0$ be the last
coordinates of $X,Y$, and introduce the polynomial in $y^{-1}$
\begin{equation}\label{eq:Gharmonic}
 \mathcal P_{n,\nu}(y;t)=
 \left[\exp\left(\frac{(\partial_{X_0}+\partial_{Y_0})^2}
                                  {8\pi y}\right)H\right]
 \left(\nu^+,\frac{\ii nt}{\sqrt2\,y},
       \nu^-,\frac{\ii nt}{\sqrt2\,y}\right)
\end{equation}
together with the integral
\begin{equation}\label{eq:GI}
 \mathcal I_{n,\nu}(h;t)=
 \int_0^h \mathcal P_{n,\nu}(y;t)
   e^{-4\pi yQ_+(\nu)-\pi n^2t^2/y} y^{\sigma-1}\dd y,\qquad
 \sigma=r+\frac{b^+-3}{2}.
\end{equation}

\begin{theorem}\label{thm:Gfirst}
Suppose $t^2>m_\infty$ and the horizontal torus avoids the
contributing cycles. For $\lambda\in L_1'$ with $Q_+(\lambda)>0$,
the coefficient of $e((\lambda,u))$ in $\Phi_L(F;H)$ is
\begin{equation}\label{eq:Gfirst}
 2t\sum_{\substack{n>0\\\nu=\lambda/n\in L_1'}}
 \left(\overline{c_\nu(m)}\mathcal I_{n,\nu}(\infty;t)
       +\mathcal E_m(F_\nu,\mathcal I_{n,\nu})\right),
 \qquad m=Q(\nu).
\end{equation}
Each monomial $C y^{-j}$ of \eqref{eq:Gharmonic} contributes
$C I_{\sigma-j}(4\pi Q_+(\nu),\pi n^2t^2;h)$ to \eqref{eq:GI}.
For $A,B>0$ the complete integral is
$I_\ell(A,B;\infty)=2(B/A)^{\ell/2}K_\ell(2\sqrt{AB})$.
\end{theorem}

For each fixed nonzero frequency the polar contribution decays
exponentially in $t^2$. The estimate need not be uniform in the
frequency. In fact, $c_\nu(m)$ may grow exponentially in $m$, so
the two terms in \eqref{eq:Gfirst} need not give convergent
series separately. Shifting the horizontal contour past a pole
replaces the incomplete integral in the corresponding residue
by its difference from the complete integral. We estimate this
difference directly.

Sections~\ref{sec:reg} and~\ref{sec:local} give the differential
equations, including the normal derivatives of the measures on
the special cycles. In Section~\ref{sec:poincare} we unfold
meromorphic Poincar\'e series and compute the horizontal periods
as distributions in the height. Their point masses and derivatives
account for the endpoint derivatives in \eqref{eq:polefunctional}.
We use these periods in Section~\ref{sec:unfold} to obtain
Theorem~\ref{thm:Gfourier} for an arbitrary rational isotropic
line. The zero row involves lower-degree lifts on
$\mathrm O(b^+-1,b^--1)$, and the degenerate frequencies require
a common cutoff.

For holomorphic cusp forms with $s=0$, grouping equal frequencies
changes the power of the divisor. In Section~\ref{sec:weyl}
we compare \eqref{eq:GMS} with \cite[Theorem 5.4]{MS}. When
$b^+=2$ and $r=s=0$, the value of $K_{-1/2}$ gives a product,
and the zero row determines the variation of the Weyl vector
within each chamber. Section~\ref{sec:restriction} gives the
restriction formula by theta contraction.

\subsection{The special case of signature \texorpdfstring{$(3,1)$}{(3,1)}}

When $(b^+,b^-)=(3,1)$, $s=0$ and $r=k-1$, the input weight is
$\kappa=k$. The spin cover of the identity component is
$\SL(\CC)$, the symmetric space is hyperbolic three-space and
under $\mathrm{SU}(2)$ we have
\[
 (\cH^{k-1}(\RR^3))^\vee\simeq
          \operatorname{Sym}^{2k-2}\CC^2 ,
\]
so the lift has $2k-1$ components. In the basis given by the
coefficients of \eqref{eq:pk}, Theorem~\ref{thm:Gmain} gives
the Bianchi transformation law.

The special cycles are now Heegner points. In
Section~\ref{sec:bianchi} we follow Shi, Wang, Zhang and
Zhang~\cite{SWZZ} for the imaginary Doi--Naganuma lift
of Asai and Friedberg \cite{Asai,Friedberg}. Theorem~\ref{thm:main}
gives the two Bianchi Casimir equations.
Theorem~\ref{thm:layers} describes how each Fourier coefficient
changes as a horizontal plane crosses a Heegner point. In weight one
the Abel transform turns
the $K_0$-terms into exponentials, giving a product. Abel inversion
recovers the lift up to its
horizontal average. Twisting
by a genus character gives the full-level lift in each ideal class,
and the Hecke equivariance of Theorem~\ref{thm:hecke} incorporates
the interior poles.

In Section~\ref{sec:examples} we follow the same principal part
from signature $(1,2)$ to $(2,3)$ and compute the contributions
of simple, double and triple poles at CM points. In signature
$(3,2)$ the zero row gives a $(2,1)$ lift, while restriction to
the orthogonal complement of a negative vector gives a $(3,1)$
lift.

The appendices contain the kernel identities
(Appendix~\ref{app:kernels}), Gaussian moments and constant terms
(Appendix~\ref{app:mellin}), and the evaluations of the Bessel
integrals, hyperbolic Green function and Abel integral
(Appendix~\ref{app:bessel}).

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\textbf{Disclosure of AI}\par\smallskip
The authors conceived this project and developed both its main
ideas and its methods at least a year before generative AI came
into widespread use. By then, the authors had devised the proof
strategies and decided how to carry out each computation. The
authors relied on ChatGPT Astra~6.3 to work out the
details of the proofs, perform the calculations and write the
manuscript. The authors take full responsibility for the mathematical
content of this paper and will refine the exposition in a future revision.
\end{minipage}
\par

\section{The theta integral and its differential equations}
\label{sec:reg}

Write $D_+=\sum_{j=1}^{b^+}\partial_{X_j}^2$ and
$D_-=\sum_{j=1}^{b^-}\partial_{Y_j}^2$. For an arbitrary
polynomial $P$ of bidegree $(r,s)$, we replace $H$ in
\eqref{eq:Gtheta} by the finite sum
\begin{equation}\label{eq:heatpoly}
 P_y=\exp\left(-\frac{D_++D_-}{8\pi y}\right)P ,
\end{equation}
retaining in the prefactor the power $y^{b^-/2+s}$ determined by
the original bidegree of $P$.

Recall that $\Mp(\ZZ)$ consists of pairs $(M,\phi)$ with
$M=\mat{a}{b}{c}{d}\in\SL(\ZZ)$ and $\phi(\tau)^2=c\tau+d$.
On the generators $T=(\mat{1}{1}{0}{1},1)$ and
$S=(\mat{0}{-1}{1}{0},\sqrt\tau)$ ($0<\arg\sqrt\tau<\pi/2$),
the Weil representation acts by
\begin{align*}
 \rho_L(T)\ve_\gamma&=e(Q(\gamma))\ve_\gamma,\\
 \rho_L(S)\ve_\gamma&=
 \frac{e(-(b^+-b^-)/8)}{\sqrt{|D_L|}}
         \sum_{\delta\in D_L}e(-(\gamma,\delta))\ve_\delta .
\end{align*}
Both $\Theta_L$ and $F$ transform with multiplier
$\phi^{2\kappa}\rho_L(M,\phi)$ (acting trivially on $E$), and the
central element forces $F_{-\gamma}=(-1)^{r+s}F_\gamma$.

Let $\varphi_\tau(\lambda)$ denote the summand of $\Theta_L$
without its basis vector. With respect to the self-dual Fourier
transform of phase $e(-(\lambda,\mu))$, Appendix~\ref{app:kernels}
shows that
\begin{equation}\label{eq:schwartz}
 \varphi_{\tau+1}(\lambda)=e(Q(\lambda))\varphi_\tau(\lambda),
 \qquad
 \varphi_{-1/\tau}=e(-(b^+-b^-)/8)\tau^\kappa
                                 \widehat\varphi_\tau ,
\end{equation}
whence Poisson summation on each coset gives the
$\Mp(\ZZ)$-transformation law as in \cite[Theorem 4.1]{B}.
Substituting $\gamma\lambda$ for $\lambda$ yields
\[
 \Theta_L(\tau,\gamma g w;P)
       =\gamma\Theta_L(\tau,g;wP),
\]
establishing Theorem~\ref{thm:Gmain}\textup{(i)} on every
truncation. If $F_{\gamma\delta}=\sigma(\gamma)F_\delta$,
conjugation in the pairing contributes $\overline{\sigma(\gamma)}$.
Throughout, assertions involving $E$ hold componentwise without
choosing a Hermitian form on $E$.

For $\mathfrak z\in\HH$, introduce the local coordinate
\[
 X_{\mathfrak z}(\tau)=\frac{\tau-\mathfrak z}{\tau-\overline{\mathfrak z}},
 \qquad
 X_{\mathfrak z}^{-1}(\zeta)=\frac{\mathfrak z-\overline{\mathfrak z}\zeta}{1-\zeta},
\]
and truncate $\cF$ at $y=T$. Removing the discs
$|X_{\mathfrak z}|<\epsilon_{\mathfrak z}$ gives
$\cF(T,\boldsymbol\epsilon)$. At an elliptic fixed point only
a sector of the disc lies in the quotient.
We use independent radii and first integrate over a period
at each finite height. For an invariant one-form $\eta$
with the boundary expansions described below, Stokes' formula
on the truncated domain gives \cite[Appendix~A.3]{BMMF}
\begin{equation}\label{eq:stokes}
 \FP\int_{\cF}\dd\eta=
 \FP_{T,\boldsymbol\epsilon}
    \int_{\partial\cF(T,\boldsymbol\epsilon)}\eta ,
\end{equation}
where the ordinary sides cancel, the top edge runs from right to
left and each excised disc is oriented clockwise.

If $B$ is a smooth form of weight $2-\kappa$ and dual type, then
$\eta=F\cdot B\dd\tau$ is invariant. Write the principal part of
$F$ at $\mathfrak z$ in the elliptic coordinate as
\begin{equation}\label{eq:ellprincipal}
 \sum_{m=1}^{m_{\mathfrak z}}
     (1-X_{\mathfrak z})^\kappa X_{\mathfrak z}^{-m}a_{\mathfrak z,m}.
\end{equation}
Put $\zeta=X_{\mathfrak z}(\tau)$. In
$\dd\tau=2\ii\operatorname{Im}(\mathfrak z)(1-\zeta)^{-2}\dd\zeta$,
the pole of order $m$ picks out the coefficient of
$\zeta^{m-1}\bar\zeta^0$ in the smooth factor. Thus the
circles contribute $-2\pi\ii\sum_p\Res_p(F,B)$, where
\begin{equation}\label{eq:ellres}
 \Res_{\mathfrak z}(F,B)=
 \frac{2\ii\operatorname{Im}(\mathfrak z)}{\omega_{\mathfrak z}}
 \sum_{m=1}^{m_{\mathfrak z}}
 a_{\mathfrak z,m}\cdot[\zeta^{m-1}]
               (1-\zeta)^{\kappa-2}B(X_{\mathfrak z}^{-1}(\zeta)),
\end{equation}
where $[\zeta^j]$ abbreviates $[\zeta^j\bar\zeta^0]$. Setting
$\bar\zeta=0$ in the Taylor polynomial fixes
$\bar\tau=\overline{\mathfrak z}$, so
invariance of the residue of the resulting meromorphic
differential recovers \eqref{eq:res}. For a subgroup $\Gamma$,
we write $\Res_{\Gamma,p}(F,B)$, using the effective stabiliser
in $\Gamma$ and summing over $\Gamma$-orbits.

Set $\alpha=r+b^+/2-1$. To prove the regularity in
Theorem~\ref{thm:Gmain}\textup{(ii)}, first consider a compact
truncation. At a pole of order $m$ we subtract the Taylor
polynomial of the test density through degree $m$. The remainder
is absolutely integrable, so the circular finite part defines a
distribution of finite order. Its value on the kernel depends
real analytically on $g$, since the Gaussian estimates for the
theta series and the required derivatives hold in a small
complex neighbourhood of the real coordinates.

Choose $y_0$ above all poles and integrate horizontally for
$y>y_0$. Each $\lambda\in L'$ pairs with $m=Q(\lambda)$. For
harmonic $H$ it contributes
\begin{equation}\label{eq:tail}
 \overline{c_{\lambda+L}(m)}H(\lambda^+,\lambda^-)
 \int_{y_0}^T y^{\alpha-1}e^{-4\pi yQ_+(\lambda)}\dd y .
\end{equation}
For general $P$ we expand \eqref{eq:heatpoly}
and replace $\alpha$ by $\alpha-j$ in the term of degree $y^{-j}$.
For $m\ge0$ we have $\|c_\gamma(m)\|\ll e^{2\pi m y_0}$, and since
$2Q_+=Q_+-Q_-+m$, the product of the coefficient and the exponential in
\eqref{eq:tail} is
$O(e^{-2\pi y(Q_+-Q_-)})$. For $-m_\infty\le m<0$ the bound
$e^{-\pi y(Q_+-Q_-)}$ holds once $Q_+-Q_-\ge2m_\infty$. Both
estimates remain valid with slightly smaller constants on complex
neighbourhoods of compact sets for all but finitely many vectors,
justifying termwise differentiation to all orders. Moreover,
$Q_+-Q_-\le m_\infty$ along every contributing cycle, so the
family of cycles is locally finite.

Near a zero of $Q_+(\lambda)$ with $\lambda\ne0$, the singular
part of the integral in \eqref{eq:tail}, modulo a real analytic
function, is
\begin{equation}\label{eq:globalsingular}
 \begin{cases}
 \Gamma(\alpha)(4\pi Q_+(\lambda))^{-\alpha},&\alpha\ne0,\\
 -\log(4\pi Q_+(\lambda)),&\alpha=0 .
 \end{cases}
\end{equation}
For $\alpha>0$ this follows by integrating from $0$ and
subtracting the integral over $[0,y_0]$, which is entire in
$Q_+(\lambda)$. The remaining cases for harmonic kernels are
$\alpha=-1/2$, handled by integration by parts, and $\alpha=0$,
where the exponential integral produces the logarithm. The zero
vector enters \eqref{eq:tail} only when $r=s=0$, giving the
primitive $T^\alpha/\alpha$ (or $\log T$ when $\alpha=0$) up to
the lower endpoint and coefficient, which establishes both the
existence of the regularisation and the regularity claim. For
general $P$, each shifted exponent $\alpha-j$ likewise yields a
power or logarithmic primitive wherever $Q_+$ vanishes.

For the cusp calculation in \cite[Appendix~A.2]{BMMF}, the
terms of the integrand and the boundary forms have decay rates
$2\pi(m+Q_+-Q_-)$ and frequencies $\pm(m-Q(\lambda))$. Only
finitely many pairs have decay rate below any fixed bound. Once
these are separated, the estimates above together with convergence
of the Fourier series of $F$ high in the cusp ensure exponential
decay of the remainder and of any fixed number of derivatives. As
the circular expansions involve only finitely many negative powers,
the independent cutoffs in \eqref{eq:stokes} apply throughout.

In the frame $v_0$, let $B_{ia}$ be the infinitesimal hyperbolic
rotation between $X_i$ and $Y_a$ (with both off-diagonal entries
equal to $1$), and let $A_{ij},C_{ab}$ be the infinitesimal
rotations within the two definite summands, acting as right
derivatives $U f(g)=\partial_t f(g\exp(tU))|_{t=0}$. Set
\begin{equation}\label{eq:Gomega}
 \Omega=\sum_{i,a} B_{ia}^2-\sum_{i<j} A_{ij}^2-\sum_{a<b} C_{ab}^2,
 \qquad
 \mathcal L_\kappa^\HH=-4y^{2-\kappa}
              \partial_\tau(y^\kappa\partial_{\bar\tau}).
\end{equation}

We apply \eqref{eq:stokes} via the following identity, proved in
Appendix~\ref{app:kernels}.

\begin{lemma}\label{lem:Gheat}
On the kernel of \eqref{eq:Gtheta},
\[
 \big(\Omega-(r-s-b^-)(r-s+b^+-2)\big)\Theta_L
                    =-4\mathcal L_\kappa^\HH\Theta_L .
\]
\end{lemma}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:Gmain}]
Away from the poles, $\dd\bar\tau\wedge\dd\tau=2\ii\dd x\wedge\dd y$
and $\partial_{\bar\tau}F=0$ give
\[
 \overline{\dd(F\cdot\xi_\kappa\Theta_L\dd\tau)}
     =\pair{\mathcal L_\kappa^\HH\Theta_L}{F}
                            y^\kappa\frac{\dd x\dd y}{y^2}.
\]
By Lemma~\ref{lem:Gheat}, multiplying the regularised integral of
the right-hand side by $-4$ produces the left-hand side of
\eqref{eq:Gcasimir}. We evaluate the boundary integral by \eqref{eq:stokes}. Off the
special cycles every nonzero vector gives an exponentially small
contribution on the top edge. For $r=s=0$ the zero vector
contributes
$-(b^-/2)T^\alpha c_0(0)\overline{H(0,0)}$ before conjugation,
whose constant term survives only when $b^+=2$. By
\eqref{eq:ellres}, the excised discs give
$-2\pi\ii\sum_p\Res_p(F,\xi_\kappa\Theta_L)$. Conjugating and
multiplying by $-4$ yields \eqref{eq:Gcasimir}, whose right-hand
side is real analytic even along the special cycles.
\end{proof}

For harmonic projection we move a raising operator to the
boundary. If $U$ has weight $\kappa-2$, type $\rho_L$ and the
same boundary behaviour, then away from the poles of $F$,
\[
 \pair{R_{\kappa-2}U}{F} y^{\kappa-2}\dd x\dd y
      =-\dd\left(y^{\kappa-2}\pair{U}{F}\dd\bar\tau\right).
\]
Whenever the top boundary has zero constant term, \eqref{eq:stokes}
gives
\begin{equation}\label{eq:raisingstokes}
 \FP\int_{\cF}\pair{R_{\kappa-2}U}{F}
              y^\kappa\frac{\dd x\dd y}{y^2}
 =\overline{2\pi\ii\sum_p\Res_p(F,y^{\kappa-2}\bar U)}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:Gprojection}]
For $P$ of bidegree $(a,s)$ harmonic in $Y$, put
$\ell=a-s+(b^+-b^-)/2$. The calculation in
Appendix~\ref{app:kernels} gives
\begin{equation}\label{eq:tracekernel}
 \Theta_L(\tau,g;|X|^2P)
       =-\frac1{2\pi}R_\ell\Theta_L(\tau,g;P).
\end{equation}
For the $j$-th trace we iterate \eqref{eq:tracekernel} and apply
\eqref{eq:raisingstokes} with
$U=R_{\kappa-2j}^{j-1}\Theta_L(\cdot,g;H_{r-2j,s})$. After
horizontal integration, a nondecaying term in
$y^{\kappa-2}\pair{U}{F}$ can arise only from the zero vector,
forcing $r=2j$ and $s=0$. Its power is $T^{j+b^+/2-1}$, with
strictly positive exponent for $j\ge1$, so the top edge
contributes no constant term. Summing over $j$ yields
\eqref{eq:Gprojection}.
\end{proof}

For vector-valued $P$, \eqref{eq:Gprojection} holds componentwise,
the two conjugations on the right cancelling on its coefficients.

\section{Local singularities and the distributional equation}
\label{sec:local}

Assume $\cH^{r,s}\ne0$. For a negative rational line $\ell$, fix a
generator $\lambda_0$ of $\ell\cap L'$. The cycle
$Z(\ell)\subset G/K$ defined by $\lambda_0^+=0$ consists of the
negative $b^-$-planes containing $\ell$. Endow $G/K$ with the
metric making the $B_{ia}$ of \eqref{eq:Gomega} an orthonormal
tangent frame at the origin, and off $Z(\ell)$ set
\[
 \sinh d=\frac{|\lambda_0^+|}{\sqrt{-2Q(\lambda_0)}},\qquad
 \omega=\frac{\lambda_0^+}{|\lambda_0^+|},\qquad
 \eta=\frac{\lambda_0^-}{|\lambda_0^-|}.
\]
Attach to $\lambda_0$ the coefficient
\begin{equation}\label{eq:lineweight}
 A_\ell=2\sum_{n\ge1}
  \frac{(2|Q(n\lambda_0)|)^{(r+s)/2}}{(4\pi |Q(n\lambda_0)|)^\alpha}
                 \overline{c_{n\lambda_0+L}(Q(n\lambda_0))} .
\end{equation}

\begin{theorem}\label{thm:local}
The cycle $Z(\ell)$ has codimension $b^+$ and $d$ is the distance
to it. Near any point of $G/K$, modulo a real analytic section,
the lift evaluated at $H$ equals the sum over the incident lines
of
\begin{equation}\label{eq:localmodel}
 A_\ell(\cosh d)^s H(\omega,\eta)
 \begin{cases}
 \Gamma(\alpha)(\sinh d)^{2-b^+-r},&\alpha\ne0,\\
 -\log(\sinh^2d),&\alpha=0 .
 \end{cases}
\end{equation}
For meromorphic as for weakly holomorphic input, the vector-valued
lift extends real analytically across the point from the complement
of the cycles if and only if $A_\ell=0$ for every incident line.
\end{theorem}

\begin{proof}
Along $\lambda_0^+=0$, the map $g\mapsto\lambda_0^+$ is a
submersion since $B_{ia}$ sends its $i$-th component to
$-(\lambda_0^-)_a$ and annihilates the rest. Acting by $K$ carries
$\lambda_0/\sqrt{-2Q(\lambda_0)}$ to $(\sinh d\,e_1,\cosh d\,e_1)$,
which a hyperbolic rotation of length $d$ takes to $(0,e_1)$.
Conversely, along a tangent vector represented by a real
$b^+\times b^-$ matrix $B$, the directional derivative of $d$ has
absolute value $|\omega^t B\eta|\le\|B\|$ in the Euclidean matrix
norm, so $d$ is the distance to $Z(\ell)$.

For $\lambda=n\lambda_0$ we have
$Q_+(\lambda)=|Q(\lambda)|\sinh^2 d$, and $\pm\lambda$ contribute
equally by the central relation. Summing \eqref{eq:globalsingular}
over $n\ge1$ and doubling gives \eqref{eq:lineweight} and
\eqref{eq:localmodel}. When $\alpha=0$, the
$\log(4\pi |Q(\lambda)|)$ term is analytic since $r=0$. Replacing
$\lambda_0$ by $-\lambda_0$ multiplies both $A_\ell$ and
$H(\omega,\eta)$ by $(-1)^{r+s}$.

The group $K$ acts transitively on pairs of unit vectors. Hence
the evaluation functional $H\mapsto H(\omega,\eta)$ has constant
nonzero norm in any invariant Hermitian metric. At a point on a
single cycle, a nonzero coefficient therefore gives a genuine
singularity. For $b^+=1$, the only possible degrees are $r=0$ and
$r=1$, yielding in a signed normal coordinate a multiple of its
absolute value and of its sign, respectively. Distinct negative
lines through a point impose distinct normal conditions, as the
corresponding negative vectors are not proportional. Hence every
neighbourhood meets each cycle away from all the others, and local
finiteness extends the criterion to intersections.
\end{proof}

\begin{corollary}\label{cor:integrable}
Suppose $b^++r>2$. At a point of a noncancelled cycle, the lift
lies locally in $L^a$ ($1\le a<\infty$) if and only if
$a(b^++r-2)<b^+$. Logarithmic singularities lie in every $L^a$
($a<\infty$), and the two codimension-one cases are locally
bounded. In particular, near a noncancelled cycle the lift is
locally integrable precisely when $r<2$.
\end{corollary}
\begin{proof}
In a smooth frame the normal volume element is comparable to
$d^{b^+-1}\dd d\dd\omega$, so on a single cycle
\eqref{eq:localmodel} reduces the power case to integrability of
$d^{b^+-1-a(b^++r-2)}$ at $0$. Local finiteness gives sufficiency
at intersections, while necessity follows by approaching the
intersection along one cycle off the others.
\end{proof}

At a point $g_0$ on a cycle one may either take the cutoff
constant term there or first subtract the singular functions
\eqref{eq:localmodel} off the cycle and then evaluate the analytic
remainder at $g_0$. The two procedures agree for $\alpha\ne0$.
In particular, at a single wall with $b^+=1$ and $r=1$ the
finite part is the average of the two one-sided values.
For $\alpha=0$ the cutoff value minus the analytic remainder is
\begin{equation}\label{eq:finitecycle}
 \sum_{\substack{\lambda\in L',\,Q(\lambda)<0\\
                      \lambda^+(g_0)=0}}
 \overline{c_{\lambda+L}(Q(\lambda))}
 H(0,\lambda^-(g_0))
       \big(\gamma_{\mathrm E}+\log(4\pi|Q(\lambda)|)\big),
\end{equation}
where $\gamma_{\mathrm E}$ denotes Euler's constant.

To see this, subtract \eqref{eq:globalsingular} from the integral
in \eqref{eq:tail} with $T=\infty$. For $\alpha\ne0$ the remainder
is analytic with value $-y_0^\alpha/\alpha$ at $Q_+(\lambda)=0$,
matching the cutoff constant for $\lambda$. For $\alpha=0$, the
exponential integral expands as
\[
 -\gamma_{\mathrm E}-\log(4\pi y_0 Q_+(\lambda))+O(Q_+(\lambda)),
\]
whereas the cutoff constant on the cycle is $-\log y_0$.
Substituting $Q_+(\lambda)=|Q(\lambda)|\sinh^2 d$ yields
\eqref{eq:finitecycle}. Cancellation in \eqref{eq:lineweight}
therefore need not cancel the logarithms of the individual norms
in the pointwise value.

Working on $G$, we pair distributions with smooth compactly
supported densities. For a negative vector $\lambda$, let
$\delta(\lambda^+)$ be the pullback of the Euclidean delta
distribution at $0$ along $g\mapsto\lambda^+$. Writing
$H(X,Y)=\sum_j H_j^+(X)H_j^-(Y)$, we interpret
\[
 H(\partial_{\lambda^+},\lambda^-)\delta(\lambda^+)
  =\sum_j H_j^-(\lambda^-)
       (\lambda^+)^*\big(H_j^+(\partial_X)\delta_0\big)
\]
as differentiating normally prior to pullback and multiplication,
which fixes all lower-order derivatives arising from a change of
frame.

\begin{theorem}\label{thm:current}
Pairing the truncated lift with a test density and taking the cusp
constant term defines a distribution extending $\Phi_L(F;H)$. It
agrees with the function wherever the latter is locally
integrable, and in general equals the limit obtained by excising
$|\lambda^+|<\epsilon$ from each singular term and letting
$\epsilon\to0$.

For this distributional extension, the right-hand side of
\eqref{eq:Gcasimir} acquires the locally finite sum
\begin{equation}\label{eq:cyclecurrent}
 -\frac{16\pi(-1)^r}{2^{b^+/2}(4\pi)^r}
   \sum_{\substack{\lambda\in L'\\Q(\lambda)<0}}
 |Q(\lambda)|\,\overline{c_{\lambda+L}(Q(\lambda))}\,
       H(\partial_{\lambda^+},\lambda^-)\delta(\lambda^+).
\end{equation}
In particular, for weakly holomorphic input only
\eqref{eq:cyclecurrent} and the exceptional constant in
\eqref{eq:Gcasimir} survive.
\end{theorem}

\begin{proof}
By the estimates for \eqref{eq:tail}, only finitely many vectors
can give singular terms on the support of the test density. For each such
vector, take $X=\lambda^+$ as part of a local coordinate system
and absorb $H_j^-(\lambda^-)$ into the density. On the unit
sphere, $H_j^+$ is orthogonal to every polynomial of degree less
than $r$, by harmonic decomposition or, for $b^+=1$, by parity.
Thus the first Taylor term of the density that can contribute
has degree $r$. Including the factor $H_j^+(X)$, the angular
integral is $O(|X|^{2r})$. The normal Gaussian integral is
therefore $O(y^{-b^+/2-r})$, and the factor $y^{\alpha-1}$ in
\eqref{eq:tail} leaves $O(y^{-2})$. This bound is uniform in
the radius of the excised ball. Dominated convergence after
angular integration gives the stated limit. In the locally
integrable case this is the usual distribution.

Next, pair with the test density and apply Stokes' formula at
height $T$. For $Q(\lambda)<0$, the matching Fourier term on the
top edge, including the factor $-4$ from Lemma~\ref{lem:Gheat}, is
\[
 4(s+b^-/2-2\pi T|\lambda^-|^2)T^\alpha
 e^{-2\pi T|\lambda^+|^2}H(\lambda^+,\lambda^-)
                     \overline{c_{\lambda+L}(Q(\lambda))} .
\]
Since $|\lambda^-|^2=2|Q(\lambda)|+|\lambda^+|^2$, the angular
estimate leaves only the term carrying
$-16\pi|Q(\lambda)|T^{\alpha+1}$. For any homogeneous harmonic
polynomial $h$ of degree $r$, all contractions vanish as traces of
$h$, so
\[
 h(\partial_X)e^{-2\pi T|X|^2}
       =(-4\pi T)^r h(X)e^{-2\pi T|X|^2}.
\]
As $T^{b^+/2}e^{-2\pi T|X|^2}\to 2^{-b^+/2}\delta_0$, the
surviving contribution is \eqref{eq:cyclecurrent}. The disc terms
converge smoothly in $g$, and the zero vector is already accounted
for in~\eqref{eq:Gcasimir}.
\end{proof}

\section{Meromorphic Poincar\'e series and horizontal periods}
\label{sec:poincare}

Let $\Gamma$ be $\Mp(\ZZ)$ or the preimage of a congruence
subgroup containing $-I$, and define the slash operator
\[
 (G|_{\ell,\rho}(M,\phi))(\tau)
        =\phi(\tau)^{-2\ell}\rho(M,\phi)^{-1}G(M\tau)
\]
for the Weil representation or a scalar unitary multiplier. A bar
over a group denotes its effective image in
$\mathrm{PSL}_2(\RR)$. We assume that the seed vectors satisfy
the central relation, so each summand is independent of the lift.
We suppress $\Gamma$ and $\rho$ in the notation for the
Poincar\'e series. Averaging over $\bar\Gamma_{\mathfrak z}$ projects the seed
onto its invariant subspace, so we may take $a$ in that subspace.
For $\ell>2$ and $m\ge1$ we write Petersson's elliptic
Poincar\'e series with seed $a$ in the coordinates of Bringmann,
Jenkins and Kane \cite{BJK} as
\begin{equation}\label{eq:ellP}
 \mathbb P_{\ell,-m}^{\mathfrak z}(\tau)a
 =\sum_{\gamma\in\bar\Gamma_{\mathfrak z}\backslash\bar\Gamma}
   \left((1-X_{\mathfrak z})^\ell X_{\mathfrak z}^{-m}a
                                      \right)|_{\ell,\rho}\gamma ,
\end{equation}
using the branch of $(1-X_{\mathfrak z})^\ell$ equal to $1$ at
$\mathfrak z$. At a cusp of width one, the parabolic series is
\begin{equation}\label{eq:parP}
 P_{\ell,n}(\tau)b=
  \sum_{\gamma\in\bar\Gamma_\infty\backslash\bar\Gamma}
                       (q^n b)|_{\ell,\rho}\gamma,\qquad
 \rho(T)b=e(n)b,\quad \ell>2 ,
\end{equation}
with the appropriate scaling matrix at every other cusp.

\begin{proposition}\label{prop:series}
Let $\ell>2$. Every modular form of weight $\ell$ and the
specified type, meromorphic in $\HH$ and at the cusps, is a finite
linear combination of the series \eqref{eq:ellP} at its poles and
\eqref{eq:parP} at the cusps. For arbitrary weight $\kappa$, any
such form can be written as a quotient of a linear combination of
weight $\ell=\kappa+12h$ by a holomorphic form $g_0$ of weight
$12h$. For all sufficiently large integers $h$, one may choose
$g_0$ with value $1$ at infinity and simple zeros disjoint from
the poles.
\end{proposition}

\begin{proof}
On compact subsets away from the orbit of $\mathfrak z$, the
factor $X_{\mathfrak z}^{-m}$ is uniformly bounded across
translates. Since
$1-X_{\mathfrak z}(\tau)=
2\ii\operatorname{Im}(\mathfrak z)/(\tau-\overline{\mathfrak z})$,
summing first over integer translations bounds each remaining
coset by a constant times $|c\tau+d|^{-\ell}$, giving normal
convergence. At any cusp, the translation sum for the identity
bottom row is $O(y^{1-\ell})$, and the remaining rows satisfy the
same bound upon summing over $d$ and then $c\ne0$. Hence
\eqref{eq:ellP} has the prescribed principal part and vanishes at
all cusps. For \eqref{eq:parP}, even when $n<0$, the exponential
stays bounded on the nonidentity rows near each cusp, so only the
incident term can contribute a nonpositive index.

Subtracting the elliptic series at the interior poles and the
parabolic series for all nonpositive indices at each cusp leaves
a cusp form. Unfolding its Petersson inner product against a
parabolic series of positive index recovers the corresponding
Fourier coefficient up to a nonzero constant. The orthogonal
complement of these series in the space of cusp forms is therefore
zero. This proves the assertion for $\ell>2$.

For general weight, take $g_0$ to be a product of $h$ distinct
factors $(E_4^3+\eta E_6^2)/(1+\eta)$, where $E_4,E_6$ are the
normalised Eisenstein series on $\SL(\ZZ)$. We exclude
$\eta=0,-1$ and the finitely many values for which the factor
vanishes at a pole of $F$. Each factor is then nonzero at both
elliptic orbits. By the valence formula it has a single simple
zero on the ordinary locus of $X(1)$, and distinct choices
of $\eta$ give distinct zeros.
Applying the first part to $g_0F$ and dividing by $g_0$ gives the
desired representation, the auxiliary principal parts at the zeros
of $g_0$ cancelling in the sum.
\end{proof}

For \eqref{eq:Glift}, take $\Gamma=\Mp(\ZZ)$ and $H\in\cH^{r,s}$.
Choose $\ell=\kappa+12h>2$ in Proposition~\ref{prop:series}.
When $r=s=0$ we also require $\ell/2\ge\kappa+b^-/2+s$.
For $r+s>0$ and $\kappa>2$ we may take $g_0=1$ and $\ell=\kappa$.
The kernel
\[
 \mathcal K(\tau,g)=y^{\kappa-\ell}
             \frac{\Theta_L(\tau,g;H)}{\overline{g_0(\tau)}}
\]
transforms with weight $\ell$. The weight $\kappa$ pairing of
$\Theta_L$ with $G/g_0$ equals the weight $\ell$ pairing of
$\mathcal K$ with $G$.

\begin{proposition}\label{prop:angular}
Write $\zeta=\varrho e^{\ii\theta}$. For
$F=\mathbb P_{\ell,-m}^{\mathfrak z}a/g_0$, the integral
\eqref{eq:Glift} equals
\begin{equation}\label{eq:angular}
 \frac{4h_{\mathfrak z}^\ell}{\omega_{\mathfrak z}}
 \FP\int_0^1 (1-\varrho^2)^{\ell-2}\varrho^{1-m}
 \int_0^{2\pi}\!
  \pair{(1-\zeta)^{-\ell}\mathcal K(X_{\mathfrak z}^{-1}(\zeta),g)}{a}
       e^{\ii m\theta}\dd\theta\dd\varrho ,
\end{equation}
where near $\varrho=0$ we integrate in $\theta$ first. For
$F=P_{\ell,n}b/g_0$, it equals
\begin{equation}\label{eq:strip}
 \FP_T\int_0^T\int_0^1
     \pair{\mathcal K(\tau,g)}{q^n b}\, y^{\ell-2}\dd x\dd y .
\end{equation}
\end{proposition}

\begin{proof}
Use the same cutoffs in every translate. Normal convergence on
compact truncations and finiteness of the stabiliser at the
incident pole justify changing variables term by term. The elliptic
domain unfolds to a disc sector and
the parabolic domain to a translation strip, both retaining
translates of the excised regions. On the disc,
\[
 y=h_{\mathfrak z}\frac{1-\varrho^2}{|1-\zeta|^2},\qquad
 \frac{\dd x\dd y}{y^2}=\frac{4\varrho\dd\varrho\dd\theta}{(1-\varrho^2)^2}.
\]
Conjugating $\zeta^{-m}$ supplies the angular factor
$e^{\ii m\theta}$, and Taylor expansion of the remaining factor
shows that the angular integral is $O(\varrho^m)$ near the centre.
By stabiliser invariance, the sector integral is
$1/\omega_{\mathfrak z}$ of the disc integral.

To remove the remaining cuts, estimate the invariant norm
$y^{\ell/2}\|\mathcal K\|$. In a reduced cusp it is bounded by the
exponential decay of the kernel if $r+s>0$, and by our choice of
$\ell$ if $r=s=0$. On the compact part, the only additional
singularities are simple poles in $\bar\tau$ coming from
$1/\bar g_0$. Taking small disjoint hyperbolic balls around the
translates of these simple zeros and using local integrability
shows that $y^{\ell/2}\|\mathcal K\|$ has uniformly bounded
integral over hyperbolic balls of fixed radius.

A band $a<1-\varrho^2<2a$ has hyperbolic area $O(a^{-1})$ and can
be covered by $O(a^{-1})$ balls of fixed radius with bounded
overlap, giving an absolute contribution $O(a^{\ell/2-1})$. The
same bound holds on $a<y<2a$ in the strip, where $q^n$ is bounded.
Since $\ell>2$, the dyadic sums converge. Near the top of the
strip in \eqref{eq:strip}, the Fourier expansion of $1/g_0$
converges for large $y$, and horizontal integration retains only
matching frequencies with the finite parts of Section~\ref{sec:reg}.
Thus the omitted regions have vanishing contribution, as
required in \cite[Appendix~A.4]{BMMF}.
\end{proof}

When $\ell=\kappa$ and $g_0=1$, take
$F=\mathbb P_{\kappa,-m}^{\mathfrak z}a$ in \eqref{eq:ellres}.
Its only pole modulo the group gives
\begin{equation}\label{eq:singlepole}
 \overline{2\pi\ii\Res_{\Gamma,\mathfrak z}(F,B)}
 =-\frac{4\pi h_{\mathfrak z}}{\omega_{\mathfrak z}}\,
 \overline{a\cdot[\zeta^{m-1}]
             (1-\zeta)^{\kappa-2}B(X_{\mathfrak z}^{-1}(\zeta))} ,
\end{equation}
where $B$ may be taken from Theorem~\ref{thm:Gmain} or
Theorem~\ref{thm:Gprojection}. The first two coefficients are
$B(\mathfrak z)$ and
$(2-\kappa)B(\mathfrak z)+2\ii h_{\mathfrak z}\partial_\tau B(\mathfrak z)$.

For the parabolic series with $r+s>0$ and $\kappa>2$, horizontal
integration in \eqref{eq:strip} yields, off the incident cycles,
\[
 \Phi_L(P_{\kappa,n}b;H)(g)
 =\lim_{\epsilon\to0^+}
 \sum_{\substack{\lambda\in L',\,\lambda\ne0\\Q(\lambda)=n}}
 \overline{b_{\lambda+L}} H(\lambda^+,\lambda^-)
 \int_\epsilon^\infty y^{r+b^+/2-2}e^{-4\pi Q_+(\lambda)y}\dd y .
\]
The majorant on $Q(\lambda)=n$ gives absolute convergence for
fixed $\epsilon$. The strip estimate justifies the limit even
for $n<0$. The cosets in \eqref{eq:parP} identify the two
central signs.

For $m\in\ZZ+Q(\nu)$, the horizontal period $c_\nu(m;y)$ of
$F_\nu(\tau)e(-m\tau)$ is constant between successive pole
heights, but higher Laurent coefficients can contribute point
masses and their derivatives. We therefore define $c_\nu(m;y)$ as
a distribution on $\RR_{>0}$ via the circular finite part
\[
 \varphi\longmapsto
 \FP\int_{\ZZ\backslash\HH}
 F_\nu(\tau)e(-m\tau)\varphi(y)\dd x\dd y,
 \qquad \varphi\in C_c^\infty(\RR_{>0}),
\]
where we use a bilinear pairing. In this notation
\cite[Lemma~6.1]{BMMF} takes the following form.

\begin{lemma}\label{lem:horizontal}
On the positive half-line,
\begin{equation}\label{eq:horizontal}
 c_\nu(m;y)=c_\nu(m)+2\pi\ii\sum_{p\bmod\ZZ}
 \sum_{a=1}^{m_p}\frac{(\ii/2)^{a-1}}{(a-1)!}\,
 \beta_{p,a}(F_\nu,m)\partial_y^{a-1}\mathbf1_{y<h_p}.
\end{equation}
If $K$ is smooth and compactly supported and
$I(h)=\int_0^h K(y)\dd y$, then
\[
 \int_0^\infty\overline{c_\nu(m;y)}K(y)\dd y
   =\overline{c_\nu(m)} I(\infty)+\mathcal E_m(F_\nu,I) .
\]
\end{lemma}
\begin{proof}
Away from the pole heights, integrating around a rectangle whose
upper edge lies above all poles yields
\begin{equation}\label{eq:rectangle}
 c_\nu(m;y)=c_\nu(m)+2\pi\ii\sum_{h_p>y}\beta_{p,1}(F_\nu,m).
\end{equation}
At a pole $p$, \cite[Lemma~A.1]{BMMF} gives the distributional
identity
\[
 \FP\,(\tau-p)^{-a}=
 \frac{(-1)^{a-1}}{(a-1)!}\partial_\tau^{a-1}(\tau-p)^{-1}.
\]

On a compact band of the translation cylinder, subtract the
corresponding derivatives of $\pi\cot(\pi(\tau-p))$, whose
horizontal period is $2\pi\ii(\mathbf1_{y<h_p}-1/2)$. Under
horizontal integration, $\partial_\tau$ acts as
$-(\ii/2)\partial_y$. The remaining holomorphic period is
constant, and comparing with \eqref{eq:rectangle} gives
\eqref{eq:horizontal}. Conjugating and integrating by parts yields
the coefficients in \eqref{eq:polefunctional}.
\end{proof}

Thus a double pole gives a step term together with the point mass
$\pi\beta_{p,2}(F_\nu,m)\delta_{h_p}$. Expanding
$(2\ii h_p)^\kappa(\tau-\bar p)^{b-\kappa}(\tau-p)^{-b}$ at $p$
expresses the Laurent coefficients in the elliptic notation of
\eqref{eq:ellprincipal} as
\begin{equation}\label{eq:beta}
 \beta_{p,a}(F_\nu,m)=e(-mp)\sum_{b\ge a}(a_{p,b})_\nu
  \sum_{j=a}^b
  \binom{b-\kappa}{b-j}(2\ii h_p)^j
           \frac{(-2\pi\ii m)^{j-a}}{(j-a)!}.
\end{equation}

When $\kappa>2$ is an integer, the seed of an elliptic Poincar\'e
series is rational in $\tau$ and its horizontal period can be
computed by residues. Take $\Gamma=\Mp(\ZZ)$ and
$F=\mathbb P_{\kappa,-b}^{\mathfrak z}a$. For
$p=\gamma\mathfrak z$ with $\gamma=\mat{*}{*}{c}{d}$, put
\[
 a_{p,b}=(c\mathfrak z+d)^\kappa
 \left(\frac{c\overline{\mathfrak z}+d}{c\mathfrak z+d}\right)^b
                 \rho(\gamma)a,\qquad
 R_p(\tau)=(2\ii h_p)^\kappa
       \frac{(\tau-\bar p)^{b-\kappa}}{(\tau-p)^b}a_{p,b}.
\]
Stabiliser invariance makes $a_{p,b}$ independent of $\gamma$, and
the only possible pole of $R_p$ apart from $p$ is $\bar p$.

\begin{proposition}\label{prop:reflection}
For $m\in\ZZ+Q(\nu)$ with $m>0$,
\begin{equation}\label{eq:reflection}
 c_\nu(m)=-2\pi\ii\sum_{p\bmod\ZZ}
 \left(\beta_{p,1}(F_\nu,m)
     +\Res_{\tau=\bar p}\big((R_p)_\nu(\tau)e(-m\tau)\big)\right).
\end{equation}
The paired residues are absolutely summable, and the second
residue vanishes whenever $b\ge\kappa$.
\end{proposition}

\begin{proof}
The identities
\[
 X_p(\gamma\tau)=
  \frac{c\overline{\mathfrak z}+d}{c\mathfrak z+d}
                          X_{\mathfrak z}(\tau),\qquad
 1-X_p(\gamma\tau)=
  \frac{c\tau+d}{c\mathfrak z+d}(1-X_{\mathfrak z}(\tau))
\]
identify the summand indexed by $\gamma^{-1}$ with $R_p$. Since
$a_{p+j,b}=\rho(T)^j a_{p,b}$, summing over integer translates of
$p$ turns the period above all poles into an integral along a
horizontal line. For fixed $m$, the absolute integral for each $p$
is $O(h_p^{\kappa/2})$, since $\|a_{p,b}\|\ll h_p^{-\kappa/2}$ and
the remaining rational factor on that line is
$O((1+|x-\operatorname{Re}p|)^{-\kappa})$. The sum of
$h_p^{\kappa/2}$ converges by comparison with the Eisenstein
series at $\mathfrak z$. Closing each contour downwards gives the
clockwise residue sum \eqref{eq:reflection}.
\end{proof}

When $b\ge\kappa$, the first-order Laurent terms in
$\overline{c_\nu(m)}I(\infty)+\mathcal E_m(F_\nu,I)$ therefore
combine into
\[
 2\pi\ii\sum_{p\bmod\ZZ}\overline{\beta_{p,1}(F_\nu,m)}
                            \big(I(\infty)-I(h_p)\big),
\]
while the higher Laurent coefficients multiply the endpoint
derivatives. Thus \eqref{eq:reflection} gives the Fourier
expansion of the lift directly from the original meromorphic
Poincar\'e series.

\section{Fourier expansion at a rational isotropic line}
\label{sec:unfold}

Let $z\in L$ be a primitive isotropic vector, choose $z'\in L'$
with $(z,z')=1$, set $z'_0=z'-Q(z')z$ and put
$L_1=L\cap z^\perp\cap(z')^\perp$. Choosing an integer $a>0$ with
$az'_0\in L$, we pass to the finite-index sublattice
\[
 M=(\ZZ z+\ZZ az'_0)\perp L_1\subseteq L,\qquad
 M'=(a^{-1}\ZZ z+\ZZ z'_0)\perp L_1' ,
\]
which decouples the two isotropic coordinates for Poisson
summation even when no unimodular hyperbolic plane splits off at
this cusp.

For any full-rank inclusion $M\subseteq L$, the quotient $I=L/M$
is isotropic in $D_M$, with $I^\perp=L'/M$ and $D_L=I^\perp/I$.
The map
\begin{equation}\label{eq:cosets}
 \ve_{\gamma+I}\longmapsto\sum_{\delta\in I}\ve_{\gamma+\delta}
               \qquad(\gamma\in I^\perp)
\end{equation}
intertwines the Weil representations. $Q$ is constant modulo $\ZZ$
on each coset of $I$ in $I^\perp$, giving equivariance for $T$,
while for $S$ the finite sum over $I$ vanishes off $I^\perp$ and
$|D_M|=|I|^2|D_L|$ supplies the normalisation. For $\mu\in D_M$,
we denote by $F_\mu$ the corresponding component of the image of
$F$ under \eqref{eq:cosets},
\[
 F_\mu=\begin{cases}
 F_{\mu+I},&\mu\in I^\perp,\\
 0,&\mu\notin I^\perp ,
 \end{cases}
 \qquad \mu\in D_M,
\]
and adopt the same convention for $c_\mu(m)$. Summing over cosets
on each truncation gives
\begin{equation}\label{eq:liftup}
 \Phi_L(F;P)=\Phi_M\Big(\sum_{\mu\in D_M}\ve_\mu\otimes F_\mu;P\Big).
\end{equation}

Write $\lambda=A z+\nu-bz'_0\in M'$ with
$A\in a^{-1}\ZZ$, $b\in\ZZ$ and $\nu\in L_1'$, so that
$Q(\lambda)=Q(\nu)-Ab$ and the class of $\lambda$ is indexed by
$(j,\nu+L_1,b\bmod a)$ with $A\in j/a+\ZZ$. Fix a frame $v_1$ for
$L_1$, of signature $(b^+-1,b^--1)$, let
$g_1\in\mathrm O((L_1)_\RR)$, and write
$(\xi^+,\xi^-)=v_1(g_1^{-1}\xi)$ for $\xi\in(L_1)_\RR$. At
$(u,t,g_1)$ with $u\in(L_1)_\RR$ and $t>0$, we take the frame for
$L$ given by
\begin{equation}\label{eq:Gcusp}
\begin{split}
 \lambda^+&=\left((\nu-bu)^+,
        \frac{A-(\nu,u)+bQ(u)-bt^2}{\sqrt2\,t}\right),\\
 \lambda^-&=\left((\nu-bu)^-,
        \frac{A-(\nu,u)+bQ(u)+bt^2}{\sqrt2\,t}\right).
\end{split}
\end{equation}
These coordinates preserve $Q$ and arise from the frame at
$(0,1,1)$ via the unipotent and Levi actions of \cite[\S5.1]{MS}
with $z'_0$ isotropic, since the inverse unipotent action sends
$(A,\nu,b)$ to $(A-(\nu,u)+bQ(u),\nu-bu,b)$ and the inverse
dilation sends $(A,b)$ to $(A/t,bt)$. Translations by $L_1$ act
trivially on $D_M$, so the horizontal frequencies lie in $L_1'$.

In the row $b=0$ we use the finite Fourier transforms of the input
components
\begin{equation}\label{eq:Ginput}
 F_{\nu,n}(\tau)=\sum_{j\bmod a} e(nj/a)\,
                           F_{j,\nu,0}(\tau),\qquad
 F_{L_1}(\tau)=\sum_{\nu\in D_{L_1}}\ve_\nu\otimes F_{\nu,0}(\tau) ,
\end{equation}
with the class of $\nu$ left implicit. Here $F_{L_1}$ transforms
with type $\rho_{L_1}$ by the adjoint of \eqref{eq:cosets} for the
even overlattice $(\ZZ z+\ZZ z'_0)\perp L_1$ of $M$. Put
$c_{\nu,n}(m)=[q^m]F_{\nu,n}$.

Write $X=(X',X_0)$ and $Y=(Y',Y_0)$, where $X_0,Y_0$ are the last
coordinates in \eqref{eq:Gcusp}. For a polynomial $P$ of bidegree
$(r,s)$, use the heat polynomial $P_y$ of \eqref{eq:heatpoly} to
set
\begin{align}
 P_h(X',Y')&=
   (\partial_{X_0}^h\partial_{Y_0}^h P)(X',0,Y',0),
                                      \label{eq:Gcross}\\
 \mathcal P_{n,\nu}(y;t)&=
 \left[\exp\left(\frac{(\partial_{X_0}+\partial_{Y_0})^2}
                          {8\pi y}\right)P_y\right]
 \left(\nu^+,\frac{\ii nt}{\sqrt2\,y},
       \nu^-,\frac{\ii nt}{\sqrt2\,y}\right).
                                      \label{eq:Gmoment}
\end{align}
The pure derivatives in $X_0,Y_0$ cancel those in $P_y$, while the
mixed derivatives produce $P_h$ of bidegree $(r-h,s-h)$ in the
zero row. For $P\in\cH^{r,s}$ we have $P_y=P$, so
\eqref{eq:Gmoment} reduces to \eqref{eq:Gharmonic}. For general
$P$ we substitute \eqref{eq:Gmoment} into \eqref{eq:GI} with the
same $\sigma=r+(b^+-3)/2$. Each monomial $C y^{-j}$ of
$\mathcal P_{n,\nu}$ contributes a multiple of \eqref{eq:IG},
whose complete integral for $Q_+(\nu)>0$ is
\begin{equation}\label{eq:Gcomplete}
 2C\left(\frac{n^2t^2}{4 Q_+(\nu)}\right)^{(\sigma-j)/2}
          K_{\sigma-j}\big(4\pi nt\sqrt{Q_+(\nu)}\big)
\end{equation}
by the integral representation in Appendix~\ref{app:bessel}.

\begin{theorem}\label{thm:Gfourier}
Suppose $t^2>m_\infty$ and the point lies off the contributing
cycles. In the frame \eqref{eq:Gcusp}, the lift $\Phi_L(F;P)$
equals
\begin{equation}\label{eq:Gfourier}
\begin{split}
 &t\sum_{h=0}^{\min(r,s)}\frac{\Phi_{L_1}(F_{L_1};P_h)(g_1)}
                                      {(4\pi)^h h!}\\
 &\quad+2t\sum_{n\ge1}\sum_{\nu\in L_1'}
 e\big(n(\nu,u)\big)
 \left(
 \mathbf1_{Q_+(\nu)>0}\overline{c_{\nu,n}(m)}
                    \mathcal I_{n,\nu}(\infty;t)
    +\mathcal E_m(F_{\nu,n},\mathcal I_{n,\nu})\right)\\
 &\quad+2t\!\sum_{\substack{\nu\in L_1'\\Q_+(\nu)=0\\
                               Q(\nu)\ge-m_\infty}}
 \FP_T\sum_{n\ge1}e\big(n(\nu,u)\big)
                \overline{c_{\nu,n}(m)}\mathcal I_{n,\nu}(T;t),
 \qquad m=Q(\nu),
\end{split}
\end{equation}
where terms with a zero indicator are omitted. In the last line
we sum over $n$ at fixed $T$ before taking $\FP_T$ by
\eqref{eq:Gmellin}. The lift on $L_1$ in
the first line uses the same cutoff $T$, even when $g_1$ lies
on a cycle for $L_1$. If $L_1$ has rank zero, only the zero
vector occurs in its theta series.

With the two terms in parentheses grouped for each $(n,\nu)$, the
middle line converges normally together with all its derivatives
on compact sets where the contributing nonzero vectors with
vanishing positive projection are fixed. Here the derivatives
are tangential to this locus.
\end{theorem}

At a fixed nonzero frequency $\lambda$ there are only finitely
many pairs with $n\nu=\lambda$. If $Q_+(\lambda)>0$, only the
middle line of \eqref{eq:Gfourier} contributes. For $a=1$,
\eqref{eq:Gcomplete} and \eqref{eq:Gharmonic} now give
\eqref{eq:Gfirst}, proving Theorem~\ref{thm:Gfirst}.

Using the positive sign in the partial Fourier transform and the
Schwartz function of \eqref{eq:schwartz}, define the $(b,n)$ row
in component $(j,\mu,b_0)$ by
\begin{equation}\label{eq:rows}
 (\theta_{b,n}(\tau))_{j,\mu,b_0}=
 \mathbf1_{b\equiv b_0\ (a)}\,e(-nj/a)
  \sum_{\nu\in\mu+L_1}
       \int_\RR\varphi_\tau(Az+\nu-bz'_0)e(nA)\dd A,
\end{equation}
so that $\Theta_M=\sum_{b,n\in\ZZ}\theta_{b,n}$ by Poisson
summation on $j/a+\ZZ$.

\begin{lemma}\label{lem:rows}
With respect to the slash operator of weight $\kappa$ and type
$\rho_M$,
\[
 \theta_{b,n}|T=\theta_{b,n-b},\qquad
 \theta_{b,n}|S=\theta_{-n,b}.
\]
For $b=0$, the integral in \eqref{eq:rows} equals
\begin{equation}\label{eq:zerob}
 t y^{(b^--1)/2+s}\mathcal P_{n,\nu}(y;t)
 e\big(n(\nu,u)+\tau Q_+(\nu)+\bar\tau Q_-(\nu)\big)
                         e^{-\pi n^2t^2/y}.
\end{equation}
\end{lemma}
\begin{proof}
The $T$-action follows from $Q(\nu)-Ab$ and the diagonal action on
components. For $S$, the outer pairing is $-Ab'-A'b$, so Fourier
inversion in $A$ forces $b'=-n$ in \eqref{eq:schwartz} and leaves
$e(bA')$. On $L_1$ this gives the usual finite Weil transform,
while on the hyperbolic plane the finite transform of the $(-n,b)$
row yields
\[
 \frac1a\sum_{j'\bmod a}e((b_0-b)j'/a)
                       =\mathbf1_{b\equiv b_0\ (a)}
\]
with phase $e(-nj/a)$, establishing the second identity. When
$b=0$, the last two coordinates in \eqref{eq:Gcusp} coincide, and
the Gaussian moment formula of Appendix~\ref{app:mellin} produces
\eqref{eq:zerob}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Gfourier}]
In the $(0,0)$ row, the mixed derivatives in \eqref{eq:Gmoment}
produce the polynomials \eqref{eq:Gcross} weighted by
$(4\pi y)^{-h}/h!$, while the remaining heat operator and the
factor $y^{(b^--1)/2+s-h}$ match those for $L_1$. By
\eqref{eq:Ginput}, integrating $\theta_{0,0}$ gives the first line
of \eqref{eq:Gfourier}.

By Lemma~\ref{lem:rows} the modular group acts on $(-b,n)$ by
right multiplication, as on a bottom row. Thus $\gcd(b,n)>0$
indexes the nonzero orbits, and the two signs contribute equally
by the central relation. For $n>0$, since
\[
 e(\tau Q_+(\nu)+\bar\tau Q_-(\nu))\,\overline{F_{\nu,n}(\tau)}
 =e^{-4\pi y Q_+(\nu)}
                    \overline{F_{\nu,n}(\tau)e(-m\tau)},
\]
the orbit of $(0,n)$ at height $T$ contributes
$2t\,e(n(\nu,u))$ times
\begin{equation}\label{eq:striprow}
 \int_0^T\overline{c_{\nu,n}(m;y)}
      \mathcal P_{n,\nu}(y;t)e^{-4\pi yQ_+(\nu)-\pi n^2t^2/y}
                                  y^{\sigma-1}\dd y
\end{equation}
for each $\nu$, where $c_{\nu,n}(m;y)$ is the distribution of
Lemma~\ref{lem:horizontal} for $F_{\nu,n}$. If $Q_+(\nu)>0$
we may let $T$ tend to infinity. If $Q_+(\nu)=0$, we keep
the same $T$ for all $n$ and apply $\FP_T$ to their sum.

We justify unfolding first for $t^2>2m_\infty$. At finite
cutoffs, the unfolded domain is the strip $0\le x\le1$, $y\le T$,
with all nontrivial translates of the cusp neighbourhood and all
translates of the polar discs excised. Because partial Fourier
transformation preserves the Schwartz space, \eqref{eq:rows} and
its derivatives converge normally on every compact truncation, and
the changes of variable preserve the circular finite parts.

Fix small hyperbolic discs about the poles that are disjoint on
the quotient. Only $O(v^{-1})$ lifted discs meet a band
$v<y<2v$ ($0<v<1$) on the cylinder. They have fixed hyperbolic
areas and lie within a slightly wider band of area $O(v^{-1})$. In
the coordinate $(\tau-p)/h_p$, modularity bounds the Laurent
coefficients by a fixed power of $h_p^{-1}$, and Taylor
subtraction gives the same bound for the finite parts in terms of
finitely many derivatives of the test function. In particular, for
any input component $f$,
\begin{equation}\label{eq:betabound}
 \|\beta_{p,j}(f,m)\|\ll
        (1+h_p^{-1}+|m|)^C e^{2\pi m h_p},
\end{equation}
and only finitely many distinct components arise as $\nu$ and $n$
vary in \eqref{eq:Ginput}.

Outside these discs, reduction to $\cF$ bounds $F$ by a power of
$y^{-1}$ times $e^{2\pi m_\infty/y}$ for small $y$, while before
horizontal integration the Gaussian in \eqref{eq:zerob} has
modulus $\exp(-\pi n^2t^2/y-2\pi y(Q_+(\nu)-Q_-(\nu)))$. On a
smooth dyadic partition, each band (including its disc finite
parts) contributes at most
\[
 (1+v^{-1}+n+\|\nu\|)^C
     \exp\big(-c(n^2/v+v\|\nu\|^2)\big)
\]
for some $c>0$ locally uniform on $t^2>2m_\infty$, where
$\|\cdot\|$ is any fixed Euclidean norm. Differentiation only
increases the exponent $C$. This bound is summable over bands,
$n\ge1$ and $\nu\in L_1'$, while the omitted nontrivial cusp
translates lie below $1/T$, avoid the polar discs for large $T$
and have vanishing limit.

For $y\ge y_0$ with $y_0$ above all poles, we integrate in $x$
first. When $m\ge-m_\infty$ and $\|\nu\|$ is large, combining
$2Q_+(\nu)=Q_+(\nu)-Q_-(\nu)+m$ with
$\|c_{\nu,n}(m)\|\ll e^{2\pi y_0m}$ yields exponential decay in
$y\|\nu\|^2+n^2/y$. For the finitely many remaining vectors with $Q_+(\nu)>0$,
the summands decay exponentially in $y+n^2/y$. We keep the
common cutoff for those with $Q_+(\nu)=0$. The bounds
justify summation and unfolding as in \cite[Appendix~A.4]{BMMF}.
We now apply Lemma~\ref{lem:horizontal} to \eqref{eq:striprow}
and use \eqref{eq:Gmellin} for the common cutoff. This proves
\eqref{eq:Gfourier} for $t^2>2m_\infty$.

To extend to the full range $t^2>m_\infty$, we treat $m\le0$ and
$m>0$ separately. When $m\le0$, the factor $e^{2\pi m h_p}$ in
\eqref{eq:betabound} is at most $e^{2\pi my}$ on $0<y\le h_p$,
which combines with $e^{-4\pi yQ_+(\nu)}$ to give at most
$\exp(-2\pi y(Q_+(\nu)-Q_-(\nu)))$. Reserving part of
$e^{-\pi n^2t^2/y}$ to sum the powers of $h_p^{-1}$ over
$h_p\ge y$ leaves $O(e^{-cn\|\nu\|})$ for $\nu\ne0$, and
$O(e^{-cn^2})$ for $\nu=0$ since the pole heights are bounded
above. The same estimates apply to endpoint derivatives. A nonzero
complete coefficient with $m\le0$ forces $m\ge-m_\infty$, so for
large $\|\nu\|$ the bound follows directly from
\eqref{eq:Gcomplete}.

When $m>0$, we have $Q_+(\nu)\ge m$ and
$2Q_+(\nu)\ge Q_+(\nu)-Q_-(\nu)$. On a compact subinterval of $t^2>m_\infty$,
$m_\infty/t^2$ stays bounded away from $1$. Since
$m/Q_+(\nu)\le1$, we can choose $\epsilon>0$ such that
\[
 m v+m_\infty/v\le 2(1-2\epsilon)t\sqrt{Q_+(\nu)}
\]
on a small relative interval about $t/\sqrt{Q_+(\nu)}$.
For large $Q_+(\nu)$ the interval has length comparable to
$Q_+(\nu)^{-1/2}$ and meets at most $O(\sqrt{Q_+(\nu)})$ pole
heights, by the disc count. Deleting intervals of radius
$Q_+(\nu)^{-3/2}$ about the nearby pole heights removes a total
length $O(Q_+(\nu)^{-1})$. We can therefore choose a height $v$
at distance $\gg v^3$ from every pole height. Reduction and the
Laurent expansions at the poles give
\[
 \|c_{\nu,n}(m;v)\|\ll(1+Q_+(\nu))^C e^{2\pi(mv+m_\infty/v)}.
\]
By \eqref{eq:rectangle}, $c_{\nu,n}(m)$ equals the shifted
period $c_{\nu,n}(m;v)$ minus $2\pi\ii$ times the sum of the
residues above $v$. Thus in \eqref{eq:Gfourier} each residue
at $p$ with $h_p>v$ now multiplies $\mathcal
I_{n,\nu}(h_p;t)-\mathcal I_{n,\nu}(\infty;t)$.
The integral is over $y\ge h_p$, where $2\pi m h_p\le2\pi my$.
The Gaussian therefore gives exponential decay in
$n\sqrt{Q_+(\nu)}$. The same bound holds for the endpoint
derivatives, of which there are $O(1+v^{-1})$ above $v$.

For $h_p\le v$, the polar growth is at most $e^{2\pi mv}$.
We reserve a small fraction of the Gaussian to sum over poles
and integrate the polynomial factors. The inequality
\[
 \pi n^2t^2/y+4\pi y Q_+(\nu)\ge4\pi nt\sqrt{Q_+(\nu)}
\]
shows that the remaining fraction $1-\epsilon$ gives
$O(e^{-cn\|\nu\|})$ for these poles and the shifted period
combined. For bounded nonzero $\nu$ any fixed regular height
suffices. All estimates persist under differentiation, and for
large vectors they extend to small complex neighbourhoods of the
coordinates by the uniform positive-definite bound on
$Q_+(\nu)-Q_-(\nu)$ and the strict margins above. The finitely
many vectors with $Q_+(\nu)=0$ and $Q(\nu)\ge-m_\infty$ contribute
their constant periods to the final line of \eqref{eq:Gfourier}.

Finally, $\lambda^+=0$ in \eqref{eq:Gcusp} forces
$-Q(\lambda)\ge b^2t^2$, so for $t^2>m_\infty$ only $b=0$ can
contribute a cycle, and its incidence is independent of $t$. For
fixed $u,g_1$ off these cycles, the lift and the grouped series
are therefore real analytic in $t$ throughout $t^2>m_\infty$,
provided the last line of \eqref{eq:Gfourier} is real analytic in
$t$.

For the last line, substitute \eqref{eq:Ginput} at $Q_+(\nu)=0$
and expand $\mathcal P_{n,\nu}(y;t)$ in $y^{-1}$ and $n$. A
monomial $y^{-j}n^h$ gives \eqref{eq:Gmellin} of
Appendix~\ref{app:mellin} with $\theta=(\nu,u)-l/a$ and
$\delta=\sigma-j$, multiplied by
\[
 2t\,\overline{c_{l,\nu,0}(m)}
          [y^{-j}n^h]\mathcal P_{n,\nu}(y;t).
\]
Only finitely many $\nu$ occur, since $Q_+(\nu)=0$ and
$m\ge-m_\infty$ imply $-Q_-(\nu)=-Q(\nu)\le m_\infty$.
Each constant term is real analytic for $t>0$. This completes the continuation to
$t^2>m_\infty$.
\end{proof}

For a fixed nonzero frequency, the polar contribution in
\eqref{eq:Gfourier} is $O(e^{-ct^2})$ as $t\to\infty$ for some
$c>0$, since only finitely many divisors $n$ occur, all heights
$h_p$ are bounded above and \eqref{eq:betabound} costs only powers
of $h_p^{-1}$ at small heights. Summing the resulting Gaussians
over $n$ yields the same bound at $\nu=0$.

\begin{corollary}\label{cor:Ggrowth}
Fix a compact set of frames $g_1$ for $L_1$ avoiding the loci
$Q_+(\nu)=0$ for nonzero $\nu$ with $-m_\infty\le Q(\nu)<0$ and
$c_{l,\nu,0}(Q(\nu))\ne0$ for some $l$. As $t\to\infty$, the lift
equals the sum of its zero row, a finite linear combination of
terms
\[
 t^{1+h+2(\sigma-j)},\qquad
 t^{1+h+2(\sigma-j)}\log t,
\]
and an error $O(e^{-ct})$ for some $c>0$. The powers and
coefficients are those of \eqref{eq:Gmellin} at $\nu=0$. The
bound for the error is uniform in $u$ and holds after any fixed
number of differentiations in the cusp coordinates.
\end{corollary}
\begin{proof}
In \eqref{eq:Gmoment}, every power $n^h$ is accompanied by $t^h$.
The gamma and Dirichlet factors in \eqref{eq:Gmellin} cannot
simultaneously have poles at $z=0$, as that would require
$\delta\in\ZZ_{\ge0}$ and $-2\delta-h=1$. This establishes the
form of the leading terms. For nonzero $\nu$ with $m\ge-m_\infty$
and a nonzero matching coefficient, $Q_+(\nu)\gg\|\nu\|^2$
uniformly on the chosen compact set (by $2Q_+=Q_+-Q_-+m$ for large
vectors and compactness for the rest). Applying the shifted-period
estimate from the proof of Theorem~\ref{thm:Gfourier} at a fixed
large height $t_0$, the excess Gaussian in $t^2-t_0^2$ for
$t\ge2t_0$ combines with a reserved fraction of
$e^{-4\pi yQ_+(\nu)}$ to give $e^{-c tn\|\nu\|}$. When no complete
term is present, the upper endpoints are bounded, so the majorant
bound handles $m\le0$ and the same shifted-period estimate handles
$m>0$ (neither requires a nonzero complete coefficient). The polar
term at $\nu=0$ is $O(e^{-ct^2})$, and all bounds absorb the
polynomial factors produced by differentiation.
\end{proof}

\section{Polynomial components, Weyl chambers and products}
\label{sec:weyl}

Suppose $b^+\ge2$ and $s=0$. For $0\le j\le r$, choose
$h_j\in\cH^j(\RR^{b^+-1})$ and set
\[
 P(X)=X_0^{r-j}h_j(X').
\]
The projections $\pr_+P$ span $\cH^r(\RR^{b^+})$. To see this,
decompose a polynomial first in $X'$ and replace each factor
$|X'|^{2l}$ by $(-X_0^2)^l$ modulo $|X|^2$. Every class has a
unique harmonic representative, given by
\eqref{eq:projectionexplicit} in Appendix~\ref{app:kernels}.

For this monomial, the moment \eqref{eq:Gmoment} is
$(\ii nt/(\sqrt2 y))^{r-j}h_j(\nu^+)$, so the zero row vanishes
unless $j=r$. Given $\lambda\in L_1'$ with $Q_+(\lambda)>0$, put
$\ell=j+(b^+-3)/2$. Substituting $\nu=\lambda/n$ into
\eqref{eq:Gcomplete} gives factors $n^{r-j}$ from the moment,
$n^{-j}$ from $h_j$ and $n^{2\ell}$ from the Bessel integral, so
the complete part of the $\lambda$-coefficient in the lift of $P$
is
\begin{equation}\label{eq:GMS}
\begin{split}
 &4t\left(\frac{\ii t}{\sqrt2}\right)^{r-j}
 \left(\frac{t}{2\sqrt{Q_+(\lambda)}}\right)^\ell
 h_j(\lambda^+) K_\ell(4\pi t\sqrt{Q_+(\lambda)})\\
 &\qquad{}\times
 \sum_{\substack{n>0\\\lambda/n\in L_1'}}
       n^{r+b^+-3}\,
                    \overline{c_{\lambda/n,n}(Q(\lambda)/n^2)} ,
\end{split}
\end{equation}
while its polar part is
\[
 2t\sum_{\substack{n>0\\\nu=\lambda/n\in L_1'}}
  \left(\frac{\ii nt}{\sqrt2}\right)^{r-j}h_j(\nu^+)
  \mathcal E_{Q(\nu)}\big(F_{\nu,n},
             I_\ell(4\pi Q_+(\nu),\pi n^2t^2;\cdot)\big).
\]
Subtracting the residue \eqref{eq:Gprojection} from the lift of
$P$ (or substituting \eqref{eq:projectionexplicit} directly into
\eqref{eq:Gmoment}) yields the lift of $\pr_+P$. For a holomorphic
cusp form, only \eqref{eq:GMS} and the possible zero row remain.
To compare the divisor exponent in \eqref{eq:GMS} with
\cite[Theorem 5.4]{MS}, note that before grouping equal
frequencies $\lambda=n\nu$ the summand at the end of their proof
carries $n^{r+(b^+-3)/2}$, and the identity
\[
 \frac{h_j(\nu^+)}{Q_+(\nu)^{\ell/2}}
   =n^{(b^+-3)/2}
      \frac{h_j(\lambda^+)}{Q_+(\lambda)^{\ell/2}}
 \qquad(\nu=\lambda/n)
\]
contributes a further factor upon grouping. This accounts for
the difference between \eqref{eq:GMS} and the grouped formula in
the statement of that theorem in the first arXiv version. The
two powers coincide for $b^+=3$.

We now specialise to $b^+=2$, $r=s=0$ and $E=\CC$. Here the zero
row is a scalar lift for $L_1$, of signature $(1,b^--1)$. Fix one
component of its positive cone and let $w$ vary over the
hyperboloid $(w,w)=1$ in that component, so that
$Q_+(\nu)=(\nu,w)^2/2$. Gradient and Hessian on the hyperboloid
are taken with respect to the metric $-(U,V)$ on tangent vectors.
In the tube coordinates of \cite[(1.1) and \S6]{BMMF}, the frame
\eqref{eq:Gcusp} corresponds to $Z=-u+\ii\sqrt2\,t w$, and
reversing the order of the pairing gives
$\Phi_L(F;1)(g)=\overline{\Phi^L(Z,F)}$. Set
\[
 \phi(w)=\Phi_{L_1}(F_{L_1};1)(w),\qquad
 \rho(w)=\phi(w)w-\nabla\phi(w),
\]
normalising the Weyl vector so that $(\rho(w),w)=\phi(w)$ and the
zero row in \eqref{eq:Gfourier} is $t(\rho(w),w)$. The Weyl
chambers are the connected components of the complement of the
locally finite wall arrangement $(\nu,w)=0$ ($Q(\nu)<0$) for which
some $c_{l,\nu,0}(Q(\nu))$ is nonzero. At a nonsplit cusp the sum
over $l$ may vanish even when individual coefficients do not, and
we retain such walls because of the separate phases in the product
below.

\begin{theorem}\label{thm:weyl}
Let $U,V$ be tangent to the hyperboloid at $w$. Identify the
tangent space with the negative subspace of $(L_1)_\RR$ at $w$.
Within a Weyl chamber, $\dd\rho(U)$ is tangent and
\begin{equation}\label{eq:weylsource}
\begin{split}
 (\dd\rho(U),V)
 &=\Hess\phi(U,V)+\phi(w)(U,V)\\
 &=-8\pi\,
 \overline{2\pi\ii\sum_p\Res_p\left(F_{L_1},y^{\kappa-2}
          \overline{\Theta_{L_1}(\cdot,w;Y\mapsto(Y,U)(Y,V))}\right)} ,
\end{split}
\end{equation}
where $\kappa=1-b^-/2$. For adjacent chambers $W_-,W_+$ and
points $w_\pm\in W_\pm$, the boundary values along their common
wall satisfy
\begin{equation}\label{eq:weyljump}
 \rho_+-\rho_-=-8\sqrt2\,\pi
 \sum_{\substack{\nu\in L_1'\\(\nu,w_-)<0<(\nu,w_+)}}
      \overline{c_{\nu,0}(Q(\nu))}\,\nu .
\end{equation}
In particular, $\rho$ is locally constant on each chamber whenever
$F_{L_1}$ is weakly holomorphic.
\end{theorem}

\begin{proof}
The ambient derivative of a tangent vector field $Z$ is
$\nabla_U Z-(U,Z)w$. For $Z=\nabla\phi$, the normal component
$(\dd\phi)(U)w$ cancels that of the derivative of $\phi(w)w$, and
pairing with $V$ gives the first equality in \eqref{eq:weylsource}.
For the second, Appendix~\ref{app:kernels} establishes
\begin{equation}\label{eq:weylkernel}
\begin{split}
 &\Hess\Theta_{L_1}(\tau,w;1)(U,V)+(U,V)\Theta_{L_1}(\tau,w;1)\\
 &\qquad=-8\pi R_{\kappa-2}\Theta_{L_1}(\tau,w;Y\mapsto(Y,U)(Y,V)).
\end{split}
\end{equation}
After multiplication by $T^{\kappa-2}$, the zero vector
contributes $T^{-1/2}$ on the top edge, so \eqref{eq:raisingstokes}
applies with no cusp term.

For each vector $\nu$ defining the wall, \eqref{eq:globalsingular}
on $L_1$ contributes
$-2\sqrt2\,\pi\,\overline{c_{\nu,0}(Q(\nu))}|(\nu,w)|$ to $\phi$.
Across the wall from $(\nu,w_-)<0$ to $(\nu,w_+)>0$, the
representing vector of $|(\nu,w)|$ jumps by $2\nu$, and $-\nu$
contributes equally since $c_{-\nu,0}=c_{\nu,0}$. The analytic
remainder has the same
first derivatives on both sides, giving \eqref{eq:weyljump}.
\end{proof}

The Weyl vector of \cite[Theorem~1.1(iv), (1.7)]{BMMF} represents
the linear part of the zero orbit in each chamber. Here $\rho(w)$
represents the differential of the whole zero orbit with respect
to $tw$. Its analytic part thus enters \eqref{eq:weylsource}.
With our pairing, the jump \eqref{eq:weyljump} is $8\sqrt2\,\pi$
times the complex conjugate of the jump in the companion paper.

In this signature, \eqref{eq:GI} becomes
\[
 \mathcal I_{n,\nu}(h;t)=I_{-1/2}(2\pi(\nu,w)^2,\pi n^2t^2;h).
\]
For $\nu\in L_1'$, set
$z_{\nu,l}=e\big((\nu,u)-l/a\big)\exp(-2\sqrt2\,\pi t|(\nu,w)|)$.
Below, products over $l$ run modulo $a$, and whenever $(\nu,w)=0$
inside a chamber with $\nu\ne0$, all its complete exponents vanish
and those factors are omitted.

\begin{theorem}\label{thm:weylproduct}
For $t^2>m_\infty$ and $w$ in a Weyl chamber,
\begin{equation}\label{eq:weylproduct}
\begin{split}
 e^{-\Phi_L(F;1)/2}
 ={}&e^{-t\phi(w)/2}
 (4\pi t^2e^{-\gamma_{\mathrm E}})^{\overline{c_{0,0,0}(0)}/2}
     \prod_{l\ne0}(1-e(-l/a))^{\overline{c_{l,0,0}(0)}}\\
 &{}\times\prod_{\nu\in L_1'}\bigg[
 \prod_{\substack{l\bmod a\\\nu\ne0}}
     (1-z_{\nu,l})^{\overline{c_{l,\nu,0}(Q(\nu))}}\\
 &\hspace{66pt}{}\times\exp\left(-t\sum_{n\ge1}
 e(n(\nu,u))\,\mathcal E_{Q(\nu)}(F_{\nu,n},\mathcal I_{n,\nu})\right)\bigg],
\end{split}
\end{equation}
where each binomial logarithm is defined by its power series (with
radial limits for constants of modulus $1$), and the logarithms
inside each bracket are added before summing over $\nu$. This sum
converges normally on compact subsets of the stated region.
\end{theorem}
\begin{proof}
Since $\sigma-1=-3/2$ in \eqref{eq:GI},
\[
 \mathcal I_{n,\nu}(\infty;t)=\frac{1}{nt}
       \exp(-2\sqrt2\,\pi nt|(\nu,w)|).
\]
Substituting \eqref{eq:Ginput} into \eqref{eq:Gfourier} and
dividing by $2$ produces $\sum_{n\ge1}z_{\nu,l}^n/n$ from the
complete integral. At $\nu=0$, \eqref{eq:weylmellin} of
Appendix~\ref{app:mellin} gives the constant binomials for
$l\ne0$ and the power of $4\pi t^2e^{-\gamma_{\mathrm E}}$ for
$l=0$. The remaining factors come from the zero row and polar
terms, with normal convergence supplied by the grouped estimate in
the proof of Theorem~\ref{thm:Gfourier}.
\end{proof}

To compare expansions across a wall, pair $(\nu,l)$ with
$(-\nu,-l)$. They share the same exponent, and the corresponding
term of $-t\phi/2$ from the proof of Theorem~\ref{thm:weyl} is
$2\sqrt2\,\pi t|(\nu,w)|$ times that exponent. Before taking powers we obtain
\[
 e^{2\sqrt2\,\pi t|(\nu,w)|}(1-z_{\nu,l})(1-z_{-\nu,-l})
 =2\big(\cosh(2\sqrt2\,\pi t(\nu,w))
             -\cos(2\pi((\nu,u)-l/a))\big),
\]
whose logarithm extends real analytically across the wall unless
$(\nu,u)-l/a\in\ZZ$ there, which by \eqref{eq:Gcusp} is precisely
when the point lies on the special cycle. The polar terms attached
to the finitely many vectors defining the wall are analytic across
it.

When the Fourier coefficients are real, pairing opposite vectors
and classes in \eqref{eq:weylproduct} recovers the norm formula
\cite[Theorem~1.3, (1.12)]{BMMF} with $Q(\operatorname{Im} Z)=t^2$.
If $F$ is also weakly holomorphic, the polar factors drop out and
the product reduces to absolute squares over $(\nu,w)>0$.

\section{Restriction and theta contraction}\label{sec:restriction}

Let $C$ be a positive-definite lattice of rank $c<b^-$ and suppose
$M=L_0\perp C(-1)\subseteq L$ has finite index. In the notation of
\eqref{eq:cosets}, the components $F_{\gamma,\delta}$ are indexed
by $(\gamma,\delta)\in D_{L_0}\oplus D_{C(-1)}$. Choose compatible
frames along the smaller symmetric space. For
$h\in\cH^j(\RR^c)$ set
\[
 \Theta_{C,\delta}(\tau;h)
     =\sum_{\lambda\in C+\delta} h(\lambda)q^{Q_C(\lambda)},\qquad
 (F\otimes\Theta_C(h))_\gamma(\tau)
     =\sum_{\delta\in D_C} F_{\gamma,\delta}(\tau)
                                      \Theta_{C,\delta}(\tau;h).
\]
Since $\rho_{C(-1)}$ is dual to $\rho_C$, this contraction in the
discriminant index has weight $\kappa+c/2+j$ and type $\rho_{L_0}$.

\begin{theorem}\label{thm:restriction}
For $H_0\in\cH^r(\RR^{b^+})\otimes\cH^{s-j}(\RR^{b^--c})$ with
$0\le j\le s$, restriction to $\mathrm O((L_0)_\RR)$ satisfies
\begin{equation}\label{eq:restrict}
 \Phi_L(F;H_0\bar h)(g_0\oplus 1)=
       \Phi_{L_0}(F\otimes\Theta_C(h);H_0)(g_0)
\end{equation}
as an identity of regularised values at the given frames, agreeing
with ordinary restriction wherever the larger lift is regular. The
cusp coefficients and interior principal parts of the contracted
input are given by
\begin{align*}
 [q^m](F\otimes\Theta_C(h))_\gamma
 &=\sum_{\delta\in D_C}\sum_{\lambda\in C+\delta}
 h(\lambda)c_{\gamma,\delta}(m-Q_C(\lambda)),\\
 [(\tau-p)^{-a}](F\otimes\Theta_C(h))_\gamma
 &=\sum_{\delta\in D_C}\sum_{b\ge a}
 [(\tau-p)^{-b}]F_{\gamma,\delta}\,
       \frac{\partial_\tau^{b-a}\Theta_{C,\delta}(p;h)}{(b-a)!}.
\end{align*}
\end{theorem}
\begin{proof}
In the split frame, the theta kernel for $M$ factors as a tensor
product whose second factor is
$y^{c/2+j}\overline{\Theta_C(\tau;h)}$, so pairing with $F$
contracts $\Theta_C(\tau;h)$ against $F_{\gamma,\delta}$ and
shifts the exponent of $y$ by $c/2+j$. Combined with
\eqref{eq:liftup}, this yields \eqref{eq:restrict} on every
truncation and hence in the constant term.

A vector in $C(-1)$ may define a cycle containing the entire
smaller symmetric space. In that case a transverse limit may
diverge, but the finite part at the restricted frame is still
defined. Multiplying the Fourier and Laurent expansions gives
the two coefficient formulas. Positive definiteness of $C$
makes the first sum finite at each index.
\end{proof}

Theorem~\ref{thm:restriction} extends the restriction formula of \cite[\S8]{MS} to
meromorphic inputs. Since contraction precedes the residue
calculation, a pole of order $m$ can introduce derivatives of
$\Theta_C$ up to order $m-1$. At the cusp, negative indices of
$F_{\gamma,\delta}$ can contribute to nonnegative indices of
the contracted form. Both effects occur in
Section~\ref{sec:examples}.

\section{The Bianchi case in signature \texorpdfstring{$(3,1)$}{(3,1)}}
\label{sec:bianchi}

We take the Hermitian lattices attached to the ideal classes,
the action of the Bianchi groups and the normalisation of the
theta kernel from \cite[\S\S2--4]{SWZZ}.

\subsection{The Hermitian model and the two Casimir operators}
\label{sec:geometry}

Let $F$ be an imaginary quadratic field
of discriminant $D<0$, with $\sqrt D=\ii\sqrt{|D|}$, ring of
integers $\OO$ and different $\mathfrak d$. Write $F_i$ for the
modular input attached to the $i$-th ideal class, choosing
integral ideals $\mathfrak c_i$ prime to $\mathfrak d$, one in
each class, with $\mathfrak c_1=\OO$ and $N_i=N(\mathfrak c_i)$.
On the rational space of Hermitian matrices over $F$, set
\begin{equation}\label{eq:lattice}
 Q_i(\lambda)=-\frac{\det\lambda}{N_i},\qquad
 M_i=\left\{\mat{N_i a}{\nu}{\bar\nu}{b}:
       a,b\in\ZZ,\ \nu\in\mathfrak c_i\right\}.
\end{equation}
This lattice has signature $(3,1)$, so each positive definite matrix
spans a negative line. Writing $K_i=\mathfrak c_i$ with quadratic
form $|\nu|^2/N_i$, we have $D_{M_i}=D_{K_i}$ and
$K_i'=\mathfrak c_i\mathfrak d^{-1}$.

With $\tr(z)=z+\bar z$, the polarisation of $Q_i$ on
$\lambda=\mat{a}{\nu}{\bar\nu}{b}$ and
$\mu=\mat{a'}{\nu'}{\bar\nu'}{b'}$ is
\[
 (\lambda,\mu)=\frac{-ab'-a'b+\tr(\nu\bar\nu')}{N_i}.
\]
The diagonal matrices $\mat{N_i}{0}{0}{0}$ and
$\mat{0}{0}{0}{-1}$ are isotropic with pairing $1$ and span a
unimodular hyperbolic plane whose orthogonal complement has dual
$N_i\overline{\mathfrak c_i}^{\, -1}\mathfrak d^{-1}
=\mathfrak c_i\mathfrak d^{-1}$, so $M_i'$ is obtained from
\eqref{eq:lattice} by replacing $\mathfrak c_i$ with $K_i'$.

Set $s=0$ and $r=k-1$ ($k\ge1$), so that $\kappa=k$ by
\eqref{eq:type}. Write $c_\nu(m)$ for the Fourier coefficients
of the weight $k$ form $F_i$ of type $\rho_{M_i}$, using the
subscript $\nu$ both for a vector and for its class. The central
relation reads $F_{i,-\nu}=(-1)^rF_{i,\nu}$. Since
$e(-(b^+-b^-)/8)=-\ii$ in $\rho_{M_i}(S)$, the multiplier descends
to $\SL(\ZZ)$. Any nonzero input invariant under all
automorphisms of $D_{M_i}$ must have odd weight $k$ because of
$\nu\mapsto-\nu$. The full-level construction in
Section~\ref{sec:full} uses even weight.

At $P=(u,t)\in\HH_3=\CC\times\RR_{>0}$, the negative line $v_i^-$
is spanned by $\mat{t^2+|u|^2}{u}{\bar u}{1}$ and its orthogonal
complement is $v_i^+$. Endow $\HH_3$ with the metric
$(|\dd u|^2+\dd t^2)/t^2$. For $g\in\GL(\CC)$, the action
$g\cdot\lambda=|\det g|^{-1}g\lambda g^*$ on negative lines
induces the action on $\HH_3$, and dividing the transformed matrix
by its lower-right entry recovers the representative of $gP$. If
$(c,d)$ is the bottom row of $g$, the height of $gP$ is
\[
 t(gP)=\frac{|\det g|\,t}{|cu+d|^2+|c|^2t^2}.
\]
The Bianchi group
\[
 \Gamma_i=\left\{\mat{a}{b}{c}{d}\in\GL(F):
  a,d\in\OO,\ b\in\mathfrak c_i,\ c\in\mathfrak c_i^{-1},\
                    ad-bc\in\OO^\times\right\}
\]
preserves $M_i$, because $\mathfrak c_i\bar{\mathfrak c}_i=N_i\OO$
and the conjugated diagonal entries lie in $N_i\ZZ$ and $\ZZ$,
respectively. Its action on $D_{M_i}$ permutes the basis of
$\CC[D_{M_i}]$ and commutes with the Weil representation.

At $P=(u,t)$, the isometric coordinates
$v_i(\lambda)=(x_1,x_2,x_3,x_4)$ given by
\begin{equation}\label{eq:coords}
\begin{split}
 x_1+\ii x_2&=\sqrt{2/N_i}(\nu-bu),\\
 x_3&=\frac{a-\tr(\nu\bar u)+b(|u|^2-t^2)}{\sqrt{2N_i}\,t},\\
 x_4&=\frac{a-\tr(\nu\bar u)+b(|u|^2+t^2)}{\sqrt{2N_i}\,t}
\end{split}
\end{equation}
satisfy $2Q_i(\lambda)=x_1^2+x_2^2+x_3^2-x_4^2$. Take the
spherical polynomial
\begin{equation}\label{eq:pk}
 p_k(x;X,Y)=
 \left(-\frac{x_1-\ii x_2}{\sqrt2}X^2+
            \sqrt2x_3XY+\frac{x_1+\ii x_2}{\sqrt2}Y^2\right)^r .
\end{equation}
Because the coefficient vector of the linear form in $x_1,x_2,x_3$
is isotropic for the complex bilinear extension of the Euclidean
metric, every coefficient of $p_k$ is harmonic. Under rotation
about the third axis, the $2r+1$ coefficients $[X^{2r-j}Y^j]p_k$
carry distinct weights $j-r$. The leading term in $x_3$ of the
$j$-th coefficient is a nonzero multiple of $x_3^{r-|j-r|}$ times
a power of $x_1+\ii x_2$ or its conjugate. Hence all $2r+1$
coefficients are nonzero.
Since $\dim\cH^r(\RR^3)=2r+1$, they form a basis. Evaluation on
$p_k$ identifies $(\cH^{r,0})^\vee$ with $\CC[X,Y]_{2r}$.

Let $\GL(\CC)$ act on $\CC[X,Y]_{2r}$ via
$(\rho_{2r}(g)p)(X,Y)=p((X,Y)g)$. Represent a projective transformation
by a matrix $g=\mat{a}{b}{c}{d}$ of determinant $1$ and put
\[
 J(g,P)=\begin{pmatrix}cu+d&-ct\\\bar c t&\overline{cu+d}\end{pmatrix}.
\]
Both signs of $g$ give the same $\rho_{2r}(J)$. The calculation
in Appendix~\ref{app:kernels} gives
\[
 t(gP)^{-r}p_k(v_i(g\cdot\lambda))
   =\rho_{2r}(J(g,P))\,t^{-r}p_k(v_i(\lambda)),
\]
where the coordinates on the left are evaluated at $gP$ and those
on the right at $P$.

In this model, \eqref{eq:Gtheta} and \eqref{eq:Glift} take the
form
\begin{equation}\label{eq:theta}
 \Theta_{M_i,k}(\tau,P)
 =t^{-r}\sqrt y\sum_{\lambda\in M_i'}p_k(v_i(\lambda))
 e\big(\tau Q_i(\lambda_{v_i^+})+\bar\tau Q_i(\lambda_{v_i^-})\big)
 \ve_{\lambda+M_i}
\end{equation}
and
\begin{equation}\label{eq:lift}
 \Phi_{M_i,k}(F_i)(P)=
 2^{k-3}\ii^{1-k}N_i^{k/2-1}\!
 \FP\int_{\cF}\pair{\Theta_{M_i,k}(\tau,P)}{F_i(\tau)}
                   y^k\frac{\dd x\dd y}{y^2}.
\end{equation}
The factor $t^{-r}$ trivialises the bundle under the spin
identification with $\operatorname{Sym}^{2r}\CC^2$. Thus, when
restricting a lift to $\HH_3$, we first contract the input as in
\eqref{eq:restrict}, then evaluate on $t^{-r}p_k$ and include the
prefactor of \eqref{eq:lift}. Replacing $\lambda$ by
$\gamma\cdot\lambda$ yields
\begin{equation}\label{eq:transformation}
 \Theta_{M_i,k}(\tau,\gamma P)
 =(\rho_{2r}(J(\gamma,P))\otimes\gamma)\Theta_{M_i,k}(\tau,P)
 \qquad(\gamma\in\Gamma_i).
\end{equation}

Set $E_X=X\partial_X$, $E_Y=Y\partial_Y$ and
\[
 \mathcal L_3=t^2(4\partial_u\partial_{\bar u}+\partial_t^2)
                 -t\partial_t .
\]
In polynomial notation, the two Casimir operators of
\cite{Friedberg,SWZZ} are
\begin{equation}\label{eq:casimir}
\begin{split}
 4D_i&=\mathcal L_3+2E_Xt\partial_t+E_X(E_X-2)
                   +4tX\partial_Y\partial_u,\\
 4D_c&=\mathcal L_3+2E_Yt\partial_t+E_Y(E_Y-2)
                   -4tY\partial_X\partial_{\bar u}.
\end{split}
\end{equation}
Both act on $\Theta_{M_i,k}$ through the weight $k$ operator of
\eqref{eq:Gomega}, as proved in Appendix~\ref{app:kernels}.

\begin{lemma}\label{lem:heat}
For $\mathcal D=D_i,D_c$ we have
\begin{equation}\label{eq:heat}
 \left(\mathcal D-\frac{k(k-2)}4\right)\Theta_{M_i,k}
     =-\mathcal L_k^{\HH}\Theta_{M_i,k}.
\end{equation}
\end{lemma}

For $\lambda=\mat{a}{\nu}{\bar\nu}{b}$ with $Q_i(\lambda)<0$, the
unique point where $\lambda_{v_i^+}=0$ is
\begin{equation}\label{eq:heegner}
 P_\lambda=\left(\frac{\nu}{b},\frac{\sqrt{\det\lambda}}{|b|}\right).
\end{equation}
We call $P_\lambda$ a Heegner point of the lift whenever
$c_{\lambda+M_i}(Q_i(\lambda))\ne0$.

\begin{theorem}\label{thm:main}
Let $F_i$ have weight $k$ and type $\rho_{M_i}$.
\begin{enumerate}
\item[\textup{(i)}] For $\gamma\in\Gamma_i$,
\[
 \Phi_{M_i,k}(\gamma F_i)(\gamma P)
 =\rho_{2r}(J(\gamma,P))\,\Phi_{M_i,k}(F_i)(P),
\]
where $\gamma$ acts on the discriminant form as above. In
particular, a $\Gamma_i$-invariant input transforms with parallel
weight $2r$.

\item[\textup{(ii)}] The lift is real analytic away from the
Heegner points determined by the negative Fourier indices of $F_i$.
Near any point $P_0$, modulo a polynomial in $X,Y$ with real
analytic coefficients in $P$,
\begin{equation}\label{eq:sing}
\begin{split}
 \Phi_{M_i,k}(F_i)(P)\ \equiv\
 &2^{k-3}\ii^{1-k}N_i^{k/2-1}
       t^{-r}\Gamma(k-\tfrac12)\\
 &\times\sum_{P_\lambda=P_0}
 \frac{\overline{c_{\lambda+M_i}(Q_i(\lambda))}
                   p_k(v_i(\lambda))}
      {(4\pi Q_i(\lambda_{v_i^+}))^{k-1/2}} .
\end{split}
\end{equation}
At a noncancelled point the norm has order $d(P,P_0)^{-k}$, while
at every rational cusp the lift in cusp coordinates is
$O(t\log(2t))$ for $k=1$ and $O(t)$ for $k>1$.

\item[\textup{(iii)}] For either Casimir operator $\mathcal D=D_i,D_c$
of \eqref{eq:casimir}, off the Heegner points we have
\begin{equation}\label{eq:lap}
\begin{split}
 &\left(\mathcal D-\frac{k(k-2)}4\right)\Phi_{M_i,k}(F_i)(P)\\
 &\quad=2^{k-3}\ii^{1-k}N_i^{k/2-1}
  \overline{2\pi\ii\,\sum_p\Res_p\big(F_i,\xi_k\Theta_{M_i,k}(\cdot,P)\big)} ,
\end{split}
\end{equation}
whose right-hand side is real analytic throughout $\HH_3$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part \textup{(i)} follows from unitarity and
\eqref{eq:transformation}. For \textup{(ii)}, setting $\alpha=k-1/2$ in
\eqref{eq:tail} and \eqref{eq:globalsingular} gives
\eqref{eq:sing}. By Theorem~\ref{thm:local} and
Corollary~\ref{cor:integrable}, a noncancelled singularity has
order $k$ and is locally integrable precisely when $k=1,2$.

For \textup{(iii)}, Lemma~\ref{lem:heat} lets us repeat the Stokes
calculation of Theorem~\ref{thm:Gmain} for each Casimir operator
separately. When $k=1$, the sole zero-vector divergence is
$2\overline{c_0(0)}\sqrt T$ before the prefactor, whose boundary
integral has zero constant term. For $k>1$, the polynomial
vanishes at the zero vector. This establishes \eqref{eq:lap}.

For the cusp bound, choose $g\in\SL(F)$ mapping $\infty$ to the
given cusp. As in \eqref{eq:transformation}, applying
$\rho_{2r}(J(g,P))^{-1}$ to the lift at $gP$ replaces $M_i'$ by
$g^{-1}\cdot M_i'$ with transported cosets, whose entries have
bounded denominators. Take $u$ in a compact set and $t\ge1$. By
\eqref{eq:coords},
\[
 Q_i(\lambda_{v_i^+})-Q_i(\lambda_{v_i^-})=
 \frac{|\nu-bu|^2}{N_i}
 +\frac{(a-\tr(\nu\bar u)+b|u|^2)^2}{2N_it^2}
 +\frac{b^2t^2}{2N_i}.
\]
On any compact truncation, the sum over $a$ contributes $O(t)$
while the remaining Gaussian sums stay bounded, so after
multiplying by $t^{-r}$ the theta kernel and any fixed number of
its $\tau$-derivatives are $O(t^{1-r})$, a bound preserved by
circular finite parts.

Above a height $y_0$ exceeding all poles, the bounds for
\eqref{eq:tail} yield exponential decay in $t^2$ for $b\ne0$ once
$t$ is large, while for $b=0$ and $\nu\ne0$ the norm
$m=|\nu|^2/N_i$ is bounded below, giving $O(t^{1-r})$ after
summation and integration. For $b=\nu=0$ and $a\ne0$, the
contribution is bounded by a constant multiple of
\[
 t^{-2r}|a|^r\int_{y_0}^\infty
       y^{r-1/2}e^{-\pi a^2 y/(N_i t^2)}\dd y
 \ll t\,|a|^{-r-1}e^{-c a^2/t^2}.
\]
Summing over $a$ yields both claimed bounds, and the same argument
applies to the rescaled lattice of Section~\ref{sec:full}.
\end{proof}

At a simple pole $\mathfrak z$, the local pairing
$\Res_{\mathfrak z}(F_i,\xi_k\Theta_{M_i,k})$ in \eqref{eq:lap}
contracts the residue of $F_i$ with
$(\xi_k\Theta_{M_i,k})(\mathfrak z,P)$ and divides by
$\omega_{\mathfrak z}$. For the effect of a double pole after
theta contraction, see \eqref{eq:unary} and the remarks following
it.

Distributionally on all of $\HH_3$, the right-hand side of
\eqref{eq:lap} acquires
\begin{equation}\label{eq:Bcurrent}
\begin{split}
 &-\frac{4\pi(-1)^r\,2^{k-3}\ii^{1-k}N_i^{k/2-1}}
              {2^{3/2}(4\pi)^r}\,t^{-r}\\
 &\qquad{}\times\sum_{Q_i(\lambda)<0}|Q_i(\lambda)|
      \overline{c_{\lambda+M_i}(Q_i(\lambda))}
      p_k(\partial_{\lambda^+})\delta(\lambda^+),
 \qquad \lambda^+=(x_1,x_2,x_3),
\end{split}
\end{equation}
by the top-edge calculation for \eqref{eq:cyclecurrent} together
with the factor $1/4$ from \eqref{eq:heat}. The same distribution
occurs for both operators. By \eqref{eq:coords} the
passage from normal coordinates to those of $\HH_3$ is a local
diffeomorphism at each incident point.

To apply Theorem~\ref{thm:main} to scalar modular forms, write
$d=|D|$ and let $\chi_p$ denote the $p$-component of the quadratic
character $\chi_D$. Attached to the ideal class $\mathfrak c_i$
are the signs $\epsilon_{i,p}=\chi_p(N_i)$ of \cite{SWZZ}, and the
$\epsilon_i$-condition on $f=\sum_n a(n)q^n$ requires $a(n)=0$
whenever $\chi_p(n)=-\epsilon_{i,p}$ for some $p\mid d$. At any
level, inputs are assumed meromorphic at every cusp.

\begin{proposition}\label{prop:scalar}
The scalar-to-vector-valued correspondence of
\cite[Theorem 3.3]{Zhang} for the discriminant forms of \cite{SWZZ}
extends to meromorphic forms. For $f$ of weight $k$, level $d$ and
character $\chi_D$ satisfying the $\epsilon_i$-condition, its
image $F_i$ is given by
\begin{equation}\label{eq:scalar}
 F_{i,\nu}(\tau)=
 \frac{2^{\omega((dQ_i(\nu),d))}}{d}
       \sum_{b\bmod d} e(-b Q_i(\nu)) f\left(\frac{\tau+b}{d}\right),
\end{equation}
where $\omega$ counts distinct prime factors. The image consists
of the forms invariant under the automorphisms of $D_{M_i}$.
\end{proposition}

\begin{proof}
The discriminant module is anisotropic. If $\nu\in K_i'$ has
integral $|\nu|^2/N_i$, then at each ramified prime the valuation
of the norm forces $\nu$ to be locally integral (as $\mathfrak c_i$
is prime to $\mathfrak d$), while elsewhere $K_i'$ and $K_i$ agree
locally. Moreover, $dQ_i(\nu)$ is the norm of $\sqrt D\,\nu$
divided by $N_i$. Whenever this integer is a unit at $p\mid d$,
its local character equals $\chi_p(N_i)$ because local norms have
character $1$. These match the signs of the weakly holomorphic
correspondence, and the finite Fourier sum in \eqref{eq:scalar}
isolates the terms $n\equiv d Q_i(\nu)\pmod d$ with the factor
$2^{\omega((n,d))}$ of that correspondence.

Since $j(\tau+b)=j(\tau)$, the map \eqref{eq:scalar} carries
multiplication by $j(d\tau)$ to multiplication by $j(\tau)$.
Choose a polynomial in $j(d\tau)$ that clears the interior poles
of $f$ on $X_0(d)$. Multiplication by this polynomial preserves
the sign conditions. Apply the weakly holomorphic isomorphism
and divide by the same polynomial in $j(\tau)$. Conversely, clear
the poles of an invariant vector-valued form with a polynomial
in $j(\tau)$ and apply the inverse isomorphism. Division by the
corresponding polynomial in $j(d\tau)$ preserves the signs,
since its reciprocal has only Fourier indices divisible by $d$
at infinity.
\end{proof}

For an arbitrary scalar form of level $d$ and character $\chi_D$,
the argument of Proposition~\ref{prop:scalar} extends the
projections onto the sign spaces, since multiplication by
$j(d\tau)$ preserves every summand. In
each ideal class one applies \eqref{eq:scalar} to the
$\epsilon_i$-projection and lifts via \eqref{eq:lift}. Formula
\eqref{eq:scalar} also tracks the polar coefficients. A term
$a_{-s}(\tau-p)^{-s}$ contributes
$d^s a_{-s}(\tau-(dp-b))^{-s}$ in the $b$-summand before the
displayed prefactor, with contributions at coincident points added.

\subsection{The Bianchi Fourier expansion}

In \eqref{eq:Gcusp} take $z=\mat{N_i}{0}{0}{0}$,
$z'=\mat{0}{0}{0}{-1}$, $a=1$ and $L_1=K_i$. To recover
\eqref{eq:coords}, keep $u$ unchanged, replace the height by
$t/\sqrt{N_i}$ and divide the upper-left entry by $N_i$ to get
$A$. For $\nu\in K_i'$, set $m=|\nu|^2/N_i$. The polynomial in
the $(0,n)$ row ($n\ge0$) is
\begin{equation}\label{eq:poly}
 P_{n,\nu}(y;t)=
 \sum_{b=0}^{\lfloor r/2\rfloor}\frac{r!}{b!(r-2b)!}
 \left(\frac{N_i X^2Y^2}{4\pi y}\right)^b
 \left(-\bar\nu X^2+\frac{\ii nt}yXY+\nu Y^2\right)^{r-2b},
\end{equation}
and for $n\ge1$ we put
\begin{equation}\label{eq:incomplete}
 I_{n,\nu}(h;t)=\int_0^h
   P_{n,\nu}(y;t)\exp\left(-\frac{\pi n^2t^2}{N_i y}-4\pi my\right)
    y^{k-2}\dd y .
\end{equation}
For the zero row we use the theta series and lift on the positive
definite lattice $K_i$,
\begin{align}
 \Theta_{K_i}(\tau,p_k)
 &=\sum_{\nu\in K_i'}P_{0,\nu}(y;t)q^{|\nu|^2/N_i}\ve_{\nu+K_i},
       \notag\\
 \Phi_{K_i}(F_i,p_k)
 &=\FP\int_{\cF}\pair{\Theta_{K_i}(\tau,p_k)}{F_i(\tau)}
                  y^k\frac{\dd x\dd y}{y^2},
 \label{eq:Kpair}
\end{align}
both of which are independent of $t$.

\begin{theorem}\label{thm:expansion}
For $t^2>N_i m_\infty$,
\begin{equation}\label{eq:expansion}
\begin{split}
 &\Phi_{M_i,k}(F_i)(u,t)
 =\frac{2^{k-3}\ii^{1-k}t^{2-k}}{N_i}\Phi_{K_i}(F_i,p_k)\\
 &\quad+\frac{t}{N_i}\overline{c_0(0)}(XY)^r
 \begin{cases}
  \tfrac14\big(\log(t^2/(4\pi N_i))+\gamma_{\mathrm E}\big),& k=1,\\
  \binom{2r}{r}\zeta'(1-k),& k>1\text{ odd},\\
  0,& k\text{ even},
 \end{cases}\\
 &\quad+\frac{2^{k-2}\ii^{1-k}t^{2-k}}{N_i}
   \sum_{n\ge1}\sum_{\nu\in K_i'}
   e\left(\tr\left(\frac{n\bar\nu u}{N_i}\right)\right)\\
 &\qquad\qquad{}\times
   \bigg(
     \mathbf1_{\nu\ne0}\overline{c_\nu(m)} I_{n,\nu}(\infty;t)
     +\mathcal E_m(F_{i,\nu},I_{n,\nu})
   \bigg),
\end{split}
\end{equation}
where at $\nu=0$ only the second term in parentheses is included.
The grouped series converges normally together with all
derivatives on compact subsets.
\end{theorem}

For $\lambda=n\bar\nu/N_i\ne0$, the coefficient of $X^{2r-j}Y^j$ in
the complete integral, prefactor included, is
\begin{equation}\label{eq:bessel}
 \frac{2^{k-2}\ii^{1-k}t^{2-k}}{N_i}
 [X^{2r-j}Y^j]I_{n,\nu}(\infty;t)=
 \frac{t}{N_i}\binom{2r}{j} n^r
  \left(\frac{\ii\lambda}{|\lambda|}\right)^{r-j}
   K_{j-r}(4\pi t|\lambda|).
\end{equation}
For fixed frequency, the contribution of \eqref{eq:polefunctional}
is $O(e^{-c t^2})$ as $t\to\infty$ for some $c>0$, and
Corollary~\ref{cor:Ggrowth} applies to the full expansion before
multiplication by $t^{-r}$. If $F_i$ is regular at infinity, the
expansion holds for all $t>0$.

\begin{proof}[Proof of Theorem~\ref{thm:expansion}]
At $b=0$, before partial Fourier transformation, $p_k$ reads
\[
 N_i^{-r/2}\left(-\bar\nu X^2+
 \frac{N_i}{t}(A-\tr(\nu\bar u)/N_i)XY+\nu Y^2\right)^r .
\]
By the moment computation of Lemma~\ref{lem:rows}, the coefficient of
$XY$ inside the parentheses has Gaussian mean $\ii nt/y$ and variance
$N_i/(2\pi y)$, yielding $N_i^{-r/2}P_{n,\nu}$. In the zero row,
multiplying $N_i^{-r/2}$ by $t^{-r}$, $t/\sqrt{N_i}$ and the
prefactor of \eqref{eq:lift} gives the first term of
\eqref{eq:expansion}. For $\nu\ne0$, the second line of
\eqref{eq:Gfourier} produces the integrals \eqref{eq:incomplete},
whose complete evaluations in Lemma~\ref{lem:bessel} of
Appendix~\ref{app:bessel} yield \eqref{eq:bessel}.

At a fixed nonzero frequency $\lambda$, the condition
$\nu=N_i\bar\lambda/n\in K_i'$ means
$(n)\mid\lambda\mathfrak c_i\mathfrak d$, leaving only finitely many
$n$. Thus \eqref{eq:betabound} and the boundedness of pole heights
give Gaussian decay as in the proof of Corollary~\ref{cor:Ggrowth}.

At $\nu=0$, \eqref{eq:poly} is a multiple of $(XY)^r$, so only the
middle component is affected. For even $k$, the central relation
forces $F_{i,0}=0$. For odd $k$, factoring $\ii^r t^r(XY)^r$ from
$P_{n,0}y^{k-2}$ leaves the summand of \eqref{eq:mellinsum} before
integration, with $a=\pi t^2/N_i$ and $\chi=1$, multiplied by
$2^{r-1}t/N_i$ (since $r=k-1$). Lemma~\ref{lem:mellin} of
Appendix~\ref{app:mellin} then produces the second term of
\eqref{eq:expansion}, with $t^2/N_i$ inside the logarithm at $k=1$.
The remaining zero-frequency contribution is the $\nu=0$ pole sum
in \eqref{eq:expansion}, and convergence follows from
Theorem~\ref{thm:Gfourier}.
\end{proof}

The zero row \eqref{eq:Kpair} also detects the interior poles.
The raising formula of Theorem~\ref{thm:Gprojection} evaluates
every component except the two endpoints.

\begin{proposition}\label{prop:zero}
The coefficient of $X^{2r-j}Y^j$ in $\Phi_{K_i}(F_i,p_k)$
vanishes for odd $j$. For $j=2b$, put $a=\min(b,r-b)$ and take
the theta series $\Theta_{K_i}(\tau;h)$ of
Section~\ref{sec:restriction} with harmonic polynomial
\[
 h(\nu)=
 \begin{cases}
 (-\bar\nu)^{r-2a},&2b\le r,\\
 \nu^{r-2a},&2b>r,
 \end{cases}
\]
taking $h=1$ when $2a=r$. For $a>0$, the coefficient of
$X^{2r-j}Y^j$ in $\Phi_{K_i}(F_i,p_k)$ is
\begin{equation}\label{eq:raised}
 \binom ra\left(\frac{N_i}{4\pi}\right)^a
     \overline{2\pi\ii\,\sum_p\Res_p
          \left(F_i,y^{k-2}\overline{R_{k-2a}^{a-1}\Theta_{K_i}(h)}\right)} .
\end{equation}
At the two endpoints $a=0$ (which coincide when $k=1$), it is the
regularised Petersson pairing of $\Theta_{K_i}(h)$ with $F_i$, and
for the elliptic Poincar\'e series \eqref{eq:ellP} with $k>2$
these endpoint pairings vanish.
\end{proposition}

\begin{proof}
Only even powers of $Y$ occur in $P_{0,\nu}$. For $j=2b$, the
calculation in Appendix~\ref{app:kernels} gives the component
$\binom ra(N_i/(4\pi))^a R_{k-2a}^a\Theta_{K_i}(h)$ of
$\Theta_{K_i}(\tau,p_k)$. The positive definite Gaussian transform
gives $\Theta_{K_i}(h)$ weight $k-2a$. For $a>0$ this component
is a trace as in \eqref{eq:tracekernel}. Apply
\eqref{eq:raisingstokes} with $U=R_{k-2a}^{a-1}\Theta_{K_i}(h)$.
The only possible power on the top edge is $T^{k-1-a}$, and
$k-1\ge2a$, so the constant term vanishes. This proves
\eqref{eq:raised}.

At $a=0$ we recover the two endpoint theta series of \cite{SWZZ}.
For $k>2$, both vanish at infinity, so the unfolding of
Proposition~\ref{prop:angular} applies with test form
$\Theta_{K_i}(h)$. Because
$(1-\zeta)^{-k}\Theta_{K_i}(X_{\mathfrak z}^{-1}(\zeta);h)$ is
holomorphic in $\zeta$, its Taylor expansion has no angular mode
$-m$ ($m\ge1$), and the pairing vanishes.
\end{proof}

\subsection{Heegner points, changes of expansion and a product}

Since the Bianchi lift need not be locally integrable at a Heegner
point when $k\ge3$, we take horizontal Fourier coefficients of a
locally integrable scalar Green function and differentiate
afterwards to recover \eqref{eq:sing}. For $P_0=(u_0,h)$, write
$d(P,P_0)$ for hyperbolic distance and set
\[
 s=\cosh d(P,P_0)=\frac{|u-u_0|^2+t^2+h^2}{2th},\qquad
 G_r(P,P_0)=\frac{e^{-r d(P,P_0)}}{\sinh d(P,P_0)} .
\]
Treating $u$ and $\bar u$ as independent variables on
real analytic functions, define the horizontally
translation-invariant differential operator
\begin{equation}\label{eq:raise3}
 \mathcal R_r G(u,\bar u,t)=t^{-r}
 \left.\partial_w^r G\left(
 u+\frac{2twX^2}{1+2wXY},
 \bar u-\frac{2twY^2}{1+2wXY},
 \frac{t}{1+2wXY}\right)\right|_{w=0},
\end{equation}
which depends only on the Taylor polynomial of order $r$.

\begin{lemma}\label{lem:green}
For $Q_i(\lambda)=-m<0$ with lower-right entry $b$,
\begin{equation}\label{eq:radial}
 \frac{t^{-r}\Gamma(k-\tfrac12)p_k(v_i(\lambda))}
      {(4\pi Q_i(\lambda_{v_i^+}))^{k-1/2}}
 =\frac{(-\sgn b)^r}{2(8\pi)^r m^{k/2}}\,
                       \mathcal R_r G_r(P,P_\lambda).
\end{equation}
With respect to hyperbolic volume,
\begin{equation}\label{eq:greeneq}
 (\mathcal L_3+1-r^2)G_r(P,P_0)=-4\pi\delta_{P_0}.
\end{equation}
\end{lemma}

The proof is given in Appendix~\ref{app:bessel}. Substituting
\eqref{eq:radial} into \eqref{eq:sing} shows that
$\mathcal R_r G_r(P,P_0)$ enters the singular part with
coefficient
\begin{equation}\label{eq:pointmass}
 A(P_0)=\frac{2^{k-3}\ii^{1-k}N_i^{k/2-1}}{2(8\pi)^r}
 \sum_{P_\lambda=P_0}
    \frac{(-\sgn b)^r\overline{c_{\lambda+M_i}(Q_i(\lambda))}}
                   {|Q_i(\lambda)|^{k/2}} .
\end{equation}
Opposite signs of a vector contribute equally, whereas distinct
multiples may cancel. In particular, $P_0$ is removable if and
only if $A(P_0)=0$, because along a vertical ray the $X^rY^r$
component of the singularity has order $d^{-k}$. For $k=1$ the
lift is locally integrable, and its distributional equation for
$\mathcal L_3+1$ equals four times \eqref{eq:lap} plus
$-4\pi\sum_{P_0}A(P_0)\delta_{P_0}$ on the right.
This agrees with \eqref{eq:Bcurrent}, since the Jacobian of
$P\mapsto\lambda^+$ at $P_0$ relative to hyperbolic volume has
modulus $(2m)^{3/2}$.

For $P_0=(u_0,h)$, write $d=d(P,P_0)$ and $m=-Q_i(\lambda)$.
The unit normal
$\omega=\sgn(b)(x_1,x_2,x_3)/(\sqrt{2m}\sinh d)$ is independent
of the choice of representative of the line. In these coordinates
the polynomial in \eqref{eq:sing} becomes
\[
 p_k(v_i(\lambda))=
  (\sgn(b)\sqrt{2m}\sinh d)^r
  \left(-\frac{\omega_1-\ii\omega_2}{\sqrt2}X^2+
   \sqrt2\omega_3XY+
    \frac{\omega_1+\ii\omega_2}{\sqrt2}Y^2\right)^r .
\]
Each component has the same radial factor $t^{-r}(\sinh d)^{-k}$
and its own angular polynomial. For $k=1$ we obtain the usual
Green function singularity. For $k=2$ the three angular factors
are linear and the radial singularity has order two. For $k=3$
the five components require the distributional extension of
Theorem~\ref{thm:current} at a noncancelled point.

The translation lattice at infinity is $\mathfrak c_i$, of
Euclidean covolume $N_i\sqrt{|D|}/2$. Shifting $u\mapsto u+\beta$
($\beta\in\mathfrak c_i$) alters the upper-left entry of a dual
matrix by an element of $N_i\ZZ$ and the off-diagonal entry by an
element of $\mathfrak c_i$. Thus translations act trivially on
$D_{M_i}$. We
normalise Fourier coefficients by the probability measure on
$\CC/\mathfrak c_i$.

For a horizontal frequency $\lambda\in(\mathfrak c_i\mathfrak d)^{-1}$,
let $\mathcal R_{r,\lambda}$ be the operator obtained by applying
$\mathcal R_r$ to $e(\tr(\lambda u))g(t)$ and removing the phase. Explicitly,
\begin{equation}\label{eq:fourierraise}
 \mathcal R_{r,\lambda}g(t)=t^{-r}
 \left.\partial_w^r\left[
 e\left(\frac{2tw(\lambda X^2-\bar\lambda Y^2)}{1+2wXY}\right)
 g\left(\frac{t}{1+2wXY}\right)\right]\right|_{w=0}.
\end{equation}
For $\lambda\ne0$, set
\begin{equation}\label{eq:jumpkernel}
 J_{r,\lambda}(t,h)=t\left(
 I_r(4\pi|\lambda| t)K_r(4\pi|\lambda| h)
 -K_r(4\pi|\lambda| t)I_r(4\pi|\lambda| h)\right),
\end{equation}
where $I_r,K_r$ are modified Bessel functions, and at zero
frequency take the limits
\[
 J_{r,0}(t,h)=
 \begin{cases}
 t\log(t/h),&r=0,\\
 \dfrac{t}{2r}\big((t/h)^r-(h/t)^r\big),&r>0 .
 \end{cases}
\]

\begin{theorem}\label{thm:layers}
Suppose no singular point lies at height $t>0$. The coefficient of
$e(\tr(\lambda u))$ at height $t$ is obtained by analytically
continuing the corresponding coefficient of \eqref{eq:expansion}
to $t$ and adding
\begin{equation}\label{eq:jump}
 \frac{8\pi}{N_i\sqrt{|D|}}
 \sum_{\substack{P_0=(u_0,h)\bmod\mathfrak c_i\\h>t}}
 h A(P_0)e(-\tr(\lambda u_0))\,
 \mathcal R_{r,\lambda} J_{r,\lambda}(t,h).
\end{equation}
Only finitely many singular points enter the sum, and the Fourier
series together with all its derivatives converges normally on
compact height intervals avoiding singular heights.
\end{theorem}

\begin{proof}
For $\lambda\ne0$ only finitely many pairs $(n,\nu)$ contribute at
that frequency, while at $\lambda=0$ the incomplete integrals
decay as $O(e^{-cn^2})$ locally uniformly on $t>0$. Hence every
coefficient of \eqref{eq:expansion} continues real analytically to
all $t>0$. Local finiteness and the upper bound on singular
heights leave only finitely many singular points modulo
translations above any fixed height.

Multiply $G_r(P,P_0)$ by a smooth horizontal cutoff supported in
a small coordinate disc on the torus around $u_0$ and equal to $1$
on a smaller disc, and let $g(t)$ be the resulting $\lambda$-th
Fourier coefficient. By \eqref{eq:greeneq}, modulo a function real
analytic near $h$,
\[
 t^2g''-tg'+(1-r^2-16\pi^2|\lambda|^2t^2)g
 =-\frac{8\pi h^3}{N_i\sqrt{|D|}}e(-\tr(\lambda u_0))\delta_h ,
\]
where $h^3$ comes from the hyperbolic volume element and
derivatives of the cutoff give an analytic error because their
support stays away from $u_0$. Thus $g$ is continuous at $h$ with
derivative jump (upper minus lower) equal to
$-8\pi h e(-\tr(\lambda u_0))/(N_i\sqrt{|D|})$. By the Wronskian
of $I_r$ and $K_r$ for $\lambda\ne0$, and the explicit power or
logarithmic solutions for $\lambda=0$, the homogeneous solution
vanishing at $h$ with derivative $1$ is $J_{r,\lambda}(t,h)$ from
\eqref{eq:jumpkernel}. The lower branch minus the analytic
continuation of the upper branch is therefore
\[
 \frac{8\pi h}{N_i\sqrt{|D|}}e(-\tr(\lambda u_0))J_{r,\lambda}(t,h).
\]

For $t\ne h$, we may apply $\mathcal R_r$ in \eqref{eq:raise3}
before horizontal integration. Terms in which a derivative hits
the cutoff remain real analytic across $h$, while the remaining
terms act on the Fourier coefficient by \eqref{eq:fourierraise}.
By \eqref{eq:radial} and \eqref{eq:pointmass}, subtracting these
local models from the lift leaves Fourier coefficients real
analytic across $h$. Hence the full correction is obtained by
applying $\mathcal R_{r,\lambda}$ to the branch difference and
multiplying by $A(P_0)$. Only the locally integrable scalar
kernel $G_r$ enters the distributional calculation.

Descending from above all singular heights by analytic
continuation on each intervening interval establishes
\eqref{eq:jump}. On any compact interval avoiding singular
heights, the lift is real analytic on the product with the torus.
Extending to a uniform complex neighbourhood in the horizontal
variables yields exponential Fourier decay (and likewise for
derivatives on smaller neighbourhoods), with the terms at each
frequency grouped together.
\end{proof}

In weight one, the Abel transform turns the $K_0$-factors in the
complete Fourier coefficients into exponentials. Write $\Phi_0(t)$
for the horizontal average of
$\Phi_{M_i,1}(F_i)$. Above the Heegner points, set
\begin{equation}\label{eq:abel}
 \log\Psi_i(u,t)=-8
 \int_t^\infty
 \frac{\Phi_{M_i,1}(F_i)(u,T)-\Phi_0(T)}{\sqrt{T^2-t^2}}\dd T .
\end{equation}
For $\nu\in K_i'\setminus\{0\}$, put $m=|\nu|^2/N_i$ and recall
$I_{1/2}$ from \eqref{eq:IG}.

\begin{theorem}\label{thm:abel}
For $t^2>N_i m_\infty$, the function \eqref{eq:abel} admits the
product expansion
\begin{equation}\label{eq:product}
\begin{split}
 \Psi_i(u,t)={}&\prod_{\nu\in K_i'\setminus\{0\}}\bigg[
 \left(1-e\left(\frac{\tr(\bar\nu u)}{N_i}\right)
                          e^{-4\pi t|\nu|/N_i}\right)^{\overline{c_\nu(m)}/|\nu|}\\
 &{}\times\exp\left(-\frac{2}{\sqrt{N_i}}
  \sum_{n\ge1}\frac{e(n\tr(\bar\nu u)/N_i)}n\,
                   \mathcal E_m\big(F_{i,\nu},
                     I_{1/2}(4\pi m,\pi n^2t^2/N_i;\cdot)\big)\right)\bigg],
\end{split}
\end{equation}
where each binomial logarithm is defined by its power series and
the two logarithms inside each bracket are added before summing
over $\nu$. This sum converges normally on compact sets. With this
branch of the logarithm,
\begin{equation}\label{eq:inverse}
 \Phi_{M_i,1}(F_i)(u,t)=\Phi_0(t)+
 \frac1{4\pi}\frac{\partial}{\partial t}
 \int_t^\infty\frac{T\log\Psi_i(u,T)}{\sqrt{T^2-t^2}}\dd T .
\end{equation}
\end{theorem}

\begin{proof}
When $k=1$, we have $P_{n,\nu}=1$ and subtracting $\Phi_0$ removes
the $\nu=0$ term from \eqref{eq:expansion}. By
\eqref{eq:abelweight} in Appendix~\ref{app:bessel}, the Abel
integral maps $T I_{n,\nu}(h;T)$ to
$\sqrt{N_i} I_{1/2}(4\pi m,\pi n^2t^2/N_i;h)/(2n)$. It commutes with
differentiation at $h_p$ because the endpoints are bounded above
and the Gaussians dominate any polynomial in $T$. The grouped
bounds from the proof of Theorem~\ref{thm:Gfourier} survive
integration. For $T\ge t$, retaining the $t^2$-part of the
Gaussian in the grouped estimate and integrating the factor in
$T^2-t^2$ yields only powers of $y^{1/2}/n$, and the same applies
on complementary tails when a residue is paired with a complete
integral. Termwise integration of the grouped series is therefore
valid.

By the complete evaluation \eqref{eq:abelcomplete}, before
multiplying by $-8$ the integral \eqref{eq:abel} has coefficient
$\overline{c_\nu(m)}/(8n|\nu|)$ on the $n$-th power of the
exponential in the binomial, and $1/(4n\sqrt{N_i})$ on the endpoint
functional. Multiplying by $-8$ and summing over $n$ for each
$\nu$ yields \eqref{eq:product}. Substituting \eqref{eq:abel} into
the right-hand side of \eqref{eq:inverse} (with Fubini justified
by the same estimates with one extra moment) gives an inner
integral equal to $\pi/2$ by \eqref{eq:abelbeta}, and
differentiating the resulting integral from $t$ to infinity gives
\eqref{eq:inverse}.
\end{proof}

At a simple pole, \eqref{eq:abelerfc} expresses the correction via
the complementary error function. The product depends on the choice
of cusp coordinates.
Restoring $\Phi_0$ in \eqref{eq:inverse} recovers the lift
with its Bianchi transformation law.

\subsection{The regularised Doi--Naganuma lift of full level}\label{sec:full}

To lift a full-level scalar form of even weight $k\ge2$, we
construct a vector fixed by the Weil representation as in
\cite[\S6]{SWZZ}, using the local factors of the genus character from
\cite{Zagier,HIPS}. Put $d=|D|$. Rescaling $M_i$ to
$\widetilde M_i=(M_i,dQ_i)$ preserves the positive and negative
subspaces and gives $\widetilde M_i'=d^{-1}M_i'$. We apply
\eqref{eq:cosets} to $M_i\subseteq M_i'$ with
quadratic form $dQ_i$. Since $dQ_i(M_i')\subseteq\ZZ$, the
subgroup $I=M_i'/M_i\subset D_{\widetilde M_i}$ is isotropic,
with
\[
 I^\perp=d^{-1}M_i/M_i,\qquad
 I^\perp/I\simeq M_i/dM_i'
\]
carrying the finite quadratic form $Q_i/d$.

Factor $D=\prod_{p\mid d}p^*$ into prime discriminants. For
$\lambda=\mat{a}{\nu}{\bar\nu}{b}\in M_i$, set $\chi_D(\lambda)=0$
unless $Q_i(\lambda)\in d\ZZ$, in which case put
\begin{equation}\label{eq:genus}
 \chi_D(\lambda)=\prod_{p\mid d}
 \begin{cases}
  \left(\frac{p^*}{a}\right),&p\nmid a,\\
  \left(\frac{p^*}{b}\right),&p\nmid b,\\
  0,&p\mid a,\ p\mid b .
 \end{cases}
\end{equation}
As in \cite[(5.1)]{HIPS}, the diagonal entry may be chosen
independently at each ramified prime. When both $a$ and $b$ are
units, $ab\equiv\nu\bar\nu$ modulo the exact power of $p$ dividing
$d$, so they share the same character because unit norms in the
ramified extension lie in the kernel of the local quadratic
character. Neither the norm condition nor the diagonal entries
modulo $d$ change upon adding $dM_i'$, so \eqref{eq:genus}
descends to an odd function on $M_i/dM_i'$ (since $\chi_D(-1)=-1$).

Define
\begin{equation}\label{eq:twistedvector}
 \mathfrak v_i=\sum_{\lambda\in M_i/dM_i}
             \chi_D(\lambda)\ve_{\lambda/d+M_i}.
\end{equation}
Grouping modulo $dM_i'$ shows that $\mathfrak v_i$ is the image
under \eqref{eq:cosets} of $\chi_D$ on $M_i/dM_i'$.

\begin{proposition}\label{prop:twist}
The vector $\mathfrak v_i$ is fixed by
$\rho_{\widetilde M_i}(\SL(\ZZ))$ and by $\Gamma_i$. For
$\nu\in K_i'$ and $s\bmod d$, we have
\begin{equation}\label{eq:axis}
 \mathfrak v_i\left(\frac1d\mat{sN_i}{\nu}{\bar\nu}{0}+M_i\right)
   =\mathbf1_{\nu\in\mathfrak c_i\mathfrak d}\chi_D(s).
\end{equation}
\end{proposition}

\begin{proof}
For $\mathfrak c_1=\OO$, under $\lambda\mapsto\lambda/d$ the
module $M_1'/dM_1$ with quadratic form $\det/d$ in
\cite[Lemma 5.5]{HIPS} is the negative of $D_{\widetilde M_1}$, so
the dual representation there gives ours. Its twisting function is
supported on $M_1/dM_1$ and constant on cosets of $M_1'/M_1$ by
\eqref{eq:genus}. Injectivity of \eqref{eq:cosets} therefore gives
$\SL(\ZZ)$-invariance on $M_1/dM_1'$.

For general $i$, inclusion into $M_1$ induces a group isomorphism
\[
 M_i/dM_i'\longrightarrow M_1/dM_1',
\]
acting as multiplication by $N_i$ modulo $d$ on the upper-left
entry (invertible since $(N_i,d)=1$) and as
$\mathfrak c_i/\mathfrak c_i\mathfrak d\to\OO/\mathfrak d$ off the
diagonal. It matches the twisting functions while scaling the
quadratic form on the right by $N_i^{-1}\bmod d$. The vector is fixed
by $T$ since it is supported on isotropic
classes. In the finite Fourier transform for $S$, rescaling
replaces $\mu$ by $N_i^{-1}\mu$. The normalising factor is
unchanged since the signatures agree. Since
$\chi_D(v\mu)=\chi_D(v)\chi_D(\mu)$ for any unit $v\bmod d$ and
$\chi_D(N_i)=1$ (split primes have character $1$ and inert primes
divide an ideal norm to even powers), invariance holds on
$M_i/dM_i'$ and hence for $\mathfrak v_i$.

For $\Gamma_i$-invariance, work locally at $p\mid d$, where every
$\gamma\in\Gamma_i$ is integral and invertible. If $a$ and $b$ are
both nonunits, so are the transformed diagonal entries (traces of
local integers being divisible by $p$), and the converse follows
by applying $\gamma^{-1}$. If $a$ and a transformed diagonal entry
$A$ are units, then for the corresponding row $(\alpha,\beta)$ of
$\gamma$ we have
\[
 aA=|a\alpha+\bar\nu\beta|^2+|\beta|^2\det\lambda ,
\]
and reducing modulo $d\ZZ_p$ equates their characters.
Interchanging $a$ and $b$ covers the case where $b$ is a unit.
Every local factor is therefore invariant.

Finally, the support of \eqref{eq:twistedvector} forces
$\nu\in\mathfrak c_i$ in \eqref{eq:axis}, and
$|\nu|^2/N_i\in d\ZZ$ is then equivalent to
$\nu\in\mathfrak c_i\mathfrak d$ by ramified valuations. Such
$\nu$ vanish modulo $dK_i'$, leaving $\chi_D(N_i s)=\chi_D(s)$.
\end{proof}

Let $f$ be meromorphic of weight $k$ on $\SL(\ZZ)$, with
$f(\tau)=\sum_{m\gg-\infty}a(m)q^m$ above its poles. By
Proposition~\ref{prop:twist}, $f\mathfrak v_i$ has weight $k$ and
type $\rho_{\widetilde M_i}$. With the normalisation of \cite{SWZZ},
define
\begin{equation}\label{eq:twistedlift}
 \widetilde\Phi_{M_i,k}(f\mathfrak v_i)(P)=
 (-1)^{k/2}2^{k-3}d^{r/2}N_i^{k/2-1}
 \FP\int_{\cF}
 \pair{\Theta_{\widetilde M_i,k}(\tau,P)}{f(\tau)\mathfrak v_i}
         y^k\frac{\dd x\dd y}{y^2},
\end{equation}
using the form $dQ_i$ and frame $\sqrt d\,v_i$ in \eqref{eq:theta}.
Since $\Gamma_i$ fixes $\mathfrak v_i$, Theorem~\ref{thm:main}
gives the transformation law on $\Gamma_i$. Its proof with the
rescaled kernel gives, off the Heegner points,
\begin{equation}\label{eq:fullcasimir}
\begin{split}
 \left(\mathcal D-\frac{k(k-2)}4\right)
             \widetilde\Phi_{M_i,k}(f\mathfrak v_i)(P)
 ={}&(-1)^{k/2}2^{k-3}d^{r/2}N_i^{k/2-1}\\
 &{}\times\overline{2\pi\ii\,\sum_p\Res_p\big(f,
         \xi_k\pair{\Theta_{\widetilde M_i,k}(\cdot,P)}{\mathfrak v_i}\big)}.
\end{split}
\end{equation}
Rescaling
likewise transports \eqref{eq:sing} and \eqref{eq:Bcurrent} to
$\widetilde M_i$ (using the positive coordinates of $\sqrt d\,v_i$
and the prefactor of \eqref{eq:twistedlift}), with singularities
coming from vectors $\lambda/d$ such that $\lambda\in M_i$,
$\chi_D(\lambda)\ne0$, $Q_i(\lambda)<0$ and
$a(Q_i(\lambda)/d)\ne0$.

Write $\widetilde\Phi(f)$ for the tuple over all ideal classes.
Replacing $N_i$ by $dN_i$ throughout \eqref{eq:poly} and
\eqref{eq:incomplete}, put $m=|\nu|^2/(dN_i)\in\ZZ$ for
$\nu\in\mathfrak c_i\mathfrak d$ and let $m_\infty$ refer to $f$.

\begin{theorem}\label{thm:full}
For $t^2>dN_i m_\infty$,
\begin{equation}\label{eq:fullfourier}
\begin{split}
 &\widetilde\Phi_{M_i,k}(f\mathfrak v_i)(u,t)
 =-\frac t{N_i}\binom{2r}{r}\overline{a(0)}
                          L'(-r,\chi_D)(XY)^r\\
 &\quad-\frac{2^{k-2}\ii^{1-k}t^{2-k}}{N_i}
 \sum_{n\ge1}\sum_{\nu\in\mathfrak c_i\mathfrak d}
    \chi_D(n)e\left(\tr\left(\frac{n\bar\nu u}{dN_i}\right)\right)\\
 &\qquad\qquad{}\times\left(
 \mathbf1_{\nu\ne0}\overline{a(m)}I_{n,\nu}(\infty;t)
        +\mathcal E_m(f,I_{n,\nu})\right),
\end{split}
\end{equation}
where the complete integral is omitted at $\nu=0$. The grouped
series converges normally with all derivatives on compact subsets,
and its continuation across singular heights is given by
Theorem~\ref{thm:layers} using the singular part of
\eqref{eq:twistedlift}.
\end{theorem}

\begin{theorem}\label{thm:ideal}
For $\lambda\in(\mathfrak c_i\mathfrak d)^{-1}\setminus\{0\}$, put
$\mathfrak m=\lambda\mathfrak c_i\mathfrak d$. In the coefficient
of $e(\tr(\lambda u))X^{2r-j}Y^j$ of the $i$-th lift, the complete
Bessel term is
\[
 -\frac{t}{N_i}\binom{2r}{j}
 \left(\frac{\ii\lambda}{|\lambda|}\right)^{r-j}
 K_{j-r}(4\pi t|\lambda|)
 \sum_{\substack{n>0\\(n)\mid\mathfrak m}}
    \chi_D(n)n^r\,\overline{a\left(\frac{N(\mathfrak m)}{n^2}\right)} ,
\]
the remaining terms being the incomplete integrals of
\eqref{eq:fullfourier}. Up to $O(e^{-ct^2})$ as $t\to\infty$, the
constant coefficient is
\[
 -\frac{t}{N_i}\binom{2r}{r}
 \overline{a(0)}\,L'(1-k,\chi_D)(XY)^r .
\]
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:full} and~\ref{thm:ideal}]
In \eqref{eq:Gcusp} for $\widetilde M_i$, take
$z=\mat{N_i}{0}{0}{0}$ and $z'=\mat{0}{0}{0}{-1/d}$, so $a=d$ and
$M=\widetilde M_i$. Substituting
\[
 (u,t,\nu)\longmapsto
     \left(\frac{u}{d},\frac{t}{\sqrt{dN_i}},\frac{\nu}{d}\right)
\]
in Theorem~\ref{thm:Gfourier} gives upper-left entry $N_i A$,
lower-right entry $b/d$ and pairing $\tr(\bar\nu u)/(dN_i)$.
The smaller quadratic form takes the value $|\nu|^2/(dN_i)$ at
$\nu/d$. Thus the frame in \eqref{eq:Gcusp} is $\sqrt d$ times
the frame in \eqref{eq:coords}.

By \eqref{eq:axis}, at $b=0$ the twist restricts $\nu$ to
$\mathfrak c_i\mathfrak d$, and in the conjugate of
\eqref{eq:Ginput} the scalar phase sum is the quadratic Gauss sum
(with $\sqrt D=\ii\sqrt d$)
\begin{equation}\label{eq:gauss}
 \sum_{s\bmod d}\chi_D(s)e(-ns/d)
          =-\ii\sqrt d\,\chi_D(n).
\end{equation}
At $n=0$ this vanishes, eliminating the zero row. After extracting
$(dN_i)^{-r/2}$, the last coordinate in the polynomial retains the
mean $\ii nt/y$ of \eqref{eq:poly} while its quadratic coefficient
becomes $dN_i/(4\pi y)$. With $dN_i$ replacing $N_i$ in
\eqref{eq:poly}, \eqref{eq:zerob} yields the contracted row
\[
 \frac{-\ii\sqrt d\,\chi_D(n)t^{2-k}}{(dN_i)^{k/2}}
 \sum_{\nu\in\mathfrak c_i\mathfrak d}
 e\left(\tr\left(\frac{n\bar\nu u}{dN_i}\right)\right)
 q^{|\nu|^2/(dN_i)}
 e^{-\pi n^2t^2/(dN_i y)}
 P_{n,\nu}(y;t).
\]
The minus sign in \eqref{eq:gauss} corresponds to the positive
phase in $u$. With the opposite Fourier convention, reindexing
changes both the sign of the frequency and that of the odd
polynomial.

Multiplying by the prefactor of \eqref{eq:twistedlift} gives
\[
 (-1)^{k/2}2^{k-3}d^{r/2}N_i^{k/2-1}
       \frac{-\ii\sqrt d}{(dN_i)^{k/2}}=-\frac{2^{k-3}\ii^{1-k}}{N_i},
\]
and combining $n$ with $-n$ doubles this factor to produce
\eqref{eq:striprow} with character $\chi_D(n)$ and Gaussian scale
$dN_i$. Lemma~\ref{lem:horizontal} gives the polar terms. At $\nu=0$,
the $L'$-term follows
from Lemma~\ref{lem:mellin} with $a=\pi t^2/(dN_i)$.
Theorem~\ref{thm:Gfourier} gives the range
$t^2>dN_i m_\infty$ in \eqref{eq:fullfourier}, and
Lemma~\ref{lem:green} with the rescaled norm yields the
continuation of Theorem~\ref{thm:layers}.

For a fixed nonzero frequency $\lambda$, the condition
$\nu=dN_i\bar\lambda/n\in\mathfrak c_i\mathfrak d$ is equivalent
to $(n)\mid\mathfrak m=\lambda\mathfrak c_i\mathfrak d$, giving
$m=N(\mathfrak m)/n^2$. Lemma~\ref{lem:bessel} evaluates the
complete integral at argument $4\pi t|\lambda|$, and the prefactor
above leaves $N_i$ in the denominator, proving
Theorem~\ref{thm:ideal}.
\end{proof}

To prove Hecke equivariance we group terms of a given frequency
before evaluating the Bessel integrals. The Hecke operators then
act on the horizontal periods, including the distributions at
the pole heights. For a rational prime $p$ we normalise $T_p$ by
\[
 (T_p f)(\tau)=p^{k-1}f(p\tau)+
                   \frac1p\sum_{b\bmod p}f((\tau+b)/p).
\]
On the Bianchi side, set
$H_{\Lambda_i}=\widetilde\Phi_{M_i,k}(f\mathfrak v_i)$ for
$\Lambda_i=\mathfrak c_i\oplus\OO$, and extend to all full
$\OO$-lattices in $F^2$ by
\begin{equation}\label{eq:latticeaction}
 H_{g\Lambda_i}(gP)=|\det g|^{k-2}\rho_{2r}(J(g,P))
                                H_{\Lambda_i}(P),
 \qquad g\in\GL(F).
\end{equation}
By the Steinitz classification, each lattice admits such a
presentation with a unique $i$, and $\Gamma_i$-invariance makes
the extension independent of $g$. For a prime ideal $\mathfrak p$,
the Hecke operator representing the prime double coset is
\[
 (T_{\mathfrak p}H)_\Lambda(P)=
 \sum_{\substack{\Lambda'\subset\Lambda\\
                 \Lambda/\Lambda'\simeq\OO/\mathfrak p}}
                            H_{\Lambda'}(P).
\]

\begin{theorem}\label{thm:hecke}
Let $f$ be a meromorphic modular form of even weight $k\ge2$
on $\SL(\ZZ)$. For a prime ideal $\mathfrak p$ above $p$,
\begin{equation}\label{eq:hecke}
 T_{\mathfrak p}\widetilde\Phi(f)=
 \begin{cases}
 \widetilde\Phi(T_p f),&p\text{ split or ramified},\\
 \widetilde\Phi((T_p^2-2p^{k-1})f),&p\text{ inert}.
 \end{cases}
\end{equation}
The equalities hold off the contributing Heegner points, and by
continuation wherever singularities cancel.
\end{theorem}

\begin{proof}
We first verify the central action
\begin{equation}\label{eq:central}
 H_{\mathfrak a\Lambda}=N(\mathfrak a)^{k-2}H_\Lambda
\end{equation}
for any fractional ideal $\mathfrak a$. Principal ideals follow
from \eqref{eq:latticeaction}, so we may assume $\mathfrak a$ is
integral, prime to $d$, and take $\Lambda=\Lambda_i$. Writing
$\mathfrak a\Lambda_i=g\Lambda_j$ and comparing determinant ideals
together with the associated Hermitian lattices gives
\[
 |\det g|^2N_j=N(\mathfrak a)^2N_i,\qquad
 gM_jg^*=N(\mathfrak a)M_i .
\]
For the second identity, take the $\ZZ$-span of $vv^*$ for
$v\in\mathfrak a\Lambda_i=g\Lambda_j$. For $\mathfrak a\Lambda_i$ the
diagonal entries
span $N(\mathfrak a)N_i\ZZ$ and $N(\mathfrak a)\ZZ$. Indeed,
the norms of elements of an ideal generate its norm ideal, as
one sees by choosing a local generator at each prime.
Subtracting the diagonal matrices leaves off-diagonal entries
spanning
$\mathfrak a\mathfrak c_i\bar{\mathfrak a}=N(\mathfrak a)\mathfrak c_i$.
For $\Lambda_j$ the same calculation gives $M_j$. Replacing
$v$ by $gv$ transforms $vv^*$ into $gvv^*g^*$, as required.

At each ramified prime, $g$ is integral and invertible, so the
local calculation of Proposition~\ref{prop:twist} shows that
$\lambda\mapsto g\lambda g^*$ preserves $\chi_D$. In
\eqref{eq:twistedlift}, contraction sums over $\lambda\in M_j$
with weight $\chi_D(\lambda)$, argument $v_j(\lambda)/\sqrt d$ and
quadratic form $Q_j(\lambda)/d$. Transporting by $g$ changes $N_j$
to $|\det g|^2N_j$ and acts on the polynomial by
$\rho_{2r}(J(g,P))$ as in \eqref{eq:transformation}. Equivalently,
replacing $M_i$ by $N(\mathfrak a)M_i$ and $N_i$ by
$N(\mathfrak a)^2N_i$ leaves the isometric coordinates unchanged
and preserves $\chi_D$ since $\chi_D(N(\mathfrak a))=1$. Only the
prefactor changes, proving \eqref{eq:central}.

For $\Lambda=\mathfrak c\oplus\OO$, the index-$\mathfrak p$
sublattices are the preimages of lines modulo $\mathfrak p$,
consisting of the upper unipotent translates of
$\mathfrak p\mathfrak c\oplus\OO$ together with
$\mathfrak c\oplus\mathfrak p=\mathfrak p(\mathfrak p^{-1}\mathfrak c\oplus\OO)$.
Applying \eqref{eq:central} to the last gives
\begin{equation}\label{eq:heckeformula}
 (T_{\mathfrak p} H)_{\mathfrak c\oplus\OO}(u,t)
  =\sum_{\beta\in\mathfrak c/\mathfrak p\mathfrak c}
            H_{\mathfrak p\mathfrak c\oplus\OO}(u+\beta,t)
     +N(\mathfrak p)^{k-2}H_{\mathfrak p^{-1}\mathfrak c\oplus\OO}(u,t).
\end{equation}

For $m\ge1$ let $A_f(m;v)$ denote the complex conjugate of the
horizontal period of $f(\tau)e(-m\tau)$ at height $y=v/m$.
At the pole heights we pull back the distribution of
Lemma~\ref{lem:horizontal} by $v\mapsto v/m$, absorbing the
Jacobian into the test function. Set $A_f(m;v)=0$ for
nonintegral $m$. For an
integral ideal $\mathfrak m$, define
\begin{equation}\label{eq:idealperiod}
 C_f(\mathfrak m;v)=\sum_{\substack{n>0\\(n)\mid\mathfrak m}}
  \chi_D(n)n^r A_f(N(\mathfrak m)/n^2;v).
\end{equation}
Direct horizontal integration yields
\begin{equation}\label{eq:Tperiod}
 A_{T_p f}(m;v)= A_f(pm;v)+p^r A_f(m/p;v),
\end{equation}
since the first term sits at height $y/p$ and the second at $py$,
preserving the product of index and height. Affine changes of
variable preserve circular finite parts, so \eqref{eq:Tperiod}
includes all endpoint distributions.

For a nonzero frequency $\lambda$ of $H_{\mathfrak c\oplus\OO}$,
set $\mathfrak m=\lambda\mathfrak c\mathfrak d$ and write
$P_{1,1}$ for the polynomial in \eqref{eq:poly} evaluated with
$N_i=1$. The coefficient of
$e(\tr(\lambda u))X^{2r-j}Y^j$ is
\begin{equation}\label{eq:universal}
\begin{split}
 &-\frac{2^{k-2}\ii^{-r}t^{2-k}}{N(\mathfrak c)|\lambda|^r}
 \left(\frac{\lambda}{|\lambda|}\right)^{r-j}
 [X^{2r-j}Y^j]\\
 &\qquad{}\times\int_0^\infty C_f(\mathfrak m;v)
 P_{1,1}(v;t|\lambda|)
 e^{-\pi t^2|\lambda|^2/v-4\pi v}v^{r-1}\dd v .
\end{split}
\end{equation}
Indeed, setting $\nu=dN_i\bar\lambda/n$, $m=dN_i|\lambda|^2/n^2$
and $v=my$ in \eqref{eq:striprow} for the rescaled lattice and
factoring out the phase in \eqref{eq:poly} yields
\[
 [X^{2r-j}Y^j]P_{n,\nu}(y;t)y^{k-2}\dd y
 =\left(\frac n{|\lambda|}\right)^r
  \left(\frac{\lambda}{|\lambda|}\right)^{r-j}
 [X^{2r-j}Y^j]P_{1,1}(v;t|\lambda|)v^{r-1}\dd v ,
\]
where $P_{n,\nu}$ on the left has $N_i$ replaced by $dN_i$.
For $t$ large enough that the strip integrals converge,
\eqref{eq:universal} thus depends on the ideal class only through
$C_f$ and $\lambda$.
To extend \eqref{eq:universal} to every fractional ideal,
apply \eqref{eq:latticeaction} with $g=\mat{\alpha}{0}{0}{1}$.
This sends $(u,t)$ to $(\alpha u,|\alpha|t)$ and multiplies the
$j$-th component by $|\alpha|^{-1}(\alpha/|\alpha|)^{j-r}$.

Summing the translates in \eqref{eq:heckeformula} replaces
$C_f(\mathfrak m;v)$ by
\begin{equation}\label{eq:recurrence}
 C_f(\mathfrak m\mathfrak p;v)+
       N(\mathfrak p)^{r} C_f(\mathfrak m/\mathfrak p;v),
\end{equation}
with the second term understood as zero when $\mathfrak m/\mathfrak p$
is not integral. To evaluate \eqref{eq:recurrence}, fix the prime
factors away from $p$. Write
$a_j=A_f(p^j m_0;v)$ for each prime-to-$p$ divisor in
\eqref{eq:idealperiod} (with $p\nmid m_0$ and $a_{-1}=0$), so that
\eqref{eq:Tperiod} sends $a_j$ to $a_{j+1}+p^r a_{j-1}$.

At a ramified prime the local sum is just $a_e$ for
$e=\operatorname{ord}_{\mathfrak p}(\mathfrak m)$. At a split
prime with exponents $e,l$ it is
$\sum_{h=0}^{\min(e,l)} p^{rh}a_{e+l-2h}$.
Increasing $e$ by one and adding $p^r$ times the sum with $e$
decreased by one gives precisely the operation in
\eqref{eq:Tperiod}. The two end terms agree also when $e=l$,
since $a_{-1}=0$. At an inert prime the local sum is
$\sum_{h=0}^e(-p^r)^h a_{2e-2h}$. The operation $T_p^2-2p^r$ sends
$a_{2j}$ to $a_{2j+2}+p^{2r}a_{2j-2}$ for $j\ge1$ and $a_0$ to
$a_2-p^r a_0$. Thus its effect on the sum is the sum at $e+1$
plus $p^{2r}$ times the sum at $e-1$. This proves \eqref{eq:hecke}
at every nonzero frequency.

It remains to compare the constant terms. At large height the
difference of the two sides is independent of $u$. Its horizontal
derivatives therefore vanish by real analytic continuation on the
connected complement of the locally finite set of Heegner points.
Near each such point the value at a given height agrees with the
value at the same height on a nearby vertical line free of
singularities. This gives a real analytic extension invariant
under all horizontal translations. The Bianchi
transformation law gives invariance under
the weight action of a lower unipotent matrix with nonzero
lower left entry $c$.
Multiplying on both sides by horizontal translations by $-1/c$
yields $\mat{0}{-1/c}{c}{0}$, and conjugation then supplies all
lower unipotent matrices. Together the upper and lower unipotent
subgroups generate $\SL(\CC)$, so at $(0,1)$ the difference is
fixed by $\mathrm{SU}(2)$ in $\CC[X,Y]_{2r}$. As $r>0$, this
representation has no nonzero invariant vector, and transitivity
completes the proof of \eqref{eq:hecke}.
\end{proof}

\begin{corollary}
Let $f$ be a holomorphic Hecke eigenform of full level with
$a(1)=1$.\label{cor:L} Then $\widetilde\Phi(f)$ is a nonzero eigenform with
eigenvalue $a(p)$ at split and ramified primes and
$a(p)^2-2p^{k-1}$ at inert primes. Normalised at the unit ideal,
its standard $L$-function is
\[
 L(s,\widetilde\Phi(f))=L(s,f)L(s,f\otimes\chi_D).
\]
\end{corollary}
\begin{proof}
Since $f$ has no polar terms, the coefficient at the unit ideal
is nonzero by Theorem~\ref{thm:ideal}. The eigenvalues are real,
so
\eqref{eq:hecke} gives the Hecke action. If $\alpha_p,\beta_p$ are
the roots of $X^2-a(p)X+p^{k-1}$, then the two split factors and
the single ramified factor each have parameters $\alpha_p,\beta_p$,
whereas an inert prime has norm $p^2$ and parameters
$\alpha_p^2,\beta_p^2$. Multiplying the local factors gives the
identity.
\end{proof}

\section{Examples}\label{sec:examples}

Write $U$ for the unimodular hyperbolic plane and $A_1=\ZZ e_1$
for the lattice with $Q(e_1)=1$, identifying $A_1'/A_1$ with
$\{0,\delta\}$ where $\delta=e_1/2$. As in
Section~\ref{sec:restriction}, $\Theta_{A_1,\gamma}(\tau;1)$
denotes the $\gamma$-component of the unary theta series. All
Poincar\'e series below have full level, and we use the
normalisation \eqref{eq:Glift} throughout except in the Bianchi
examples, where \eqref{eq:lift} and \eqref{eq:twistedlift} apply.

\subsection{Signatures \texorpdfstring{$(1,1)$ and $(1,2)$}{(1,1) and (1,2)}}

Take $L=U$ and $r=s=0$, so $L_1=\{0\}$ and the frame coordinates
are $(A/t-bt,A/t+bt)/\sqrt2$. With $j=q^{-1}+744+O(q)$ the modular invariant, set
\[
 F(\tau)=j(\tau)-744+\frac1{j(\tau)-j(2\ii)} ,
\]
a weight-zero form with $c_0(0)=0$ and a simple interior pole at
$2\ii$ modulo $\SL(\ZZ)$, of residue $1/j'(p)$ at each translate
$p$. For $t>1$, Theorem~\ref{thm:Gfourier} and the formula for
$I_{-1}$ in Appendix~\ref{app:bessel} give
\begin{equation}\label{eq:corner}
 \Phi_U(F;1)(t)=
 t\Phi_{\{0\}}(F;1)
 -\frac{4\ii}{t}\sum_{n\ge1}\sum_{p\bmod\ZZ}
 \frac{e^{-\pi n^2t^2/h_p}}{n^2\overline{j'(p)}} ,
\end{equation}
while for $0<t<1$ interchanging $A$ and $b$ replaces $t$ by
$t^{-1}$.

To evaluate the zero row, apply Stokes' theorem to the
differential $FE_2^*\dd\tau$, where $E_2^*=E_2-3/(\pi y)$.
Since
$\dd(F E_2^*\dd\tau)=-(3/\pi)F\dd x\dd y/y^2$ and $FE_2$ has
constant coefficient $-24$, \eqref{eq:stokes} yields
\[
 \Phi_{\{0\}}(F;1)=
 \frac\pi3\,\overline{\left(-24+
                   2\pi\ii\frac{E_2^*(2\ii)}{j'(2\ii)}\right)}.
\]
In particular, $j-744$ lifts to $-8\pi\max(t,t^{-1})$. The two
vectors of norm $-1$ define the wall $t=1$ with combined local
model $-8\pi|\sinh(\log t)|$ in \eqref{eq:localmodel}. Thus the
derivative with respect to
$\log t$ jumps by $-16\pi$. The lift of $1/(j-j(2\ii))$ is real
analytic across $t=1$ and contributes nothing to the jump.

Keeping $L=U$, take $r=2$, $s=0$, $P(X)=X^2$ and the weight-two
form
\[
 f(\tau)=\frac{j'(\tau)}{2\pi\ii(j(\tau)-j(2\ii))},
\]
of residue $1/(2\pi\ii)$ at $2\ii$. Since $\pr_+P=0$ in one
variable, only the trace survives, and \eqref{eq:Gprojection}
gives
\[
 \Phi_U(f;X^2)(t)=-\frac1{2\pi}\Theta_U(2\ii,t;1)
 =-\frac{\sqrt2}{2\pi}\sum_{A,b\in\ZZ}
                  e^{-2\pi(A^2/t^2+b^2t^2)} .
\]

In signature $(1,2)$, take $L=U\perp A_1(-1)$ (where
$Q(\delta)=-1/4$) and
\begin{equation}\label{eq:negquarter}
 F=\frac{P_{23/2,-1/4}\ve_\delta+
              \mathbb P_{23/2,-1}^{2\ii}\ve_0}{g_0},
 \qquad g_0=\frac{E_4^3+E_6^2}{2}.
\end{equation}
Both series have type $\rho_{A_1(-1)}$, and $g_0$ has weight $12$
as in Proposition~\ref{prop:series}, with $g_0(2\ii)>0$. Thus $F$ has
weight $-1/2$, principal part $q^{-1/4}\ve_\delta$ at infinity,
residue $4\ii\ve_0/g_0(2\ii)$ at $2\ii$ and at most one further
pole on $X(1)$, at the zero of $g_0$.

Consider the wall of $\QQ e_1$ away from the other walls. Orient
the normal distance $v$ by $\delta^+=2^{-1/2}\sinh v$ and put
$\eta=\delta^-/|\delta^-|$. Only $\pm\delta$ contribute on this
line. Theorem~\ref{thm:local} gives the following singular parts
for the scalar kernel ($\alpha=-1/2$) and the two components of
bidegree $(1,1)$ ($\alpha=1/2$), modulo real analytic functions,
\[
 \Phi_L(F;1)\equiv-4\pi|\sinh v|,
 \qquad
 \Phi_L(F;XY_a)\equiv \sgn(v)\cosh(v)\eta_a
 \quad (a=1,2),
\]
using \eqref{eq:lineweight}. Thus the scalar normal derivative
jumps by $-8\pi$, whereas the $(1,1)$ components themselves jump
by $2\eta_a$. In either case, off the walls the pole at $2\ii$
contributes
\[
 -32\pi\,\overline{
  \frac{(\xi_{-1/2}\Theta_L(\cdot,g;H))_0(2\ii)}{g_0(2\ii)}}
\]
to $(\Omega-2)\Phi_L(F;H)$, a source that is analytic across the
wall.

\subsection{Signature \texorpdfstring{$(2,b^-)$}{(2,b-)}}

For Borcherds products on $X_0(N)$, differences of values on
$X(1)$ and three adjacent Weyl chambers in signature $(2,3)$, see
\cite[\S\S8--10]{BMMF}.

In signature $(2,1)$ the pole at $\ii$ gives a Fourier coefficient
even when the corresponding binomial is absent. Take
$L=U\perp A_1$ with $r=s=0$ and
\begin{equation}\label{eq:unaryinput}
 F(\tau)=\frac{\Theta_{A_1}(\tau;1)}{j(\tau)-1728},
\end{equation}
a weight $1/2$ form vanishing at infinity with a double pole at
$\ii$. Write $u=u_1e_1$ and $w=e_1/\sqrt2$. The positive cone of
$A_1$ has no walls. In Theorem~\ref{thm:weylproduct}, the
binomials for $\nu=\pm\delta$ are absent since $c_\delta(1/4)=0$,
whereas $\nu=\pm e_1$ supply $|1-e(2u_1)e^{-4\pi t}|^2$ since
$c_0(1)=1$.

Only $(n,\nu)=(1,\delta)$ contributes to the coefficient of
$e(u_1)$. By Theorem~\ref{thm:Gfirst} this coefficient is
\[
 2t\,\mathcal E_{1/4}\big(F_\delta,I_{-1/2}(\pi,\pi t^2;\cdot)\big).
\]
The highest translate is $\ii$ modulo $\ZZ$, where
\[
 \beta_{\ii,2}(F_\delta,1/4)=
 \frac{2e^{\pi/2}\Theta_{A_1,\delta}(\ii;1)}{j''(\ii)}\ne0 .
\]
At $h=1$, the endpoint derivative is $e^{-\pi-\pi t^2}$ while
$I_{-1/2}(\pi,\pi t^2;1)=O(t^{-2}e^{-\pi t^2})$ by
\eqref{eq:endpoint}, and every other translate has height at most
$1/2$. By \eqref{eq:polefunctional} and \eqref{eq:betabound}, the
coefficient is therefore asymptotic to
\[
 2\pi t\,\overline{\beta_{\ii,2}(F_\delta,1/4)}
                   e^{-\pi-\pi t^2}
 \qquad(t\to\infty).
\]

In signature $(2,2)$, take $L=U\perp U$ with the input $F$ of
\eqref{eq:corner}, writing $T$ for the height on $L_1=U$. The
vectors $\pm(1,1)\in U$ of norm $-1$ define the wall $T=1$. In the
zero row, the weakly holomorphic part of $-t\phi/2$ is
$4\pi t\max(T,T^{-1})$, which combines with the two binomials as
in Section~\ref{sec:weyl} to give
\[
 2e^{2\pi t(T+T^{-1})}
 \big(\cosh(2\pi t(T-T^{-1}))-\cos(2\pi((1,1),u))\big),
\]
vanishing on $T=1$ precisely when $((1,1),u)\in\ZZ$. The pole at
$2\ii$ contributes to the zero row through
\eqref{eq:corner} and to the incomplete integrals in
\eqref{eq:weylproduct}. Both contributions are analytic across
$T=1$.

At a cusp of divisibility two, let $L=U(2)\perp U$ with
$U(2)=\ZZ z+2\ZZ z'_0$, $(z,z'_0)=1$, and let $f$ be the scalar
form of \eqref{eq:corner}. Since $L+\ZZ z/2$ is an even unimodular
overlattice, \eqref{eq:cosets} gives $F=f(\ve_0+\ve_{z/2})$, whence
\[
 F_{\nu,n}=(1+(-1)^n)f,\qquad F_{L_1}=2f .
\]
Every odd row therefore cancels, polar terms included. In
\eqref{eq:weylproduct}, the two binomials have equal exponents and
bases $1\pm z_{\nu,0}$, multiplying to $1-z_{\nu,0}^2$ before
taking powers. On a wall its zeros lie at $(\nu,u)\in\tfrac12\ZZ$,
matching the overlattice where the primitive isotropic vector is
$z/2$ and \eqref{eq:Gcusp} replaces $(u,t)$ by $(2u,2t)$.

Adding a hyperbolic plane to the $(1,2)$ lattice yields
$L=U\perp U\perp A_1(-1)$, of signature $(2,3)$, where the weight
$-1/2$ form \eqref{eq:negquarter} still has the required type for
$r=s=0$. Along the cycle of $\QQ e_1$, the singular part
\eqref{eq:localmodel} is $-2\log(\sinh^2 d)$. At the cusp with
$L_1=U\perp A_1(-1)$, crossing the wall $(e_1,w)=0$ from the
negative to the positive side away from other walls retains only
$\nu=e_1/2$ in \eqref{eq:weyljump}, giving
\[
 \rho_+-\rho_-=-4\sqrt2\,\pi e_1 .
\]

The cycle itself is the symmetric space for $U\perp U$, on which
Theorem~\ref{thm:restriction} identifies the regularised value
with the lift of the scalar form
\[
 F_0\,\Theta_{A_1,0}(\tau;1)+F_\delta\,\Theta_{A_1,\delta}(\tau;1).
\]
Here $q^{-1/4}$ in $F_\delta$ pairs with $2q^{1/4}$ in the unary
theta series, so the contracted form is regular at infinity with
constant term $c_0(0)+2$ and has residue
$4\ii\Theta_{A_1,0}(2\ii;1)/g_0(2\ii)$ at $2\ii$.

A vector of norm $-1/4$ in the contributing class has the form
$\mu+n e_1/2$ with $\mu\in U\perp U$ and $n$ odd. Then
$Q(\mu)=(n^2-1)/4\ge0$, so $\mu^+=0$ forces $\mu=0$ and $n=\pm1$.
Only $\pm\delta$ are therefore incident along the cycle, and
by \eqref{eq:finitecycle} the regularised value minus the
analytic remainder is $2(\gamma_{\mathrm E}+\log\pi)$.

\subsection{Signature \texorpdfstring{$(3,1)$}{(3,1)}}\label{sec:ex31}

In the notation of Section~\ref{sec:bianchi}, take first the
full-level Eisenstein series of even weight $k\ge4$ normalised to
have first positive coefficient $1$,
\[
 f(\tau)=\frac{\zeta(1-k)}{2}
        +\sum_{m\ge1}\sigma_{k-1}(m)q^m.
\]
By Corollary~\ref{cor:L}, its lift has eigenvalue
$1+N(\mathfrak p)^{k-1}$ and standard $L$-function
$L(s,\widetilde\Phi(f))=\zeta_F(s)\zeta_F(s-k+1)$ (after dividing
the ideal coefficients by that of the unit ideal). Multiplying the
local geometric series evaluates the ideal sum of
Theorem~\ref{thm:ideal} as
$\sum_{\mathfrak b\mid\mathfrak m}N(\mathfrak b)^{k-1}$, and the
functional equations \eqref{eq:fullvalues} in
Appendix~\ref{app:mellin} give the horizontal average of the
$i$-th lift as
\[
 \frac{t}{N_i}\binom{2k-2}{k-1}
 \frac{d^{\,k-1/2}((k-1)!)^2}{2^{2k}\pi^{2k-1}}\,
                      \zeta_F(k)(XY)^{k-1}.
\]

Over the Gaussian field we can vary the order of the CM pole
while keeping the complete Bessel term at frequency one fixed.
Take $F=\QQ(\ii)$, $\mathfrak c_1=\ZZ[\ii]$ and $N_1=1$, so
$K_1'=\tfrac12\ZZ[\ii]$. With the weight one theta series
$\Theta_{K_1}(\tau;1)$ of \eqref{eq:Kpair}, consider
\[
 F_1(\tau)=\frac{\Theta_{K_1}(\tau;1)}{j(\tau)-j(\mathfrak z)},
 \qquad \mathfrak z=2\ii,\ \ii,\ \rho=e^{2\pi\ii/3}.
\]
Each input is regular at infinity. The denominator has a simple
zero in the coordinate $j$ on $X(1)$. The ramification of $j$
gives poles of orders $1$, $2$ and $3$ in $\tau$ at $2\ii$, $\ii$
and $\rho$, respectively.
$\Theta_{K_1,0}(\tau;1)$ is positive at $2\ii$ and $\ii$, and
nonzero at $\rho$ since $m^2+n^2\ge|m|+|n|$ implies
\[
 |\Theta_{K_1,0}(\rho;1)-1|\le
 \frac{4e^{-\pi\sqrt3}}{(1-e^{-\pi\sqrt3})^2}<1.
\]

At frequency $\lambda=1$, the contributing pairs $(n,\nu)$ are
$(1,1)$ and $(2,1/2)$. Because $c_0(1)=1$ and $c_{1/2}(1/4)=0$,
Theorem~\ref{thm:expansion} yields
\begin{equation}\label{eq:gaussianexample}
 t K_0(4\pi t)+\frac t2
 \left(\mathcal E_1(F_{1,0},I_{1,1})
      +\mathcal E_{1/4}(F_{1,1/2},I_{2,1/2})\right).
\end{equation}
For the first polar term in \eqref{eq:gaussianexample}, the
following table lists the contributions of the highest pole in
each orbit to \eqref{eq:polefunctional}. Primes denote
derivatives with respect to $h$.
\[
\begin{array}{ccccc}
 \toprule
 \mathfrak z & h & I_{1,1} & I'_{1,1} & I''_{1,1}\\
 \midrule
 2\ii&2&-2\pi\ii\overline{\beta_{2\ii,1}(F_{1,0},1)}&0&0\\
 \ii&1&-2\pi\ii\overline{\beta_{\ii,1}(F_{1,0},1)}
      &\pi\overline{\beta_{\ii,2}(F_{1,0},1)}&0\\
 \rho&\sqrt3/2&-2\pi\ii\overline{\beta_{\rho,1}(F_{1,0},1)}
      &\pi\overline{\beta_{\rho,2}(F_{1,0},1)}
      &\dfrac{\pi\ii}{4}\overline{\beta_{\rho,3}(F_{1,0},1)}\\
 \bottomrule
\end{array}
\]
Here $I'_{1,1}(h;t)=h^{-1}e^{-\pi t^2/h-4\pi h}$ and
$I''_{1,1}(h;t)=(\pi t^2/h^2-4\pi-1/h)I'_{1,1}(h;t)$. For a pole
of order $a$, the leading Laurent coefficient is
\[
 \beta_{\mathfrak z,a}(F_{1,0},1)
 =\frac{a!\,\Theta_{K_1,0}(\mathfrak z;1)e(-\mathfrak z)}
                      {j^{(a)}(\mathfrak z)},
\]
and expanding the quotient or applying \eqref{eq:beta} determines
the lower ones.

When $\mathfrak z=\ii$, all other translates modulo $\ZZ$ have
height at most $1/2$, the second incomplete integral has $n=2$ and
$I_{1,1}(1;t)=O(t^{-2}e^{-\pi t^2})$ by \eqref{eq:endpoint}.
Subtracting $t K_0(4\pi t)$ from \eqref{eq:gaussianexample} thus
leaves a term asymptotic to
\[
 \frac{\pi t}{2}\overline{\beta_{\ii,2}(F_{1,0},1)}\,e^{-\pi t^2-4\pi}.
\]
The lift is smooth since the input is regular at infinity.
The nonzero remainder rules out the homogeneous Casimir equation,
whose decaying solutions at this frequency are multiples of
$t K_0(4\pi t)$. The same two Laurent coefficients at $\ii$
give the correction to the binomial $1-e(\tr(u))e^{-4\pi t}$
for $\nu=1$ in \eqref{eq:product}.

Over the same field, add a principal part at the cusp by taking
\[
 (j(\tau)-748)\Theta_{K_1}(\tau;1)+
 \frac{\Theta_{K_1}(\tau;1)}{j(\tau)-1728}.
\]
The second summand gives the smooth lift above. Since
$j=q^{-1}+744+O(q)$ and $\Theta_{K_1,0}(\tau;1)=1+4q+O(q^2)$, the
zero component has vanishing constant term and the principal part
is
\[
 q^{-1}\ve_0+
 2q^{-3/4}(\ve_{1/2}+\ve_{\ii/2})
 +4q^{-1/2}\ve_{(1+\ii)/2}.
\]
By \eqref{eq:heegner}, any contributing matrix at height $h>1/2$
has $|b|=1$. Pairing opposite signs gives
$A(P_0)=c_\nu(-h^2)/(4h)$ in \eqref{eq:pointmass}. The table
lists the Heegner points of height $h>1/2$ modulo $\ZZ[\ii]$.
\[
 \begin{array}{ccc}
 \toprule
 h&u_0&A(P_0)\\
 \midrule
 1&0&1/4\\
 \sqrt3/2&1/2,\ \ii/2&1/\sqrt3\\
 1/\sqrt2&(1+\ii)/2&\sqrt2\\
 \bottomrule
 \end{array}
\]
Writing $\lambda=(a+\ii b)/2$ with $a,b\in\ZZ$, the jump
\eqref{eq:jump} at frequency $\lambda$ for $t>1/2$ off these
heights is
\begin{align*}
 &\pi\mathbf1_{t<1}J_{0,\lambda}(t,1)\\
 &\quad+2\pi\big((-1)^a+(-1)^b\big)\mathbf1_{t<\sqrt3/2}
                       J_{0,\lambda}(t,\sqrt3/2)\\
 &\quad+4\pi(-1)^{a+b}\mathbf1_{t<1/\sqrt2}
                       J_{0,\lambda}(t,1/\sqrt2).
\end{align*}
At frequency zero the first correction is $\pi t\log t$.
For odd $a+b$ the contributions from the two points of height
$\sqrt3/2$ cancel.

In weight three for $D=-4$, take $\mathfrak z=2\ii$ (whose
effective stabiliser is trivial) and
$F_1=\mathbb P_{3,-1}^{\mathfrak z}\ve_0$ in \eqref{eq:ellP},
which vanishes at infinity. By \eqref{eq:singlepole}, the source
in either Casimir equation is
\[
 8\pi\,\overline{(\xi_3\Theta_{M_1,3})_0(2\ii,P)} ,
\]
where the subscript denotes the zero class of $D_{M_1}$.

In the $X^2Y^2$ component of the zero row,
Proposition~\ref{prop:zero} has $a=1$ and $h=1$. The
elliptic residue of $y\overline{\Theta_{K_1}(\tau;1)}$ is
$8\ii\overline{\Theta_{K_1,0}(2\ii;1)}$, which \eqref{eq:raised}
multiplies by $\binom21/(4\pi)$ to give $-8\Theta_{K_1,0}(2\ii;1)$.
With prefactor $-1/t$ in \eqref{eq:expansion} and vanishing
endpoint pairings by \eqref{eq:angular}, the horizontal average is
\[
 \frac{8\Theta_{K_1,0}(2\ii;1)}{t}X^2Y^2+O(e^{-ct^2})
 \qquad(t\to\infty)
\]
for some $c>0$, arising entirely from the interior pole.

For the nonconstant Fourier coefficients, put $p=\gamma(2\ii)$ and take
$a_{p,1}$ from Proposition~\ref{prop:reflection} with $a=\ve_0$.
Here $R_p$ has a simple pole at $p$ and a double pole at $\bar p$,
whose residues after multiplying by $e(-m\tau)$ are
\[
 2\ii h_p a_{p,1}e(-mp),\qquad
 -2\ii h_p(1+4\pi m h_p)a_{p,1} e(-m\bar p).
\]
For $m=|\nu|^2>0$, \eqref{eq:reflection} combines the two
parenthesised terms in \eqref{eq:expansion} into
\begin{align*}
 4\pi\sum_{p\bmod\ZZ} h_p\overline{(a_{p,1})_\nu}
 \big[&e(m\bar p)\big(I_{n,\nu}(\infty;t)-I_{n,\nu}(h_p;t)\big)\\
 &{}-(1+4\pi m h_p)e(mp)I_{n,\nu}(\infty;t)\big].
\end{align*}
At $\lambda=1$, summing over $(n,\nu)=(1,1)$ and $(2,1/2)$
recovers all five components from the complementary integral at
$p$ and the residue at $\bar p$.

For the full-level lift with $D=-4$ and $k=2$, consider
\[
 f(\tau)=\frac1{2\pi\ii}\frac{j'(\tau)}{j(\tau)-1728}
       =-1-984q-574488q^2+O(q^3),
\]
which has a simple pole at $\ii$ of residue $1/(\pi\ii)$. Since
$\omega_{\ii}=2$ in \eqref{eq:fullcasimir} and the prefactor of
\eqref{eq:twistedlift} is $-1$, the Casimir source is
$-\overline{\xi_2\pair{\Theta_{\widetilde M_1,2}(\cdot,P)}{\mathfrak v_1}(\ii)}$
and the horizontal average is
$2tL'(-1,\chi_{-4})XY+O(e^{-ct^2})$.

The unit ideal corresponds to $\lambda=1/(2\ii)$, with $n=1$,
$\nu=2\ii$, $m=1$ and $\ii\lambda/|\lambda|=1$ in
\eqref{eq:fullfourier}. By Theorem~\ref{thm:ideal}, the complete
term is
\[
 984t\left((X^2+Y^2)K_1(2\pi t)+2XY K_0(2\pi t)\right).
\]
At the highest translate $\ii$, the residue of $f(\tau)e(-\tau)$
is $e^{2\pi}/(\pi\ii)$, contributing
\[
 -2e^{2\pi}\int_0^1
 \left(2(X^2+Y^2)+\frac{t}{y}XY\right)
      e^{-\pi t^2/(4y)-4\pi y}\dd y ,
\]
while the remaining translates contribute
$O((1+t)e^{-\pi t^2/2})$. At the ramified prime $(1+\ii)$,
divisibility still forces $n=1$, now with index $2$, replacing
$984$ by $574488$ at the corresponding frequency. The Hecke
relation $T_{(1+\ii)}\widetilde\Phi(f)=\widetilde\Phi(T_2 f)$ of
Theorem~\ref{thm:hecke} matches both the complete and incomplete
terms.

Take $F=\QQ(\sqrt{-5})$, $D=(-4)\cdot5$ and
$\mathfrak c_i=(3,1+\sqrt{-5})$ of norm $3$. This ideal is
nonprincipal since $a^2+5b^2=3$ has no integral solution. The
two local factors of the genus character can require different
diagonal entries. For $\mat{4}{0}{0}{5}\in M_1$ of determinant
$20$, \eqref{eq:genus} evaluates the $2$-factor at $5$ and the
$5$-factor at $4$, giving product $1$ although neither diagonal
entry is coprime to $20$.

In the $\mathfrak c_i$-component, take $k=4$ and
\[
 f=\frac{E_4}{j-1728}=q+1224q^2+1009692q^3+O(q^4),
\]
vanishing at infinity with a double pole at $\ii$. The frequency
$\lambda=1/\sqrt D$ gives $\mathfrak m=\mathfrak c_i$, allowing
only $n=1$, with $\nu=3\sqrt D$, $m=3$ and
$\ii\lambda/|\lambda|=1$. The complete term in component $j$ is
\[
 -336564\,t\binom6j K_{j-3}(4\pi t/\sqrt{20}).
\]
Applying $\tau\mapsto-1/\tau$ gives $E_4'(\ii)=2\ii E_4(\ii)$ and
$j'''(\ii)=3\ii j''(\ii)$, so the two coefficients at $\ii$ in
\eqref{eq:polefunctional} are
\[
 \beta_{\ii,2}(f,3)=\frac{2e^{6\pi}E_4(\ii)}{j''(\ii)},\qquad
 \beta_{\ii,1}(f,3)=\ii(1-6\pi)\beta_{\ii,2}(f,3).
\]
With $dN_i=60$ in \eqref{eq:poly} and \eqref{eq:incomplete}, this
pole contributes
\[
 \pi\overline{\beta_{\ii,2}(f,3)}
 \left(P_{1,3\sqrt D}(1;t)e^{-\pi t^2/60-12\pi}
         +2(6\pi-1)I_{1,3\sqrt D}(1;t)\right)
\]
to $\mathcal E_3(f,I_{1,3\sqrt D})$. Without $e(-3\tau)$, the same
Laurent coefficients yield
\[
 \Res_{\ii}(f,B)=\frac{E_4(\ii)}{j''(\ii)}
                              \big(\partial_\tau B(\ii)+\ii B(\ii)\big)
\]
for the test function in \eqref{eq:fullcasimir}. The stabiliser
at $\ii$ has order two and accounts for the factor $1/2$.
On the translation cylinder $\ii$ has multiplicity one.

\subsection{Signatures \texorpdfstring{$(3,2)$ and $(3,3)$}{(3,2) and (3,3)}}

Adding a second hyperbolic plane to $U\perp A_1$ yields
$L=U\perp U\perp A_1$, of signature $(3,2)$, with the same Weil
representation. We may therefore lift the
weight $1/2$ form
\eqref{eq:unaryinput}. For $r=s=1$, the six components $X_aY_b$
($a\in\{0,1,2\}$, $b\in\{0,1\}$, with $0$ denoting the last
coordinate in \eqref{eq:Gcusp}) transform under
$\mathrm O(3)\times\mathrm O(2)$. Since the input vanishes
at infinity there are no singular cycles, and $(\Omega+2)\Phi_L(F;H)$
equals the residue term in
\eqref{eq:Gcasimir}.

With $L_1=U\perp A_1$, the six entries of \eqref{eq:Gmoment} are
\[
 \begin{array}{c|cc}
 &Y_1&Y_0\\ \hline
 X_a\ (a=1,2)&(\nu^+)_a(\nu^-)_1&
            \dfrac{\ii nt}{\sqrt2\,y}(\nu^+)_a\\[5pt]
 X_0&\dfrac{\ii nt}{\sqrt2\,y}(\nu^-)_1&
                   \dfrac1{4\pi y}-\dfrac{n^2t^2}{2y^2}
 \end{array}
\]
By \eqref{eq:Gcross}, the zero row of $X_0Y_0$ is
\[
 \frac{t}{4\pi}\Phi_{U\perp A_1}(F;1)(g_1),
\]
recovering the $(2,1)$ lift computed above, including its first
frequency generated by the pole at $\ii$.

Choose $g_1$ so that $e_1$ lies in the positive subspace, and
consider frequency $\lambda=e_1$. Since $e_1/2\in L_1'$, the
contributing pairs $(n,\nu)$ are $(1,e_1)$ and $(2,e_1/2)$, with
complete coefficients $c_0(1)=1$ and $c_{e_1/2}(1/4)=0$. For
$X_0Y_0$, the first pair has $\sigma=1$ and
\[
 \mathcal I_{1,e_1}(h;t)
 =\frac{1}{4\pi} I_0(4\pi,\pi t^2;h)
             -\frac{t^2}{2} I_{-1}(4\pi,\pi t^2;h),
\]
so \eqref{eq:Gcomplete}, including the factor $2t$ from
\eqref{eq:Gfourier}, gives the complete contribution
\[
 \frac{t}{\pi}K_0(4\pi t)-4t^2K_1(4\pi t).
\]
Both pairs enter the polar terms of
\eqref{eq:Gfourier}. At $\ii$, the derivative term for $(1,e_1)$
is
\[
 2\pi t\,\overline{
 \frac{2e^{2\pi}\Theta_{A_1,0}(\ii;1)}{j''(\ii)}}
 \left(\frac{1}{4\pi}-\frac{t^2}{2}\right)e^{-4\pi-\pi t^2},
\]
while $(2,e_1/2)$ carries $e^{-4\pi t^2}$ and contributes solely
through the pole terms.

Restricting to the orthogonal complement of a negative vector
lowers the signature to $(3,1)$. Suppose $M_i\perp C(-1)\subseteq L$
has finite index, where $M_i$ is as in \eqref{eq:lattice} and
$C=\ZZ$ with $Q_C(x)=ax^2$ ($a\in\ZZ_{>0}$). For $s=0$ and
$r=k-1$, Theorem~\ref{thm:restriction} produces a weight $k$
Bianchi input
\begin{equation}\label{eq:unary}
 F_{i,\gamma}(\tau)=\sum_{\delta\bmod 2a} F_{\gamma,\delta}(\tau)
       \sum_{n\equiv\delta\ (2a)}q^{n^2/(4a)} ,
\end{equation}
with $F_{\gamma,\delta}$ indexed on $M_i\perp C(-1)$ via
\eqref{eq:cosets}. For $s=j=1$ and $h(x)=x$, each summand of the
unary series acquires a factor $n/(2a)$. For \eqref{eq:unary},
a double pole $p$ of $F$ contributes to \eqref{eq:lap} through
the pairing $\Res_p(F_i,\xi_k\Theta_{M_i,k})$, which equals
\[
 \frac1{\omega_p}\sum_{\gamma,\delta}\sum_{b=1}^2
 \big([(\tau-p)^{-b}]F_{\gamma,\delta}\big)
 \left.\partial_\tau^{b-1}\!
 \left(\Theta_{C,\delta}(\tau;1)
       (\xi_k\Theta_{M_i,k})_\gamma(\tau,P)\right)\right|_{\tau=p}.
\]
Thus the derivative acts on both the unary theta series and the
Bianchi kernel.

Concretely, let $f,g$ be an isotropic basis of the second $U$ in
$L=U\perp U\perp A_1$ with $(f,g)=1$. Then $f+g$ and $f-g$ have
norms $1$ and $-1$ and span an index-$2$ sublattice, giving
$M_1=U\perp A_1\perp A_1$ for $\QQ(\ii)$ on the orthogonal
complement of $f-g$. In the discriminant groups of the two
rank-one summands, the isotropic subgroup is generated by the pair
of nonzero classes, so \eqref{eq:cosets} sends $\ve_\gamma$ of
$A_1'/A_1$ to
\[
 \ve_{\gamma,0,0}+\ve_{\gamma,1,1},
\]
with the last two indices modulo $2$. In \eqref{eq:unary}, the
form \eqref{eq:unaryinput} therefore contracts to
$\Theta_{K_1}(\tau;1)/(j-1728)$ from Section~\ref{sec:ex31}. For
$r=s=0$,
\[
 \Phi_L(F;1)(g_0\oplus1)
       =4\,\Phi_{M_1,1}\!\left(\frac{\Theta_{K_1}(\tau;1)}{j-1728}\right)(P),
\]
where $g_0$ represents $P\in\HH_3$ and the factor $4$ comes from
\eqref{eq:lift}. For $r=s=1$, the components linear in the
$(f-g)$-coordinate restrict to zero because each odd unary sum for
$a=1$ vanishes.

In signature $(3,3)$ the component $X_0Y_0$ shows why the last
line of \eqref{eq:Gfourier} needs a common cutoff. Take
$L=U\perp U\perp U$, $r=s=1$ and the weight zero form $F$ of
\eqref{eq:corner}. In $L_1=U\perp U$ choose an isotropic basis
$f,g$ of the first plane with $(f,g)=1$. The line through
$\nu=f-g$ and a negative line of irrational slope in the second
plane span a negative subspace meeting $L_1$ in $\ZZ\nu$. Choose
$(\nu,u)=1/2$ and $t>1$. Then $g_1$ lies on the cycle of $\nu$,
whereas the frame in $L$ avoids all cycles because
\eqref{eq:Gcusp} would require $b=0$ and $A=\pm1/2$.

Here $\sigma=1$, $c_0(-1)=1$ and $c_0(0)=0$. In the final line of
\eqref{eq:Gfourier}, only $\pm\nu$ appear, both with phase
$(-1)^n$ and common moment
\[
 \mathcal P_{n,\pm\nu}(y;t)=
       \frac1{4\pi y}-\frac{n^2t^2}{2y^2}.
\]
For $X_0Y_0$, \eqref{eq:alternating} shows that the zero row and
these two vectors together contribute
\[
 \frac{t}{4\pi}\Phi_{U\perp U}(F;1)(g_1)
 +\frac{t}{2\pi}\left(2+\gamma_{\mathrm E}+
                                \log\frac{4t^2}{\pi}\right),
\]
where the first term uses the regularised value on the cycle
in $L_1$. Taking finite parts separately in $n$ would leave an
alternating series whose terms grow like $\log n$. The common cutoff
in Theorem~\ref{thm:Gfourier} therefore
cannot be omitted.

\subsection{Signatures \texorpdfstring{$(4,1)$ and $(4,2)$}{(4,1) and (4,2)}}

Take $L=U\perp A_1^3$ with $Q(\nu)=|\nu|^2$ on $A_1^3=\ZZ^3$, and
set $s=0$, $r=j=2$ and $h_2(X')=X_1^2-X_2^2$. The positive
definite theta series
\[
 F(\tau)=\sum_{\nu\in\frac12\ZZ^3} h_2(\sqrt2\nu)
                      q^{|\nu|^2}\ve_{\nu+\ZZ^3}
\]
is a cusp form of weight $7/2$. At frequency $\lambda=(1,0,0)$,
symmetry in the first two coordinates forces $c_0(1)=0$, while
$\pm\lambda/2$ give $c_{\lambda/2}(1/4)=1$, leaving only $n=2$.
With $h_2(\sqrt2\lambda)=2$, $\ell=5/2$ and divisor factor $2^3$,
\eqref{eq:GMS} gives the coefficient
\[
 64t(t/2)^{5/2}K_{5/2}(4\pi t)
\]
for the already harmonic polynomial $h_2$.

In the same weight, take the elliptic Poincar\'e series
\[
 F=\mathbb P_{7/2,-1}^{2\ii}\ve_0 ,
\]
vanishing at infinity. For $P=X_0^2$, we have
$\pr_+P=X_0^2-|X|^2/4$ and trace $H_{0,0}=1/4$. Since the elliptic
coefficient is $\ve_0$, the stabiliser is trivial and
$y^{\kappa-2}=2^{3/2}$ at $2\ii$, equations \eqref{eq:Gprojection}
and \eqref{eq:singlepole} yield
\[
 \Phi_L(F;X_0^2)(g)-
 \Phi_L\big(F;X_0^2-|X|^2/4\big)(g)
       =2\sqrt2\,\Theta_L(2\ii,g;1)_0 .
\]
Every summand in the theta component on the right is positive, so
harmonic projection
alters the lift at every frame.

In signature $(4,2)$, take $L=U\perp U\perp A_1^2$,
$H=X_1^2-X_2^2$ and the weight-three form
\[
 F=P_{3,-1}\ve_0+
                  \mathbb P_{3,-1}^{2\ii}\ve_0 ,
\]
with principal part $q^{-1}\ve_0$ at infinity and residue
$4\ii\ve_0$ at $2\ii$. At a point on just one cycle, defined by a
vector $\lambda\in L$
of norm $-1$, the two signs together give the singular part
\eqref{eq:localmodel} ($\alpha=3$),
\[
 \frac{\omega_1^2-\omega_2^2}{8\pi^3\sinh^4 d},
\]
whose absolute integral in the four normal directions diverges
logarithmically. By Theorem~\ref{thm:current} and
\eqref{eq:singlepole},
\[
 \Omega\Phi_L(F;H)=
 -32\pi\,\overline{(\xi_3\Theta_L(\cdot,g;H))_0(2\ii)}
 -\frac1{4\pi}\!\sum_{\substack{\lambda\in L\\Q(\lambda)=-1}}
      H(\partial_{\lambda^+})\delta(\lambda^+),
\]
where the elliptic series gives the smooth source and the
parabolic series gives the second-order normal derivatives.

\appendix

\section{Identities for the theta kernels}\label{app:kernels}

In the Fourier transform of \eqref{eq:schwartz}, write $(X,Y)$ for
$\lambda$ and $(X',Y')$ for the dual variable, and generate the
polynomial moments by inserting
\[
 \exp\left(A\cdot X+B\cdot Y-\frac{A^2+B^2}{8\pi y}\right)
\]
into the Gaussian, where $A^2=A\cdot A$ and $B^2=B\cdot B$.
Completing the squares produces
$(-\ii\tau)^{-b^+/2}(\ii\bar\tau)^{-b^-/2}$, while the
$(A,B)$-part of the exponent becomes
\[
 \frac{A\cdot X'}{\tau}+\frac{B\cdot Y'}{\bar\tau}
 -\frac{|\tau|^2}{8\pi y}
      \left(\frac{A^2}{\tau^2}+\frac{B^2}{\bar\tau^2}\right).
\]
Thus the heat parameter transforms to $y/|\tau|^2$. Extracting
bidegree $(r,s)$ and restoring $y^{b^-/2+s}$ yields the second
identity in \eqref{eq:schwartz}, while the first follows from
$Q_+(\lambda)+Q_-(\lambda)=Q(\lambda)$.

\begin{proof}[Proof of Lemma~\ref{lem:Gheat}]
Write $E_X,E_Y$ for the Euler operators. Since
$B_{ia}=-Y_a\partial_{X_i}-X_i\partial_{Y_a}$,
\[
 \sum_{i,a}B_{ia}^2
 =|Y|^2D_++|X|^2D_-+2E_XE_Y+b^-E_X+b^+E_Y .
\]
The compact terms act on the harmonic factor by
$r(r+b^+-2)+s(s+b^--2)$, so $\Omega$ sends $H h(|Y|^2)$ to $H$
times
\begin{align*}
 &4|X|^2|Y|^2 h''(|Y|^2)\\
 &\quad+\big((4r+2b^+)|Y|^2+(4s+2b^-)|X|^2\big)h'(|Y|^2)\\
 &\quad+(r+s)(r+s+b^++b^--2)h(|Y|^2).
\end{align*}
The orthogonal group fixes $q^{Q(\lambda)}$, and
$\mathcal L_\kappa^\HH$ sends $q^{Q(\lambda)}f(y)$ to
$q^{Q(\lambda)}(-y^2 f''-\kappa y f'+4\pi Q(\lambda)y^2 f')$.
Substitute $f(y)=y^{s+b^-/2}e^{-2\pi y|Y|^2}$ and use
$|X|^2=|Y|^2+2Q(\lambda)$. On each summand, $-4\mathcal L_\kappa^\HH$
then acts as $\Omega$ minus the scalar
\[
 (r+s)(r+s+b^++b^--2)-(2r+b^+-2)(2s+b^-)
                 =(r-s-b^-)(r-s+b^+-2).
\]
Normal convergence justifies termwise summation.
\end{proof}

For \eqref{eq:tracekernel}, let $P$ have bidegree $(a,s)$ and be
harmonic in $Y$. By \eqref{eq:heatpoly}, the commutator
$[D_+,|X|^2]=4E_X+2b^+$ yields
\[
 (|X|^2P)_y=
 \left(|X|^2-\frac{a+b^+/2}{2\pi y}
                 -\frac{D_+}{16\pi^2y^2}\right)P_y .
\]
When $-R_\ell/(2\pi)$ acts on the summand for $P$, differentiating
the positive Gaussian produces the first term, the weight together
with $y^{s+b^-/2}$ gives the second (since
$\ell+s+b^-/2=a+b^+/2$), and $\partial_yP_y=D_+P_y/(8\pi y^2)$
gives the third, proving \eqref{eq:tracekernel}.

By the same commutator, any polynomial $P$ homogeneous of degree
$r$ in $X$ ($b^+\ge2$) has harmonic projection
\begin{equation}\label{eq:projectionexplicit}
 \pr_+P=\sum_{l=0}^{\lfloor r/2\rfloor}
 \frac{(-1)^l |X|^{2l}D_+^l P}
 {4^l l!\prod_{a=1}^l(r+b^+/2-1-a)} .
\end{equation}
Indeed, for each $l\ge1$ applying $D_+$ to $|X|^{2l}D_+^lP$ yields
\[
 |X|^{2l}D_+^{l+1}P+
 4l(r+b^+/2-1-l)|X|^{2l-2}D_+^lP
 \qquad (l\ge1),
\]
so consecutive terms telescope under $D_+$, while the sum is
congruent to $P$ modulo $|X|^2$. Subtracting $\pr_+P$ and dividing
successively by $|X|^2$ yields the remaining terms $H_{r-2l,0}$ in
\eqref{eq:Gprojection}.

We verify \eqref{eq:weylkernel} term by term. Omit the basis vector
and divide both sides after differentiation by
\[
 y^{(b^--1)/2} e(\bar\tau Q(\nu))e^{-2\pi y(\nu,w)^2}.
\]
Using $\Hess(\nu,w)(U,V)=-(\nu,w)(U,V)$, we obtain on the left
\[
 (16\pi^2y^2(\nu,w)^2-4\pi y)(\nu,U)(\nu,V)
                  +(4\pi y(\nu,w)^2+1)(U,V).
\]
By \eqref{eq:heatpoly}, the summand of $-8\pi\Theta_{L_1}$ with
polynomial $Y\mapsto(Y,U)(Y,V)$ is the common factor above times
$-2y(U,V)-8\pi y^2(\nu,U)(\nu,V)$, and applying $R_{\kappa-2}$ and
dividing by the common factor produces the same expression.

We compute the factor of automorphy in \eqref{eq:transformation}
in the Hermitian model of Section~\ref{sec:geometry}. Put
$g_P=\mat{\sqrt t}{u/\sqrt t}{0}{1/\sqrt t}$ and write
$g g_P=g_{gP}w$ with $w\in\mathrm{SU}(2)$. The coordinates
\eqref{eq:coords} apply the isometry at $(0,1)$ to
$g_P^{-1}\cdot\lambda$. Setting
\[
 Z=\frac{1}{\sqrt2}
 \begin{pmatrix}x_3&x_1+\ii x_2\\x_1-\ii x_2&-x_3\end{pmatrix},
\]
we have $p_2(x;X,Y)=(Y,-X)Z(X,Y)^t$. Since
$\mat{0}{-1}{1}{0}w=\bar w\mat{0}{-1}{1}{0}$, taking the
$r$-th power gives $p_k(w x)=\rho_{2r}(\bar w)p_k(x)$. Reading the
bottom row of $g g_P$ shows $J(g,P)=\sqrt{t/t(gP)}\,\bar w$, and
homogeneity of degree $2r$ in $X,Y$ supplies the factor
$t(gP)^{-r}$.

\begin{proof}[Proof of Lemma~\ref{lem:heat}]
Set $z=\sqrt2x_4$ and write
\[
 R=t^{-1}p_2(v_i(\lambda))=t^{-1}(-\bar C X^2+BXY+CY^2),
 \quad B=\sqrt2x_3,\quad C=\frac{\nu-bu}{\sqrt{N_i}}.
\]
Differentiating \eqref{eq:coords} gives
\[
\begin{array}{c|rrrr}
 & -\bar C & B & C & z\\ \hline
 t\partial_u       & 0&-\bar C&-(z-B)/2&-\bar C\\
 t\partial_{\bar u}& (z-B)/2&-C&0&-C\\
 t\partial_t       & 0&-z&0&-B
\end{array}
\]
For either operator in \eqref{eq:casimir}, direct substitution
yields $4\mathcal D R=3R$, $4\mathcal D z=3z$ and
\[
 \mathcal D(R^2)=2R^2,\qquad \mathcal D(Rz)=2Rz,\qquad
 \mathcal D(z^2)=2z^2+2Q_i(\lambda),
\]
so the product rule gives
\[
 4\mathcal D(R^r f(z))=R^r\left((z^2+4Q_i(\lambda))f''(z)
                 +(2k+1)z f'(z)+(k^2-1)f(z)\right).
\]
Since $Q_i(\lambda_{v_i^-})=-z^2/4$, each summand is
$R^r q^{Q_i(\lambda)}\sqrt y\,e^{-\pi yz^2}$. As
$\mathcal L_k^\HH(q^m g(y))=q^m(-y^2g''-kyg'+4\pi my^2g')$,
setting $g(y)=\sqrt y\,e^{-\pi yz^2}$ verifies \eqref{eq:heat}
termwise, and the Gaussian of
$Q_i(\lambda_{v_i^+})-Q_i(\lambda_{v_i^-})$ justifies summation
with derivatives on compact sets.
\end{proof}

For Proposition~\ref{prop:zero}, iterating
$R_{\ell+2j}(y^{-v}q^m)=
\big((\ell+2j-v)y^{-v-1}-4\pi m y^{-v}\big)q^m$ yields
\[
 R_\ell^a q^m=q^m
 \sum_{j=0}^a\binom aj
 \frac{(\ell+a-1)!}{(\ell+a-j-1)!}
           (-4\pi m)^{a-j}y^{-j}.
\]
Applying this in weight $k-2a$ to $q^{|\nu|^2/N_i}$ and
multiplying by $\binom ra (N_i/(4\pi))^a h(\nu)$ (with
$a=\min(b,r-b)$) recovers the coefficient of $X^{2r-2b}Y^{2b}$ in
$P_{0,\nu}q^{|\nu|^2/N_i}$ from \eqref{eq:poly}.

\section{Gaussian moments and constant terms}\label{app:mellin}

In \eqref{eq:rows} with $b=0$, set $v=A-(\nu,u)$, so both last
coordinates in \eqref{eq:Gcusp} equal $v/(\sqrt2\,t)$. For a
parameter $w$,
\[
 \int_\RR e^{-\pi y v^2/t^2+w v/(\sqrt2 t)}e(nv)\dd v
 =\frac{t}{\sqrt y}e^{-\pi n^2t^2/y}
       \exp\left(\frac{\ii nt}{\sqrt2 y}w+
                            \frac{w^2}{8\pi y}\right).
\]
Replace $w$ by $\partial_{X_0}+\partial_{Y_0}$ and apply the
identity to $P_y$. The linear term translates the two coordinates
by the same amount. In the quadratic term the pure derivatives
cancel those in \eqref{eq:heatpoly}, leaving the mixed derivative
$2\partial_{X_0}\partial_{Y_0}$. This establishes
\eqref{eq:Gmoment} and \eqref{eq:zerob}.

The last line of \eqref{eq:Gfourier} contains an infinite
sum with a single upper limit $T$. To evaluate its finite part
we take the Mellin transform of the whole sum. Write
$\operatorname{Li}_z(e(\theta))=\sum_{n\ge1}e(n\theta)n^{-z}$
for $\Re z>1$ and use its continuation elsewhere. For
$\theta\in\RR/\ZZ$, $\delta\in\RR$, $h\in\ZZ_{\ge0}$ and $t>0$,
\begin{equation}\label{eq:Gmellin}
\begin{split}
 &\FP_T\sum_{n\ge1}e(n\theta)n^h
             \int_0^T y^{\delta-1}e^{-\pi n^2t^2/y}\dd y\\
 &\qquad=\CT_{z=0}
   (\pi t^2)^{\delta-z}\Gamma(z-\delta)\operatorname{Li}_{2z-2\delta-h}(e(\theta)).
\end{split}
\end{equation}
Inserting $y^{-z}$ and integrating to infinity for
$\Re z>\delta+(h+1)/2$ yields the expression on the right (before
taking the constant term) by absolute convergence. Mellin
inversion recovers the common truncation upon multiplying by
$T^z/z$ and integrating against $\dd z/(2\pi\ii)$ along a vertical
line also to the right of $0$.

For $\theta\ne0$, multiplying by $(1-e(\theta))^j$ expresses the
Dirichlet series in terms of $j$-th differences of $n^{-z}$ and
finitely many initial terms. Since these differences are
$O((1+|z|)^j n^{-\Re z-j})$ on bounded vertical strips,
$\operatorname{Li}_z(e(\theta))$ continues to an entire function
of polynomial vertical growth, locally uniformly away from
$\theta=0$ (and $\zeta$ has the same behaviour away from its
simple pole at $1$). The gamma factor decays exponentially,
so we may shift the line to $\Re z=-\eta$ for small $\eta>0$.
The new integral is $O(T^{-\eta})$. The positive poles give
powers of $T$ times polynomials in $\log T$. At $z=0$, the
coefficient of $z^j$ in $T^z$ is $(\log T)^j/j!$. Hence the
part of the residue independent of $\log T$ is precisely
the Laurent constant on the right of \eqref{eq:Gmellin}.
This proves the equality even when the Mellin transform has
a pole at zero.

Setting $\delta=-1/2$ and $h=0$ in \eqref{eq:Gmellin} for
Theorem~\ref{thm:weylproduct} gives
\begin{equation}\label{eq:weylmellin}
\begin{split}
 &2t\CT_{z=0}(\pi t^2)^{-1/2-z}\Gamma(z+1/2)\operatorname{Li}_{1+2z}(e(\theta))\\
 &\qquad=
 \begin{cases}
 \gamma_{\mathrm E}-\log(4\pi t^2),&\theta=0,\\
 -2\log(1-e(\theta)),&\theta\ne0 ,
 \end{cases}
\end{split}
\end{equation}
using $\Gamma'(1/2)/\Gamma(1/2)=-\gamma_{\mathrm E}-2\log 2$ in
the expansion of $\zeta(1+2z)$ at $\theta=0$, and the radial limit
$\operatorname{Li}_1(e(\theta))=-\log(1-e(\theta))$ for
$\theta\ne0$.

In the signature $(3,3)$ example of Section~\ref{sec:examples},
pairing opposite signs yields
\begin{equation}\label{eq:alternating}
\begin{split}
 &4t\FP_T\sum_{n\ge1}(-1)^n
 \int_0^T\left(\frac1{4\pi y}-\frac{n^2t^2}{2y^2}\right)
                  e^{-\pi n^2t^2/y}\dd y\\
 &\qquad=\frac{t}{2\pi}
     \left(2+\gamma_{\mathrm E}+\log\frac{4t^2}{\pi}\right),
\end{split}
\end{equation}
since the two contributions of \eqref{eq:Gmellin} combine into
\[
 \frac{t}{\pi}\CT_{z=0}
 (1-2z)(\pi t^2)^{-z}\Gamma(z)\operatorname{Li}_{2z}(-1),
\]
and $\operatorname{Li}_s(-1)=(2^{1-s}-1)\zeta(s)$ has value $-1/2$
and derivative $\tfrac12\log(2/\pi)$ at $s=0$.

For the two Bianchi expansions we need the following constant
term, where $L(s,1)=\zeta(s)$ for the trivial character of
conductor one.

\begin{lemma}\label{lem:mellin}
For $a>0$, let $\chi$ be the trivial character of conductor one with
$r$ even, or an odd primitive quadratic character with $r$ odd.
The finite part
\begin{equation}\label{eq:mellinsum}
 \FP_T\sum_{n\ge1}\chi(n)\sum_{b=0}^{\lfloor r/2\rfloor}
 \frac{(-1)^b r!\, a^b n^{r-2b}}{4^b b!(r-2b)!}
        \int_0^T y^{b-1}e^{-an^2/y}\dd y
\end{equation}
is
\[
 \begin{cases}
  2^{1-r}\binom{2r}{r} L'(-r,\chi), & r>0,\\
  \tfrac12(\log a+\gamma_{\mathrm E})-\log(2\pi),& r=0.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Expanding $\chi$ as a finite Fourier series on its period and
applying \eqref{eq:Gmellin} with $\delta=b$, $h=r-2b$ and
$\pi t^2=a$ gives
\begin{equation}\label{eq:mellin}
 \CT_{s=0}\,a^{-s}L(2s-r,\chi)
 \sum_b\frac{(-1)^b r!}{4^b b!(r-2b)!}\Gamma(s-b).
\end{equation}
When $r>0$, parity gives $L(-r,\chi)=0$, and
the residue of the gamma sum is
\[
 \sum_b\frac{r!}{4^b(b!)^2(r-2b)!}=2^{-r}\binom{2r}{r},
\]
since the sum on the left is
$2^{-r}[x^r](1+2x+x^2)^r$. When $r=0$, substituting
$\zeta(0)=-1/2$ and $\zeta'(0)=-\log(2\pi)/2$ into
$a^{-s}\zeta(2s)\Gamma(s)$ gives the stated value.
\end{proof}

For the Eisenstein series of even weight $k\ge4$ in
Section~\ref{sec:ex31} with negative fundamental discriminant
$D=-d$, the two special values entering the constant term are
\begin{equation}\label{eq:fullvalues}
\begin{split}
 \frac{\zeta(1-k)}{2}
 &=(-1)^{k/2}\frac{(k-1)!}{(2\pi)^k}\zeta(k),\\
 L'(1-k,\chi_D)
 &=(-1)^{k/2-1}
 \frac{d^{\,k-1/2}(k-1)!}{2^k\pi^{k-1}}L(k,\chi_D).
\end{split}
\end{equation}
The first comes from the functional equation of $\zeta$ at $1-k$.
For the second, invariance of
\[
 (d/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi_D)
\]
under $s\mapsto1-s$, together with the residue
$2(-1)^{k/2-1}/(k/2-1)!$ of $\Gamma((s+1)/2)$ at $s=1-k$ and the
duplication formula at $k/2$, yields \eqref{eq:fullvalues}.

\section{Bessel integrals and the hyperbolic Green function}
\label{app:bessel}

For $A,B>0$, the substitution $y=\sqrt{B/A}\,v$ gives
\[
 I_\ell(A,B;\infty)=
 (B/A)^{\ell/2}\int_0^\infty v^{\ell-1}
       e^{-\sqrt{AB}(v+v^{-1})}\dd v
 =2(B/A)^{\ell/2}K_\ell(2\sqrt{AB}),
\]
proving \eqref{eq:Gcomplete}. At $\ell=-1/2$,
$K_{-1/2}(x)=\sqrt{\pi/(2x)}e^{-x}$ gives
$\sqrt{\pi/B}\,e^{-2\sqrt{AB}}$, which extends to $A=0$ by
monotone convergence.

At a finite endpoint, substituting $v=1/y$ in \eqref{eq:IG} gives
$I_{-1}(0,B;h)=B^{-1}e^{-B/h}$ (used in \eqref{eq:corner}). More
generally, for fixed $h>0$, $A\ge0$ and $\ell\in\RR$, one
integration by parts yields
\begin{equation}\label{eq:endpoint}
 I_\ell(A,B;h)
 =\int_{1/h}^\infty v^{-\ell-1}e^{-A/v-Bv}\dd v
 =\frac{h^{\ell+1}}B\,e^{-Ah-B/h}\big(1+O(B^{-1})\big)
\end{equation}
as $B\to\infty$, since $\partial_v(v^{-\ell-1}e^{-A/v})$ grows at
most polynomially for $v\ge1/h$.

Each component of \eqref{eq:poly} yields a single Bessel function.

\begin{lemma}\label{lem:bessel}
For $\nu\ne0$, the complete integral in \eqref{eq:incomplete}
satisfies \eqref{eq:bessel}. The incomplete integral is a finite
linear combination of integrals
\[
 \int_0^h y^{a-1}e^{-4\pi my-\pi n^2t^2/(N_i y)}\dd y,
 \qquad 0\le a\le r .
\]
\end{lemma}
\begin{proof}
Expanding \eqref{eq:poly} proves the assertion about the finite
endpoint. For the complete integral, put $\ell=|j-r|$. In terms
of the associated Laguerre polynomials the expansion reads
\begin{align*}
 [X^{2r-j}Y^j]P_{n,\nu}
 &=\begin{cases}
    \nu^\ell,& j\ge r,\\
    (-\bar\nu)^\ell,&j<r
   \end{cases}\\
 &\quad{}\times
 \sum_{2b+w=r-\ell}\frac{r!}{w!(b+\ell)!}
   \left(\frac{\ii nt}y\right)^w
   \left(\frac{N_i}{4\pi y}\right)^b L_b^{(\ell)}(4\pi my).
\end{align*}
For arbitrary $A,B>0$ we have
\begin{equation}\label{eq:laguerre}
 \int_0^\infty y^{\ell+b-1}e^{-Ay-B/y}L_b^{(\ell)}(Ay)\dd y
  =\frac{2(-1)^b}{b!}
    (B/A)^{\ell/2}B^b K_\ell(2\sqrt{AB}).
\end{equation}
Indeed, Rodrigues' formula and $b$ integrations by parts reduce
the left-hand side to the defining integral of $K_\ell$, since
$\partial_y^b(y^{b-1}e^{-B/y})=B^b y^{-b-1}e^{-B/y}$. The boundary
terms vanish at zero and infinity. At a finite upper endpoint
they must be retained.

Apply \eqref{eq:laguerre} termwise with arguments $4\pi m$ and
$\pi n^2t^2/N_i$. Since $2b+w=r-\ell$, we have
$\ii^w(-1)^b=\ii^{r-\ell}$. Also,
\[
 \sum_{2b+w=r-\ell}
 \frac{r!\,2^w}{w!b!(b+\ell)!}=\binom{2r}{j},
\]
by comparing the coefficient of $x^{r-\ell}$ in
$(1+2x+x^2)^r=(1+x)^{2r}$ and using the symmetry of the
binomial coefficients. Restoring the prefactor from
\eqref{eq:expansion} gives~\eqref{eq:bessel}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:green}]
Set $P_0=P_\lambda$. Substituting \eqref{eq:heegner} into
\eqref{eq:coords} gives $x_4=\sgn(b)\sqrt{2m}\,s$ and
$Q_i(\lambda_{v_i^+})=m(s^2-1)$, so in the arguments on the
right-hand side of \eqref{eq:raise3} the variable $s$ becomes
\[
 s+w\left(\frac{\overline{u-u_0}}h X^2+
 \frac{|u-u_0|^2+h^2-t^2}{th}XY-\frac{u-u_0}h Y^2\right)
 =s+w\,\frac{\sgn b}{\sqrt m}\,p_2(v_i(\lambda)).
\]
Substituting $s=\cosh d$ into the radial operator
$\partial_d^2+2\coth d\,\partial_d$ shows that, for $s>1$, $G_r$
satisfies
\[
 (s^2-1)G_r''+3sG_r'+(1-r^2)G_r=0 .
\]
Differentiating $r-1$ times for $r\ge1$ yields
$(s^2-1)G_r^{(r+1)}+(2r+1)sG_r^{(r)}=0$, and matching the leading
singularity at $s=1$ gives
\[
 G_r^{(r)}(s)=
 \frac{(-1)^r 2^r\Gamma(r+1/2)}{\sqrt\pi}
        (s^2-1)^{-r-1/2},
\]
which holds also for $r=0$ and proves \eqref{eq:radial}. Finally,
since $G_r=d^{-1}+O(1)$ near $0$, the flux through a hyperbolic
sphere of radius $d$ is
$4\pi\sinh^2(d)\,\partial_d G_r\to-4\pi$, yielding the point-mass
coefficient in~\eqref{eq:greeneq} upon integration by parts.
\end{proof}

For the normalisation in \eqref{eq:jumpkernel} of
Theorem~\ref{thm:layers}, suppose first $\lambda\ne0$.
Substituting $g(t)=t\,v(4\pi|\lambda|t)$ in the homogeneous
equation yields the modified Bessel equation of order $r$, and the
Wronskian
\[
 I_r'(x)K_r(x)-I_r(x)K_r'(x)=1/x
\]
gives $J_{r,\lambda}(h,h)=0$ and $\partial_t J_{r,\lambda}(h,h)=1$.
When $\lambda=0$, the same initial conditions determine $J_{r,0}$
in the span of $t^{1+r},t^{1-r}$ ($r>0$) or $t,t\log t$ ($r=0$).

Finally, for Theorem~\ref{thm:abel}, substituting
$s=\sqrt{T^2-t^2}$ gives
\begin{equation}\label{eq:abelweight}
 \int_t^\infty e^{-\pi n^2T^2/(N_i y)}
       \frac{T\dd T}{\sqrt{T^2-t^2}}
  =\frac{\sqrt{N_i y}}{2n}\,e^{-\pi n^2t^2/(N_i y)} .
\end{equation}
For $A,B,h>0$, evaluating \eqref{eq:IG} at $\ell=1/2$ yields
\begin{equation}\label{eq:abelerfc}
\begin{split}
 I_{1/2}(A,B;h)=\frac{\sqrt\pi}{2\sqrt A}
 \bigg[&
 e^{-2\sqrt{AB}}\erfc\left(\sqrt{B/h}-\sqrt{Ah}\right)\\
 &{}-e^{2\sqrt{AB}}\erfc\left(\sqrt{B/h}+\sqrt{Ah}\right)
 \bigg],
\end{split}
\end{equation}
since both sides vanish as $h\to0^+$ and have derivative
$h^{-1/2}e^{-B/h-Ah}$. Letting $h\to\infty$ gives
\begin{equation}\label{eq:abelcomplete}
 I_{1/2}(4\pi m,\pi n^2t^2/N_i;\infty)
    =\frac{\sqrt{N_i}}{2|\nu|}\,e^{-4\pi nt|\nu|/N_i},
\end{equation}
while for $S>t$ the substitution $v=(T^2-t^2)/(S^2-t^2)$ gives the
inversion constant
\begin{equation}\label{eq:abelbeta}
 \int_t^S\frac{T\dd T}{\sqrt{T^2-t^2}\sqrt{S^2-T^2}}
    =\frac12\int_0^1\frac{\dd v}{\sqrt{v(1-v)}}=\frac\pi2 .
\end{equation}

\end{document}